\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{52e8d2d0ca106b28070367fd4569a556e102e8a20550c5f3cdea5df0d57324d9}
\newcommand{\revB}{8c54c875a40b29830dad09570810d9edc0fa5eba2da7241fdaf9ad042f49ba26}
\newcommand{\revC}{fd1536db31c3c59016b4e4f9f2e02bef6b0113a58a4b5a1104c08dd62c87fa10}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\Fin}[1]{[#1]}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\enc}{enc}
\DeclareMathOperator{\Unif}{Unif}
\DeclareMathOperator{\ulim}{ulim}

\newcommand{\FHad}{F_{\mathrm{Had}}}
\newcommand{\hypH}{\textup{(H)}}
\newcommand{\PB}[3]{P(#1,#2,#3)}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\lb}{\log_2}
\newcommand{\negml}{\eta}
\newcommand{\ofr}[1]{[#1]_{+}}

\newcommand{\ent}[1]{H(#1)}
\newcommand{\energy}[2]{E_{#1}(#2)}
\newcommand{\cent}[1]{J(#1)}
\newcommand{\symz}[1]{#1^{\mathrm s}}
\newcommand{\kenergy}[3]{E_{#1,#2}(#3)}
\newcommand{\kent}[2]{J_{#1,#2}}

\newcommand{\entm}[2]{H_{#1}(#2)}
\newcommand{\jentm}[3]{H_{#1}(#2,#3)}
\newcommand{\hm}[3]{h_{#1}(#2,#3)}
\newcommand{\lawent}[2]{\mathcal H_{#1}(#2)}

\newcommand{\rht}[2]{L_{#1}(#2)}
\newcommand{\mht}[2]{B_{#1}(#2)}
\newcommand{\boxv}[2]{\mathrm{box}_{#1}(#2)}
\newcommand{\bxl}[1]{X_{#1}}

\newcommand{\Ces}[1]{C_{#1}}
\newcommand{\Bc}[1]{\mathcal B_{#1}}
\newcommand{\Rset}[1]{\mathcal R_{#1}}
\newcommand{\Tcl}[2]{T(#1,#2)}
\newcommand{\etype}[2]{e(#1,#2)}
\newcommand{\Ltwo}[3]{L^2_{#3}(#1;#2)}
\newcommand{\PLtwo}[1]{\ell^2_{#1}}
\newcommand{\Cone}[2]{\mathrm{Cone}_{#2}(#1)}
\newcommand{\tip}{\ast}
\newcommand{\dC}{d_{\mathrm C}}

\title{Conditional entropy and actions of sofic groups on Hadamard spaces}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Conditional entropy and actions of sofic groups on Hadamard spaces}

\hypersetup{
  pdftitle={Conditional entropy and actions of sofic groups on Hadamard spaces},
  pdfauthor={Yifeng Li},
  pdfsubject={Let (H) be the hypothesis that no sequence of regular multigraphs of one degree, with sizes tending to infinity, is an expander with respect to every Hadamard space. We characterise (H) by a comparison between conditional entropy and quadratic energies of finite pair laws, and by the realisation of lengths satisfying the Kraft inequality in Hadamard spaces. Under (H), this realisation gives an equivariant embedding of the measurable labels of finite entropy on a probability space into a Hadamard space, with squared distance comparable to the maximum of the two conditional entropies and determined by the joint law. Under (H), every countable sofic group acts on a separable Hadamard space with the squared displacements of a countable generating family bounded by any costs c\_i >= 1 for which the family 2\textasciicircum(1-c\_i) is summable with sum at most 1/2 and with a uniform Gaussian summability bound on the orbit, and it has a metrically proper isometric action on a nonempty separable Hadamard space. Independently of (H), we compare the entropy distance of box partitions over prime fields with the logarithm of a rational height. We prove that measurable cocycles of ergodic probability-preserving actions of finitely generated groups with the Hadamard fixed point property reduce to finite stabilisers whenever the countable target group has a metrically proper isometric action on a nonempty separable Hadamard space. Under (H), for countable sofic target groups, the entropies of the cocycle on the generators bound its entropy on every group element and, for ergodic actions, the entropy of a transfer to a finite subgroup. The results are formalised in Lean 4.},
  pdfkeywords={Hadamard spaces, CN inequality, expanders, Poincare inequalities, conditional entropy, sofic groups, metrically proper actions, measurable cocycles, special linear groups, formal verification}
}

\DeclareFieldFormat{eprint:hexagon}{Hexagon\addcolon\space\href{https://hexagonmath.org/#1}{\nolinkurl{#1}}}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let \hypH{} be the hypothesis that no sequence of regular multigraphs of one degree, with sizes
tending to infinity, is an expander with respect to every Hadamard space. We characterise \hypH{}
by a comparison between conditional entropy and quadratic energies of finite pair laws, and by the
realisation of lengths satisfying the Kraft inequality in Hadamard spaces. Under \hypH, this
realisation gives an equivariant embedding of the measurable labels of finite entropy on a
probability space into a Hadamard space, with squared distance comparable to the maximum of the
two conditional entropies and determined by the joint law. Under \hypH, every countable sofic group
acts on a separable Hadamard space with the squared displacements of a countable generating family
bounded by any costs $c_i\ge1$ for which the family $(2^{1-c_i})_i$ is summable with
$\sum_i2^{1-c_i}\le\frac12$ and with a uniform Gaussian
summability bound on the orbit, and it has a metrically proper isometric action on a nonempty
separable Hadamard space. Independently of \hypH, we compare the entropy distance of box partitions
over prime fields with the logarithm of a rational height. We prove that measurable cocycles of
ergodic probability-preserving actions of finitely generated groups with the Hadamard fixed point
property reduce to finite stabilisers whenever the countable target group has a metrically proper
isometric action on a nonempty separable Hadamard space. Under \hypH, for countable sofic target
groups, the entropies of the cocycle on the generators bound its entropy on every group element
and, for ergodic actions, the entropy of a transfer to a finite subgroup. The results are
formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Hadamard expanders}\label{sec:intro-context}

A Hadamard space is a complete metric space in which any two points have a midpoint satisfying the
CN inequality (\cref{def:hadamard}). For a regular multigraph $G$ of degree $d$ on $n$ vertices, a
metric space $X$ and $\gamma\in\R$, the Poincar\'e bound $\PB GX\gamma$ asserts that the mean of
$d(f(u),f(v))^2$ over all ordered pairs of vertices is at most $\gamma$ times the mean over the
$nd$ ordered edges, for every map $f$ from the vertices to $X$ (\cref{def:multigraph}). In this
introduction a sequence $(G_k)$ of such multigraphs whose sizes tend to infinity is called an
expander with respect to $X$ if a single $\gamma$ gives $\PB{G_k}X\gamma$ for every $k$. Eskenazis, Mendel and Naor ask whether there is a sequence of graphs that is an expander with
respect to every Alexandrov space of nonpositive curvature, and, more modestly, whether there is
such an expander that admits no coarse embedding into any such space; they state that the question
does not originate in their work and has been raised several times before
\cite[Section~2.6, Question~19, p.~13]{EMN19}. In a later paper they ask whether a Hadamard
expander exists \cite[Question~4.17, p.~18]{EMN25}. This paper studies the consequences of the
negative answer, in the following form: \hypH{} is the assertion that for every $d>0$ and every
sequence of regular multigraphs of degree $d$ whose sizes tend to infinity there is a Hadamard
space $X$ such that for every $\gamma\in\R$ some member $G_k$ violates $\PB{G_k}X\gamma$
(\cref{def:H}). The space $X$ depends on the sequence and is chosen before $\gamma$. Wang and Wu
state that there are a single separable Hadamard space $X$ and an absolute constant $c>0$ such that
every $d$-regular graph $G$ on $n\ge2$ vertices satisfies $\gamma(G,X)\ge c\log n/\log(2d)$, in a
graph model that admits parallel edges and loops \cite[Sections~1.1 and~1.3, Theorem~1.1, pp.~3--4]{WW26}.
In this paper \hypH{} is a hypothesis: every statement below that depends on it assumes it
explicitly.

Tomar and Lupini relate fixed points of isometric actions on Hadamard spaces to Poincar\'e bounds
on finite quotients. Tomar constructs, for $d\ge9$ and primes $p>(d-1)^2$, a quotient of a group
$G(K_d,\F_p)$ that is infinite, residually $p$, $p$-torsion, with property (T) and a fixed point for
every isometric action on a complete CAT(0) space of finite geometric dimension
\cite[Theorem~3.5, p.~11]{Tomar26}, and asks whether it admits a metrically proper isometric action
on some Hadamard space \cite[Section~8, problem~(1), p.~56]{Tomar26}. He proves
that if a group with a finite symmetric generating set $S$ fixes a point in every isometric action
on the members of a class of Hadamard spaces closed under rescaling and pointed ultralimits, then
one constant $C$ bounds the squared distance of every point $y$ to the fixed set by $C$ times
$\sum_{s\in S}d(y,sy)^2$ \cite[Section~3.4, Proposition~3.7, p.~12]{Tomar26}.
For a finitely generated group with the fixed point property for all Hadamard spaces his proof of
Remark~3.12 obtains $\gamma(\mathrm{Cay}(Q,S),X)\le4C\card S$ for every finite quotient $Q$ and
every Hadamard space $X$, and under Theorem~7.1 of the preprint listed as reference~105 in \cite{Tomar26} and the Weak
Exponential Time Hypothesis he concludes that such a group has only finitely many finite quotients
\cite[Section~1.1, p.~3, and Remark~3.12 with its proof, pp.~14--15]{Tomar26}. Lupini proves that a
finite symmetric generating law with a uniform root mean square fixed point constant $C$ for all
actions on nonempty complete CAT(0) spaces gives, on every finite quotient $Q$ and for every map
$f$ from $Q$ to such a space, the bound $\mathbb E_{q,r}d(f(q),f(r))^2\le4C^2D$ with $D$ the mean
squared displacement along the law, and he states for his group $G_*$ the alternative that its
finite quotients form simultaneous expanders or that it is not residually finite
\cite[Proposition~21.4 and the following paragraphs, pp.~84--85]{Lupini26}. Lupini also gives an
infinite torsion-free non-elementary hyperbolic group, with a finite symmetric generating set, such
that every isometric action on every nonempty complete CAT(0) space has a fixed point
\cite[Theorem~1.3(i), p.~5]{Lupini26}.

For Hilbert targets, Cornulier, Stalder and Valette take as the definition of the Haagerup property
of a countable group the existence of a metrically proper isometric action on a Hilbert space
\cite[Section~1, p.~1]{CSV12}. For measurable cocycles, Jolissaint proves that if a pair
$(G,G_0)$ of locally compact second countable groups has relative property (T), $G$ preserves a
probability measure on a standard probability space and $G_0$ acts ergodically, then the
restriction to $G_0$ of every Borel cocycle with values in a locally compact second countable group
with the Haagerup approximation property is equivalent to a cocycle with values in a compact
subgroup \cite[Theorem~3.2, p.~494]{Jol00}.

\subsection{Main results}\label{sec:intro-results}

The definitions used below are those of \cref{sec:defs}; all sets, groups and probability spaces
over which the statements quantify belong to one fixed universe (\cref{sec:conventions}). A label
on a measurable space $\Omega$ with a measure $\mu$ is a map $p\colon\Omega\to\N$, and for labels
$p,q$ the quantity $\hm\mu pq=\jentm\mu pq-\min(\entm\mu p,\entm\mu q)$ is formed from the joint
entropy and the two entropies in bits (\cref{def:label-entropy}). For measurable labels of finite entropy on a probability
space these are the Shannon entropies of the laws of the labels, and $\hm\mu pq$ is the larger of
the two conditional entropies $\jentm\mu pq-\entm\mu q$ and $\jentm\mu pq-\entm\mu p$. On measurable labels of finite entropy
over a probability space, $h_\mu$ is a pseudometric (\cref{sec:defs-labels}).

\paragraph{Partitions.} The first main theorem places all labels of finite entropy on a probability
space in one Hadamard space, with squared distance comparable to $h_\mu$ and determined by the
joint law, compatibly with every measure-preserving group action.

\begin{theorem}\label{thm:partitions}
Assume \hypH. There are a real number $K\ge1$ and a function $\delta$ from the measures on
$\N\times\N$ to $\R$ such that for every measurable space $\Omega$ with a probability measure $\mu$
there are a Hadamard space $X$ and a point $x_p\in X$ for every label $p$ on $\Omega$ with the
following properties.
\begin{enumerate}[label=(\alph*)]
\item For all measurable labels $p,q$ of finite entropy,
$K^{-1}\hm\mu pq\le d(x_p,x_q)^2\le\hm\mu pq$ and $d(x_p,x_q)^2=\delta(\mu_{p,q})$, where
$\mu_{p,q}$ is the image of $\mu$ under $\omega\mapsto(p(\omega),q(\omega))$.
\item For every group $\Gamma$ and every action of $\Gamma$ on $\Omega$ such that for every
$\gamma\in\Gamma$ the map $\omega\mapsto\gamma\omega$ is measurable and maps $\mu$ to $\mu$, there
is a homomorphism $\rho\colon\Gamma\to\Isom(X)$ with $\rho(\gamma)x_p=x_{p_\gamma}$, where
$p_\gamma(\omega)=p(\gamma^{-1}\omega)$, for every $\gamma\in\Gamma$ and every measurable label $p$
of finite entropy.
\end{enumerate}
\end{theorem}

The constant $K$ and the function $\delta$ are chosen before the probability space, and the space
$X$ depends on $(\Omega,\mu)$. Hence, under \hypH, there are $K\ge1$ and, for every measurable space
$\Omega$ with a probability measure $\mu$, a Hadamard space $X$ and points $x_p\in X$ for the labels
$p$ on $\Omega$ such that, among measurable labels of finite entropy, $x_p=x_q$ holds exactly when
$\hm\mu pq=0$, and $\sqrt{\hm\mu pq/K}\le d(x_p,x_q)\le\sqrt{\hm\mu pq}$.

\paragraph{Sofic groups.} The second main theorem is an action of every countable sofic group with
squared displacements of prescribed generators bounded by any costs satisfying a Kraft inequality
with a reserve, and with an exponential bound on the whole orbit.

\needspace{12\baselineskip}
\begin{theorem}\label{thm:sofic-gaussian}
Assume \hypH. There is a real number $K\ge1$ such that the following holds for every countable sofic
group $\Gamma$, every countable set $I$, every family $s\colon I\to\Gamma$ that generates $\Gamma$
and every $c\colon I\to\R$ with $c_i\ge1$ for every $i$ such that the family $(2^{1-c_i})_{i\in I}$
is summable and $\sum_i2^{1-c_i}\le\frac12$: there are a separable Hadamard space $X$, a homomorphism
$\rho\colon\Gamma\to\Isom(X)$ and a point $o\in X$ with $d(o,\rho(s_i)o)^2\le c_i$ for every
$i\in I$, such that the family $(2^{-Kd(o,\rho(g)o)^2})_{g\in\Gamma}$ is summable and
\[
\sum_{g\in\Gamma}2^{-Kd(o,\rho(g)o)^2}\le2^K .
\]
\end{theorem}

The orbit bound counts group elements, not orbit points. Under \hypH{} there is a real number
$K\ge1$ such that for all $\Gamma$, $I$, $s$ and $c$ as in \cref{thm:sofic-gaussian} there are $X$,
$\rho$ and $o$ as there with $d(o,\rho(s_i)o)^2\le c_i$ for every $i\in I$ and such that for every
$R\in\R$ the set $\{g\in\Gamma:d(o,\rho(g)o)\le R\}$ is finite with at most $2^{K(1+R^2)}$ elements,
and the kernel of $\rho$ and the stabiliser $\{g\in\Gamma:\rho(g)o=o\}$ are finite, as they lie in
this set for $R=0$, with at most $2^K$ elements each: every element of the first set contributes at least
$2^{-KR^2}$ to the orbit sum, and every element of a subgroup fixing $o$ contributes $1$.
More precisely, for every group $\Gamma$, metric space $X$, homomorphism $\rho\colon\Gamma\to\Isom(X)$,
point $o\in X$ and every real $K\ge0$ such that the family
$(2^{-Kd(o,\rho(g)o)^2})_{g\in\Gamma}$ is summable with sum at most $2^K$, the set
$\{g\in\Gamma:d(o,\rho(g)o)\le R\}$ has at most $1+(2^K-1)2^{KR^2}$ elements for every $R\ge0$,
since the identity contributes $1$ to the sum and every other element of the set at least
$2^{-KR^2}$; for $R<0$ the set is empty. In particular, under \hypH{} there is a real number $K\ge1$
such that the action of \cref{thm:sofic-gaussian} can be chosen with these two properties.
The constant $K$ of \cref{thm:sofic-gaussian} cannot be smaller than $1$: for every real number
$K<1$ the conclusion of \cref{thm:sofic-gaussian} with this $K$ fails for some countable sofic group
$\Gamma$, family $s$ and costs $c$ as there. For $m\in\N$ take the cyclic group $\Gamma$ of order
$2^m$, $I=\Gamma$, $s$ the identity map and $c_g=m+2$, so that $\sum_g2^{1-c_g}=\frac12$; the orbit
sum is at least $2^m2^{-\max(K,0)(m+2)}$, which exceeds $2^K$ for large $m$.

Exponential orbit sums give properness and, together with a fixed point, finiteness. This yields
the following corollary of \cref{thm:sofic-gaussian}, proved in \cref{sec:sofic-proper}.

\begin{corollary}\label{cor:sofic-actions}
\begin{enumerate}[label=(\alph*)]
\item Assume \hypH. Every countable sofic group has a metrically proper isometric action on a
nonempty separable Hadamard space.
\item Assume \hypH. Every countable residually finite group has a metrically proper isometric action
on a nonempty separable Hadamard space.
\item If $\Gamma$ is an infinite countable sofic group with $\FHad$, then \hypH{} fails.
\item Assume \hypH. Every countable group with $\FHad$ is finite or not sofic.
\end{enumerate}
\end{corollary}

For Hilbert space, a sofic group with a sofic approximation that asymptotically embeds into Hilbert
space is a-T-menable \cite[Theorem~4.12, p.~18]{AF18}.

\paragraph{Two finite forms of \texorpdfstring{\hypH}{(H)}.} The proofs of
\cref{thm:partitions,thm:sofic-gaussian} use \hypH{} only through two statements about finite
configurations: the comparison property of \cref{def:comparison-property}, which bounds a
conditional entropy by an energy comparison valid in all Hadamard spaces
(\cref{thm:energy-comparison}), and the realisation of Kraft costs of
\cref{thm:kraft-realization}. Each of them is equivalent to \hypH.

\begin{definition}\label{def:kraft-property}
A real number $K$ has the \emph{Kraft realisation property} if for every finite nonempty set $V$
and every $c\colon V\times V\to\R$ with $c(x,y)=c(y,x)$ for all $x,y$, $c(x,y)\ge1$ for $x\ne y$,
$c(x,x)\ge0$ for every $x$ and $\sum_{y\ne x}2^{-c(x,y)}\le1$ for every $x$, there are a Hadamard
space $X$ and a map $f\colon V\to X$ with $d(f(x),f(y))^2\le c(x,y)$ for all $x\ne y$ and
$\sum_{y\in V}2^{-K\,d(f(x),f(y))^2}\le2^K$ for every $x\in V$.
\end{definition}

\begin{corollary}\label{cor:three-conditions}
\hypH{} holds if and only if some real number $C>0$ has the comparison property, and \hypH{} holds
if and only if some real number $K\ge1$ has the Kraft realisation property.
\end{corollary}

\Cref{cor:three-conditions} is proved at the end of \cref{sec:realization}.

\paragraph{Rational heights.} For a prime $p$ and $a\in\F_p$ the rational height $\rht pa$ is the
least $L$ such that $a=u/v$ with integers $\abs u,\abs v\le L$ and $v\not\equiv0$, and for
$g\in\SL_d(\F_p)$, $\mht pg$ is the largest rational height of an entry of $g$ or $g^{-1}$
(\cref{def:height}). The box label $\bxl g$ records, for a uniform point $U$ of $\F_p^d$, the box of
side $\fl{\sqrt p}$ containing the representative of $g^{-1}U$ (\cref{def:box}). The information
distance between the box labels of $1$ and $g$ measures the height of $g$, and under \hypH{} it
becomes a squared displacement.

\begin{theorem}\label{thm:height}
\begin{enumerate}[label=(\alph*)]
\item For every $d\in\N$ with $d\ge1$, every prime $p$ and every $g\in\SL_d(\F_p)$,
\[
\lb\mht pg-6\le\hm{\Unif}{\bxl1}{\bxl g}\le d\bigl(d\lb5+\lb(4d+3)\bigr)+d(d+1)\lb\mht pg .
\]
\item Assume \hypH. For every $d\in\N$ with $d\ge1$ there are real numbers $c,C>0$ such that for
every prime $p$ there are a Hadamard space $X$, a homomorphism $\rho\colon\SL_d(\F_p)\to\Isom(X)$
and a point $o\in X$ such that $g\mapsto\rho(g)o$ is injective and
\[
c\log\mht pg-C\le d(o,\rho(g)o)^2\le C\bigl(1+\log\mht pg\bigr)\qquad\text{for every }g\in\SL_d(\F_p).
\]
\end{enumerate}
\end{theorem}

For every $d\in\N$, every prime $p<4096$ and every $g\in\SL_d(\F_p)$, $\lb\mht pg-6\le0$, so for
$p<4096$ the lower bound in \cref{thm:height}(a) is at most $0$: every rational height modulo $p$ is
at most $\fl{\sqrt p}+1\le64$.
The constant $c$ of \cref{thm:height}(b) can be tied to \cref{thm:partitions}: under \hypH{} there
are a real number $K\ge1$ and a function $\delta$ for which the conclusion of \cref{thm:partitions}
holds, such that for every $d\in\N$ with $d\ge1$ there is a real number $C>0$ for which every prime
$p$ admits $X$, $\rho$ and $o$ as in \cref{thm:height}(b) with $c=1/(K\log2)$. The space is built
from that of \cref{thm:partitions} for the box labels (\cref{sec:height-proof}), and the lower
bound follows from \cref{thm:height}(a), as $\lb\mht pg=\log\mht pg/\log2$.

Bounded height does not bound the word length in the generators $e_{ij}(\pm1)$, $i\ne j$, of
\cref{sec:defs-heights}: for every prime $p\ne2$ the diagonal matrix $D$ with diagonal
$(2,2^{-1},1)$ satisfies $\mht pD\le2$, and $D$ is not a product of at most $N$ matrices
$e_{ij}(\pm1)$ whenever $2F_{N+1}+1<p$, where $(F_n)$ is the Fibonacci sequence with $F_0=0$ and
$F_1=1$ (\cref{sec:inner-consequences}).

In dimension three, under \hypH, the constants and actions of \cref{thm:height}(b) can be chosen so
that, in addition, the elementary generators $e_{ij}(1)$ move $o$ by a bounded amount and, for
every integer $T\ge1$ with $2(2T-1)(T-1)p^2<p^3$, the mean squared distance between orbit points is
at least $(c\log T-C)/2$; maps into inner product spaces with the same generator bound have mean
squared distance bounded independently of $p$ (\cref{cor:mean-orbit}).
The uniform upper bound for inner product spaces used in this comparison also enters the proof of
\cref{thm:no-coarse}, which holds without \hypH: on the unit interval with its Borel
$\sigma$-algebra and Lebesgue measure $\lambda$, no map $f$ from the set of all labels to a real
inner product space $E$, complete or not, satisfies
$\rho_-(\hm\lambda PQ)\le\nrm{f(P)-f(Q)}\le\rho_+(\hm\lambda PQ)$ for all measurable labels $P,Q$
of finite range, with nondecreasing $\rho_\pm\colon\R\to\R$ and $\rho_-(t)\to\infty$ as
$t\to\infty$.

\paragraph{Measurable cocycles.} The last two main theorems concern measurable cocycles over
probability-preserving actions of finitely generated groups with $\FHad$
(\cref{def:proper-fixed,def:cocycle}). Reduction to a single finite subgroup
is proved for ergodic actions. The first theorem reduces every cocycle of an ergodic action into a group with a
metrically proper action to a finite stabiliser, without \hypH{} and without any integrability
assumption.

\begin{theorem}\label{thm:cocycle-reduction}
Let $\Gamma$ be a group generated by a finite set $S\subseteq\Gamma$ and with $\FHad$, let $\Lambda$
be a countable group in which every subset is measurable, let $Y$ be a nonempty separable Hadamard
space and $\rho\colon\Lambda\to\Isom(Y)$ a metrically proper isometric action. Let $\Omega$ be a
measurable space with a probability measure $\mu$ and an action of $\Gamma$ such that
$x\mapsto gx$ is measurable for every $g\in\Gamma$ and which is ergodic, and let
$\alpha\colon\Gamma\to(\Omega\to\Lambda)$ be a cocycle. Then there are a measurable map
$t\colon\Omega\to\Lambda$, a subgroup $L$ of $\Lambda$ and a point $y\in Y$ such that $L$ is finite,
$L=\{u\in\Lambda:\rho(u)y=y\}$, and for every $g\in\Gamma$,
\[
t(gx)^{-1}\,\alpha_g(x)\,t(x)\in L\qquad\text{for $\mu$-almost every }x\in\Omega .
\]
\end{theorem}

Under \hypH{} the second controls the entropy of the cocycle and of the transfer when the target is
sofic, with the constant $K$ chosen before the source group and $A$ depending only on $\Gamma$ and
$S$; the entropies $\lawent\mu f$ are those of \cref{def:law-entropy}, with values in $[0,\infty]$.

\begin{theorem}\label{thm:cocycle-entropy}
Assume \hypH. There is a real number $K\ge1$ such that for every group $\Gamma$ and every finite
set $S\subseteq\Gamma$ that generates $\Gamma$, if $\Gamma$ has $\FHad$, there is a real number
$A\ge0$ with the following property. Let $\Lambda$ be a countable group in which every subset is
measurable, let $\Omega$ be a measurable space with a probability measure $\mu$ and an action of
$\Gamma$ such that $x\mapsto gx$ is measurable for every $g$ and which preserves $\mu$, and let
$\alpha\colon\Gamma\to(\Omega\to\Lambda)$ be a cocycle; assume that $\Lambda$ is sofic. Let
$H_S\ge0$ be a real number with $\sum_{s\in S}\lawent\mu{\alpha_s}\le\ofr{H_S\card S}$ and put
\[
B=K\bigl(1+4A^2(3+\lb\card S+H_S)\bigr).
\]
Then
\begin{enumerate}[label=(\alph*)]
\item $\lawent\mu{\alpha_g}\le\ofr B$ for every $g\in\Gamma$;
\item if the action is ergodic, there are a measurable map $t\colon\Omega\to\Lambda$ and a finite
subgroup $L$ of $\Lambda$ such that $t(gx)^{-1}\alpha_g(x)t(x)\in L$ for every $g\in\Gamma$ and
$\mu$-almost every $x$, $\lawent\mu t\le\ofr B$ and $\lb\card L\le B$.
\end{enumerate}
\end{theorem}

Combined with \cref{cor:sofic-actions}, the two theorems give the following, for $\Gamma$, $S$,
$\Lambda$, $\Omega$, $\mu$, an ergodic action and a cocycle $\alpha$ as in
\cref{thm:cocycle-reduction}, but without the space $Y$ and the action $\rho$. Under \hypH, if $\Lambda$ is sofic,
\cref{cor:sofic-actions}(a) and \cref{thm:cocycle-reduction} give a measurable map
$t\colon\Omega\to\Lambda$ and a finite subgroup $L$ of $\Lambda$ with
$t(gx)^{-1}\alpha_g(x)t(x)\in L$ for every $g\in\Gamma$ and $\mu$-almost every $x$.
A group $\Lambda$ is torsion-free if $u^n=1$ with $u\in\Lambda$ and $n\in\N$, $n>0$, implies
$u=1$. In a torsion-free group every finite subgroup $L$ is trivial, since for $u\in L$ the powers
of $u$ lie in the finite set $L$; a transfer into the trivial subgroup means
$\alpha_g(x)=t(gx)t(x)^{-1}$. Hence, if $\Lambda$ is torsion-free and has a metrically proper
isometric action on a nonempty separable Hadamard space, there is a measurable map
$t\colon\Omega\to\Lambda$ with $\alpha_g(x)=t(gx)\,t(x)^{-1}$ for every $g\in\Gamma$ and
$\mu$-almost every $x$, and under \hypH{} the same holds whenever $\Lambda$ is sofic and
torsion-free.
Under \hypH{} there is, moreover, a real number $K\ge1$ such that for every group $\Gamma$ with
$\FHad$ and every finite set $S$ generating it there is $A\ge0$ with the following property: for
$\Lambda$, $\Omega$, $\mu$, the action, $\alpha$, $H_S$ and $B$ as in \cref{thm:cocycle-entropy},
with $\Lambda$ sofic and torsion-free and the action ergodic, there is a measurable map
$t\colon\Omega\to\Lambda$ with $\lawent\mu t\le\ofr B$ and $\alpha_g(x)=t(gx)\,t(x)^{-1}$ for
every $g\in\Gamma$ and $\mu$-almost every $x$; this is the transfer of
\cref{thm:cocycle-entropy}(b).

\subsection{Earlier work and outline of the proof}\label{sec:intro-outline}

\Cref{cor:sofic-actions}(c) bears on the first part of the question of Eskenazis, Mendel and Naor
recalled in \cref{sec:intro-context}: an infinite countable sofic group with $\FHad$ would give a
degree $d>0$ and a sequence of regular multigraphs of degree $d$ with sizes tending to infinity
such that every Hadamard space $X$ satisfies $\PB{G_k}X\gamma$ for all $k$ with some $\gamma$
depending on $X$. \Cref{cor:sofic-actions}(c), (d) are preceded by the passage from a uniform fixed
point constant to Poincar\'e bounds on finite quotients in Tomar's proof of Remark~3.12 and in
Lupini's Proposition~21.4; here finite quotients of finitely generated groups are replaced by
sofic approximations of countable groups. \Cref{cor:sofic-actions}(a), (b) are the Hadamard
counterpart, under \hypH, of the Haagerup property in the formulation of Cornulier, Stalder and
Valette. The uniform fixed point estimate of \cref{lem:uniform-fixed}(d), used for both cocycle
theorems, is of the kind of Tomar's Proposition~3.7. \Cref{thm:cocycle-reduction} is a whole-group
analogue of Jolissaint's Theorem~3.2: it assumes $\FHad$ for the whole group instead of relative
property (T) for a pair, allows countable targets with a metrically proper action on a Hadamard
space, needs no integrability, reduces to the stabiliser of a point, and gives no conclusion for
pairs.

\paragraph{What is new.} The new content consists of the following: (i) the comparison of
\cref{thm:energy-comparison} under \hypH{} between conditional entropies of arbitrary pair laws and
Hadamard energy comparisons, through the common colouring and the walk on cells and lamps of
\cref{sec:comparison}; (ii) the simultaneous realisation of Kraft lengths by one configuration
satisfying all Gaussian row bounds (\cref{thm:kraft-realization}); (iii) the equivariant embedding
of all labels of finite entropy, determined by the joint law (\cref{thm:partitions}); (iv) the
actions of every countable sofic group with prescribed costs and a summable Gaussian orbit
(\cref{thm:sofic-gaussian}); (v) the comparison of $h$ on prime-field box partitions with the
rational height (\cref{thm:height}); (vi) the measurable reduction of
\cref{thm:cocycle-reduction} for countable target groups with a metrically proper isometric action
on a nonempty separable Hadamard space and the entropy bounds for cocycles and
transfers of \cref{thm:cocycle-entropy}.

\paragraph{Outline.} \Cref{sec:defs} fixes the conventions, the hypothesis \hypH, the comparison
property and the entropies. \Cref{sec:smoothing,sec:comparison} prove \cref{thm:energy-comparison}.
A Poincar\'e bound concerns independent uniform endpoints, while a bound on conditional entropy
concerns the information hidden in the choice of a second endpoint. \Cref{sec:smoothing} smooths a
pair law by Ces\`aro averages of a lazy kernel, using barycentres and the variance inequality in
Hadamard spaces (\cref{lem:smoothing}), and bounds under \hypH{} the number of vertices of a regular
multigraph, or of a sparse symmetric kernel, that satisfies one Poincar\'e bound in every Hadamard
space (\cref{prop:size}). \Cref{sec:comparison} colours the rows of the kernel by one common
colouring (\cref{lem:coloring}), runs a walk on cells and lamps whose lamp coordinates supply
independent uniform endpoints, splitting energies by the quadrilateral inequality
(\cref{prop:lamps}), and bounds the information cost of the walk (\cref{lem:walk-entropy}): between
successive lamp updates the cell operators commute, and their multiplicities in each such block
are encoded, which avoids the cost of recording the ordered list of cell choices.

\Cref{sec:realization} proves \cref{thm:kraft-realization}. Realisable arrays of squared distances
form a closed convex set (\cref{lem:realizable}), dual prices bound conditional entropies by
expected lengths (\cref{lem:dual-prices}), and a minimiser of a high power of the row sums defines a
Gibbs pair law for which the dual estimate cancels the distance term, which turns the bound on the
sum into a bound for each row; the section ends with the proof of \cref{cor:three-conditions}.
\Cref{sec:partitions} proves \cref{thm:partitions}: labels are truncated (\cref{lem:truncation}),
samples of length $N$ are words, conditional type classes are counted (\cref{lem:types}), averaging
over coordinate permutations gives all pairs of words with the same joint type the same squared
distance, so that the row bounds bound each squared distance from below (\cref{prop:word-table}),
the sample error is controlled (\cref{lem:sample}), and the stages are combined in a square
integrable space and an ultralimit, in which measure-preserving maps act by isometries
(\cref{sec:partitions-proof}). \Cref{sec:sofic} proves
\cref{thm:sofic-gaussian,cor:sofic-actions}: permutation models of a sofic group carry Kraft
lengths (\cref{lem:permutation-models}), the vertices of each model are placed by
\cref{thm:kraft-realization}, the small proportion of collisions among finitely many lifts bounds
the orbit sum, and an ultralimit gives the action (\cref{sec:sofic-proof}); exponential orbit sums
give properness and, with a fixed point, finiteness (\cref{sec:sofic-proper}).

\Cref{sec:height} proves \cref{thm:height,thm:no-coarse}. The points of an affine line modulo $p$
in a square box are counted in terms of the rational height of its slope (\cref{lem:line-box});
this gives the lower estimate (\cref{prop:lower-height}), a count of the output boxes gives the
upper estimate (\cref{prop:upper-height}), and \cref{thm:partitions} turns the entropies into an
action, with a further component for the injectivity of the orbit map (\cref{sec:height-proof}).
The proof of \cref{thm:no-coarse} in \cref{sec:inner} goes through the prime-field box
partitions, with quantitative control through rational height: column displacements are controlled
by Fourier analysis on $\SL_3(\F_p)$, every element is a product of at most ten elementary
matrices $e_{ij}(t)$, which gives a Poincar\'e inequality for inner product spaces with the constant
$10^8$ uniformly in $p$ (\cref{sec:inner-high}), and many pairs of large
height (\cref{lem:high-pairs}) contradict a coarse embedding of the box labels.

\Cref{sec:induction} proves \cref{thm:cocycle-reduction}. It gives the uniform fixed point constant
by pointed square sums and rescaling (\cref{lem:uniform-fixed}), induces an action on
square-integrable maps (\cref{lem:induction}) and reduces an equivariant map into a proper target
to one orbit (\cref{lem:one-orbit}). A cocycle need not be square integrable; the target is
therefore rescaled and placed in a scaled Euclidean cone (\cref{sec:cone}), in which the isometries
of $Y$ move the points of radius one by at most $2$ (\cref{prop:cone}). The tip of the cone is a
fixed point, and the uniform constant forces a fixed map at distance less than one from the unit
section, which therefore is not almost everywhere at the tip and gives an equivariant map into $Y$
(\cref{sec:cocycles-reduction}). \Cref{sec:cocycles} proves \cref{thm:cocycle-entropy}: the Kraft
lengths of the laws of the cocycle on the generators bound the second moment of displacements in
the action of \cref{thm:sofic-gaussian}, the uniform constant extends the bound to all group
elements, and the Gaussian orbit sum converts it back into entropy (\cref{lem:kraft-entropy},
\cref{sec:cocycles-entropy}); the section ends with open questions (\cref{sec:open}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0039}{\texttt{B0039}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}),
\href{https://github.com/clareLab/math/tree/\revB/batches/B0116}{\texttt{B0116}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revC/batches/B0108}{\texttt{B0108}} (commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:sofic-gaussian} is the result
\texttt{R0088}, \cref{cor:sofic-actions}(a), (b) and (c), (d) are \texttt{R0089} and
\texttt{R0090}, \cref{thm:partitions,thm:height,thm:no-coarse} are \texttt{R0275}, \texttt{R0276}
and \texttt{R0277}, and \cref{thm:cocycle-reduction,thm:cocycle-entropy} are \texttt{R0251} and
\texttt{R0252}, and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0028/lean}{\texttt{papers/P0028/lean}},
\href{https://github.com/yifen9/math/tree/main/papers/P0028/lean-entropy}{\texttt{papers/P0028/lean-entropy}}
and
\href{https://github.com/yifen9/math/tree/main/papers/P0028/lean-cocycle}{\texttt{papers/P0028/lean-cocycle}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement and the
versions of the library files to which they refer.

\section{Hadamard spaces, expanders and entropies}\label{sec:defs}

This section fixes the conventions of the paper and defines Hadamard spaces, metrically proper
actions and the Hadamard fixed point property, regular multigraphs, Poincar\'e bounds and the
hypothesis \hypH{}, the entropies and energies of finite laws and kernels, and the entropies of
measurable labels. Further definitions are made where they are used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\Fin n=\{0,1,\dots,n-1\}$. We fix a
universe of sets: every set, group, probability space and space that is quantified over in the
statements of this paper is a member of it, and the Hadamard spaces over which a statement
quantifies are those whose underlying set is a member of it. Subtraction in $\N$ is truncated at
zero. Differences appearing in real or integer expressions are taken after the indicated coercions.
For real $x$ we put $x/0=0$. For a real number $x\ge0$ we write $\fl x$ and $\ceil x$ for the
greatest natural number at most $x$ and the least natural number at least $x$; for natural
numbers $a,b$, $\fl{a/b}$ is the quotient of $a$ by $b$ in $\N$, with $\fl{a/0}=0$, and for
integer arguments and positive divisor we use the ordinary floor quotient. The infimum of the empty
subset of $\N$ is $0$ and the maximum of an empty family of natural numbers is $0$. For $p\in\N$,
$\Z/p$ is the ring of integers modulo $p$, with $\Z/0=\Z$; for $p\ge1$ and $a\in\Z/p$,
$[a]_p\in\Fin p$ is the representative of $a$, and for $a\in\Z/0=\Z$ we put $[a]_0=\abs a$; for a
prime $p$ we write $\F_p=\Z/p$.

The natural logarithm is $\log$. For $x\ne0$ we use the extension $\log x=\log\abs x$, and we set
$\log0=0$; correspondingly $\lb t=\log t/\log2$. All probabilistic applications of entropy use
nonnegative arrays. We put $\negml(t)=-t\log t$ for real $t$, so that $\negml(0)=0$. For a family
$(a_i)$ of real numbers we write $\sum_ia_i$ for its sum when the family is summable and put
$\sum_ia_i=0$ when it is not; for families in $[0,\infty]$ the sum is the usual sum in
$[0,\infty]$. For real $x$, $\ofr x=\max(x,0)$ regarded as an element of $[0,\infty]$. For a
measure $\mu$ on a measurable space $\Omega$ and any $A\subseteq\Omega$, $\mu(A)$ is the outer
measure of $A$; where $\mu(A)$ enters a real expression it is read as a real number, with the real
value $0$ if $\mu(A)=\infty$. Assertions of nullity and conullity always concern the original
measure.

For a metric space $X$, $\Isom(X)$ is the group of surjective isometries of $X$, with product
$(\phi\psi)(x)=\phi(\psi(x))$, and an isometric action of a group $\Gamma$ on $X$ is a
homomorphism $\rho\colon\Gamma\to\Isom(X)$; we write $\rho(g)x$ for the image of $x$. A space is
separable if it has a countable dense subset. For a subset $S$ of a group, $\gen S$ is the
subgroup generated by $S$; $S$ generates $\Gamma$ if $\gen S=\Gamma$, and no finiteness, symmetry
or freeness of a generating family is implied. For a finite set $V$, $\Sym(V)$ is the group of
permutations of $V$ with the same product as $\Isom(X)$.

\subsection{Hadamard spaces and group actions}\label{sec:defs-hadamard}

\begin{definition}\label{def:hadamard}
A \emph{Hadamard space} is a complete metric space $(X,d)$ such that for all $x,y\in X$ there is
$m\in X$ with $d(x,m)=d(x,y)/2$, $d(m,y)=d(x,y)/2$ and
\[
d(z,m)^2\le\frac{d(z,x)^2}2+\frac{d(z,y)^2}2-\frac{d(x,y)^2}4\qquad\text{for every }z\in X.
\tag{CN}
\]
A Hadamard space may be empty.
\end{definition}

\begin{definition}\label{def:proper-fixed}
Let $\Gamma$ be a group.
\begin{enumerate}[label=(\alph*)]
\item An isometric action $\rho$ of $\Gamma$ on a metric space $X$ is \emph{metrically proper} if
for every $x\in X$ and every $R\in\R$ the set $\{g\in\Gamma: d(x,\rho(g)x)\le R\}$ is finite.
\item $\Gamma$ has the \emph{Hadamard fixed point property} $\FHad$ if for every nonempty Hadamard
space $X$ and every homomorphism $\rho\colon\Gamma\to\Isom(X)$ there is $x\in X$ with
$\rho(g)x=x$ for every $g\in\Gamma$.
\end{enumerate}
\end{definition}

\subsection{Regular multigraphs and the hypothesis \texorpdfstring{\hypH}{(H)}}\label{sec:defs-graphs}

\begin{definition}\label{def:multigraph}
Let $d\in\N$. A \emph{regular multigraph of degree $d$} is a pair $G=(V,a)$ of a nonempty finite
set $V$ and a map $a\colon V\times V\to\N$ with $a(u,v)=a(v,u)$ for all $u,v\in V$ and
$\sum_{v\in V}a(u,v)=d$ for every $u\in V$; we write $a_{uv}=a(u,v)$, so that a diagonal entry $a_{uu}$ is counted once in the
row sum. For a metric space $X$ and $\gamma\in\R$, $G$ satisfies the \emph{Poincar\'e bound}
$\PB GX\gamma$ if, with $n=\card V$, every map $f\colon V\to X$ satisfies
\[
\frac1{n^2}\sum_{u\in V}\sum_{v\in V}d(f(u),f(v))^2\le
\frac{\gamma}{nd}\sum_{u\in V}\sum_{v\in V}a_{uv}\,d(f(u),f(v))^2 .
\]
\end{definition}

\begin{definition}\label{def:H}
\hypH{} is the assertion: for every natural number $d>0$ and every sequence $(G_k)_{k\in\N}$ of
regular multigraphs of degree $d$ whose numbers of vertices tend to infinity there is a Hadamard
space $X$ such that for every $\gamma\in\R$ there is $k\in\N$ for which $G_k$ does not satisfy
$\PB{G_k}X\gamma$.
\end{definition}

\subsection{Finite laws and kernels}\label{sec:defs-laws}

In this subsection $V$ is a finite set and $X$ a metric space.

\begin{definition}\label{def:finite-laws}
\begin{enumerate}[label=(\alph*)]
\item A \emph{law} on a finite set $A$ is a map $p\colon A\to\R$ with $p(a)\ge0$ for every $a$ and
$\sum_ap(a)=1$; a \emph{pair law} on $V$ is a law on $V\times V$. For every map $p\colon A\to\R$
its \emph{entropy} is $\ent p=\sum_{a\in A}\negml(p(a))/\log2$.
\item For $w\colon V\times V\to\R$ and $f\colon V\to X$ the \emph{energy} is
$\energy wf=\sum_{x\in V}\sum_{y\in V}w(x,y)\,d(f(x),f(y))^2$.
\item For $w\colon V\times V\to\R$ put $w_x=\sum_{y\in V}w(x,y)$. The \emph{conditional entropy}
of $w$ is
\[
\cent w=\sum_{x\in V:\,w_x\ne0}\ \sum_{y\in V}\frac{w_x\,\negml\bigl(w(x,y)/w_x\bigr)}{\log2},
\]
and its \emph{symmetrisation} is $\symz w(x,y)=(w(x,y)+w(y,x))/2$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:comparison-property}
A real number $C$ has the \emph{comparison property} if for every finite set $V$, all pair laws
$\mu,\alpha$ on $V$ and every real $\beta\ge0$ such that $\energy\mu f\le\beta\,\energy\alpha f$
for every Hadamard space $X$ and every map $f\colon V\to X$,
\[
\cent\mu\le C(1+\beta)\bigl(1+\cent{\symz\alpha}\bigr).
\]
\end{definition}

Every real number $C$ with the comparison property satisfies $C\ge1$. Indeed, let $m\in\N$, let
$V$ consist of a centre and $2^m$ leaves, and let $\mu=\alpha$ give mass $2^{-m}$ to each pair
(centre, leaf); with $\beta=1$ the hypothesis holds, $\cent\mu=m$ and $\cent{\symz\alpha}=m/2$, so
$m\le C(2+m)$ for every $m$.

\begin{definition}\label{def:kernels}
Let $P\colon V\times V\to\R$, written $P_{ij}$, and $\nu\colon V\to\R$. The matrix $P$ is
\emph{stochastic} if $P_{ij}\ge0$ for all $i,j$ and $\sum_jP_{ij}=1$ for every $i$, and $\nu$ is
\emph{stationary} for $P$ if $\sum_i\nu_iP_{ij}=\nu_j$ for every $j$. For $x\colon V\to X$ the
\emph{kernel energy} and the \emph{kernel entropy} are
\[
\kenergy\nu Px=\sum_{i\in V}\sum_{j\in V}\nu_iP_{ij}\,d(x_i,x_j)^2,\qquad
\kent\nu P=\sum_{i\in V}\nu_i\,\ent{P_{i\bullet}},
\]
where $P_{i\bullet}$ is the row $j\mapsto P_{ij}$.
\end{definition}

\subsection{Entropies of measurable labels}\label{sec:defs-labels}

In this subsection $\Omega$ is a measurable space and $\mu$ a measure on $\Omega$. A \emph{label} is
a map $p\colon\Omega\to\N$.

\begin{definition}\label{def:label-entropy}
For labels $p,q$ put
\[
\entm\mu p=\sum_{k\in\N}\frac{\negml\bigl(\mu(p^{-1}(k))\bigr)}{\log2},\qquad
\jentm\mu pq=\sum_{(k,l)\in\N\times\N}\frac{\negml\bigl(\mu\{\omega:p(\omega)=k,\
q(\omega)=l\}\bigr)}{\log2},
\]
both sums in the sense of \cref{sec:conventions}, and
\[
\hm\mu pq=\jentm\mu pq-\min\bigl(\entm\mu p,\entm\mu q\bigr).
\]
The label $p$ has \emph{finite entropy} if the family
$\bigl(\negml(\mu(p^{-1}(k)))\bigr)_{k\in\N}$ is summable.
\end{definition}

Thus $\hm\mu pq$ is the larger of the two conditional entropies $\jentm\mu pq-\entm\mu q$ and
$\jentm\mu pq-\entm\mu p$, and for a probability measure $\mu$ it is a pseudometric on measurable
labels of finite entropy: $\hm\mu pq\ge0$, $\hm\mu pp=0$, $\hm\mu pq=\hm\mu qp$ and
$\hm\mu pr\le\hm\mu pq+\hm\mu qr$, the last by strong subadditivity
$\jentm\mu pr+\entm\mu q\le\jentm\mu pq+\jentm\mu qr$ for the truncations $\min(\cdot,n)$ and the
limit $n\to\infty$ (\cref{lem:truncation}).
For random variables on one probability space the maximum of the two conditional entropies is a
pseudometric \cite[equation~(39), Proposition~4.1 and Remark~4.2, p.~13]{KSS15}; for clusterings of
a finite set the same quantity, written $\max(H(U),H(V))-I(U;V)$, is a metric
\cite[Theorem~1, p.~2842]{VEB10}. For a probability measure $\mu$ and measurable labels $p,q$ of
finite entropy, $\entm\mu p\le\jentm\mu pq$ and $\entm\mu q\le\jentm\mu qp$, so the sum of the two
conditional entropies lies between their maximum and twice it:
\[
\hm\mu pq\le\bigl(\jentm\mu pq-\entm\mu q\bigr)+\bigl(\jentm\mu qp-\entm\mu p\bigr)\le2\,\hm\mu pq .
\]

\begin{definition}\label{def:law-entropy}
For a set $\Lambda$ and a map $f\colon\Omega\to\Lambda$ the \emph{entropy of the law of $f$} is
\[
\lawent\mu f=\sum_{u\in\Lambda}\Bigl[\frac{\negml\bigl(\mu(f^{-1}(u))\bigr)}{\log2}\Bigr]_+
\in[0,\infty].
\]
\end{definition}

\section{Smoothing and the size obstruction}\label{sec:smoothing}

This section and \cref{sec:comparison} prove that under \hypH{} some real number has the comparison
property of \cref{def:comparison-property} (\cref{thm:energy-comparison}). This section contains three
of the ingredients: a smoothing inequality for Hadamard-valued maps on a finite set
(\cref{lem:smoothing}), the bound that \hypH{} places on the number of vertices of a regular
multigraph, or of a sparse symmetric kernel, satisfying one Poincar\'e bound in every Hadamard space
(\cref{prop:size}), and its consequence for translation kernels on the groups $(\F_2^k)^m$
(\cref{lem:translations}). The minimisers of \cref{lem:smoothing}(b) are used again in
\cref{sec:cone}. The barycentric smoothing of a lazy walk, the replacement of vertices by clouds of
ports and the iteration from a one-vertex graph are carried out for complete CAT(0) spaces in
\cite[Section~11.1.3, pp.~58--59]{OAI26tensors}; see also \cite[Theorem~1.5, p.~5]{MN13} on metric
Markov cotype and \cite[Theorem~3.2, p.~17]{MN14} for an iterative construction of expanders with
respect to a metric space.

\begin{definition}\label{def:cesaro}
Let $U$ be a finite set and $P\colon U\times U\to\R$, written $P_{ij}$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{lazy kernel} of $P$ is $L(P)_{ij}=(\delta_{ij}+P_{ij})/2$, where $\delta_{ij}=1$ if
$i=j$ and $\delta_{ij}=0$ otherwise. For $t\in\N$ the \emph{Ces\`aro average} of $P$ is
\[
\Ces t(P)_{ij}=\frac1t\sum_{h=0}^{t-1}\bigl(L(P)^{h+1}\bigr)_{ij},
\]
with matrix powers taken in the ring of real $U\times U$ matrices (so $\Ces0(P)=0$ by the convention
$x/0=0$).
\item Let $X$ be a metric space, $\iota$ a finite set, $w\colon\iota\to\R$ and $x\colon\iota\to X$. The
\emph{weighted variance} of $x$ is the function $V_{w,x}\colon X\to\R$,
$V_{w,x}(z)=\sum_{j\in\iota}w_j\,d(z,x_j)^2$.
\item For $k,m\in\N$ let $\F_2^k$ be the group of maps $\Fin k\to\F_2$ and $Q=Q_{m,k}$ the group of
maps $\Fin m\to\F_2^k$, both under pointwise addition. For a metric space $X$, $f\colon Q\to X$ and
$p\colon Q\to\R$ put
\[
V_Q(f)=\sum_{s\in Q}\sum_{s'\in Q}\frac1{\card Q}\cdot\frac1{\card Q}\,d(f(s),f(s'))^2,\qquad
E_p(f)=\sum_{s\in Q}\frac1{\card Q}\sum_{z\in Q}p(z)\,d(f(s),f(s+z))^2 .
\]
\end{enumerate}
\end{definition}

\subsection{Variance and smoothing}\label{sec:smoothing-variance}

For a Hadamard space $X$ we fix, for all $x,y\in X$, a point $m(x,y)$ with the properties of
\cref{def:hadamard}; thus $d(x,m(x,y))=d(m(x,y),y)=d(x,y)/2$ and $m(x,y)$ satisfies (CN).

\begin{lemma}\label{lem:smoothing}
Let $X$ be a Hadamard space.
\begin{enumerate}[label=(\alph*)]
\item For all $x_1,x_2,x_3,x_4\in X$,
\[
d(x_1,x_3)^2+d(x_2,x_4)^2\le d(x_1,x_2)^2+d(x_2,x_3)^2+d(x_3,x_4)^2+d(x_4,x_1)^2 .
\]
\item Let $\iota$ be a finite set, $w\colon\iota\to\R$ with $w_j\ge0$ for every $j$ and
$\sum_jw_j=1$, and $x\colon\iota\to X$. If $X$ is nonempty, there is $b\in X$ with
$V_{w,x}(b)\le V_{w,x}(z)$ for every $z\in X$. Every $b\in X$ with this property satisfies
$V_{w,x}(b)+d(z,b)^2\le V_{w,x}(z)$ for every $z\in X$.
\end{enumerate}
Assume moreover that $X$ is nonempty, and let $U$ be a finite set, $P$ a stochastic matrix on $U$,
$\pi\colon U\to\R$ with $\pi_i\ge0$ for every $i$ and $\pi$ stationary for $P$, and $s\in\N$ with
$s\ge1$.
\begin{enumerate}[label=(\alph*),resume]
\item For every $x\colon U\to X$ there is $y\colon U\to X$ with
\[
\sum_{i\in U}\pi_i\,d(x_i,y_i)^2+2s\,\kenergy\pi Py\le16\,\kenergy\pi{\Ces{2s}(P)}x .
\]
\item Let $D\colon U\times U\to\R$ with $D\ge0$, $\sum_{j}D(i,j)=\pi_i$ for every $i$ and
$\sum_iD(i,j)=\pi_j$ for every $j$, and let $\beta\ge0$ be such that
$\energy Dy\le\beta\,\kenergy\pi Py$ for every $y\colon U\to X$. Then for every $x\colon U\to X$
\[
\energy Dx\le96\Bigl(1+\frac{\beta}{2s}\Bigr)\kenergy\pi{\Ces{2s}(P)}x .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) are the quadrilateral and variance inequalities of Hadamard spaces. For (a), (CN) at
$m=m(x_1,x_3)$ seen from $x_2$ and from $x_4$, added twice, is combined with
$d(x_2,x_4)^2\le2d(x_2,m)^2+2d(x_4,m)^2$. For (b), write $V=V_{w,x}$; multiplying (CN) seen from
$x_j$ by $w_j$ and summing gives
\begin{equation}\label{eq:smoothing-mid}
V(m(z,z'))\le\tfrac12V(z)+\tfrac12V(z')-\tfrac14d(z,z')^2\qquad(z,z'\in X).
\end{equation}
As $V\ge0$ and $X\ne\emptyset$, $\inf V$ is a real number; if $V(z_k)<\inf V+1/(k+1)$, then \eqref{eq:smoothing-mid} gives
$d(z_k,z_l)^2\le2/(k+1)+2/(l+1)$, so $(z_k)$ is a Cauchy sequence, and its limit is a minimiser as $X$
is complete and $V$ continuous. If $b$ is a minimiser and $V(b)+(1-2^{-j})d(b,y)^2\le V(y)$ for every
$y$, which holds for $j=0$, then this inequality at $m(b,y)$ and \eqref{eq:smoothing-mid} at
$(b,y)$ give it for $j+1$; letting $j\to\infty$ proves the second assertion.

(c) Put $L=L(P)$. Then $L$ and its powers $L^k$ are stochastic and $\pi$ is stationary for them.
Define $y^0=x$ and, for $g\in\N$ and $l\in U$, let $y^{g+1}_l$ be a minimiser given by (b) of
$V_{L_{l\bullet},y^g}$, where $L_{l\bullet}$ is the row $j\mapsto L_{lj}$. Put
\[
q_g=\sum_{l}\pi_l\,V_{L_{l\bullet},y^g}(y^{g+1}_l),\qquad
u_g=\sum_i\pi_i\,d(x_i,y^g_i)^2,\qquad
M(k,g)=\sum_i\sum_l\pi_i(L^k)_{il}\,d(x_i,y^g_l)^2 .
\]
Then $q_g,u_g\ge0$, $u_0=0$, $M(0,g)=u_g$ and $M(k,0)=\kenergy\pi{L^k}x$. Writing
$L^{k+1}=L^kL$ gives $M(k+1,g)=\sum_i\sum_l\pi_i(L^k)_{il}V_{L_{l\bullet},y^g}(x_i)$, and by
stationarity of $\pi$ for $L^k$, $q_g=\sum_i\sum_l\pi_i(L^k)_{il}V_{L_{l\bullet},y^g}(y^{g+1}_l)$.
The second assertion of (b) for the minimiser $y^{g+1}_l$ at the point $x_i$, multiplied by
$\pi_i(L^k)_{il}\ge0$ and summed, gives $M(k,g+1)+q_g\le M(k+1,g)$ for $k,g\in\N$. Induction on $k$
gives $M(0,g+k)+\sum_{j<k}q_{g+j}\le M(k,g)$, and at $g=0$
\begin{equation}\label{eq:smoothing-u}
u_h+\sum_{g<h}q_g\le\kenergy\pi{L^h}x\qquad(h\in\N).
\end{equation}
By the definition of $\Ces{2s}(P)$, $\sum_{h=0}^{2s-1}\kenergy\pi{L^{h+1}}x=2s\,\kenergy\pi{\Ces{2s}(P)}x$.
We split the sum into $h<s$ and $s\le h<2s$. As $u_0=0$ and $u_s\ge0$, $\sum_{g<s}u_g\le\sum_{h<s}u_{h+1}$,
and $u_{h+1}\le\kenergy\pi{L^{h+1}}x$ by \eqref{eq:smoothing-u}. For $h<s$,
$\sum_{g<s}q_g\le\sum_{g<s+h+1}q_g\le\kenergy\pi{L^{s+h+1}}x$, again by \eqref{eq:smoothing-u}. Hence
$\sum_{g<s}(u_g+s\,q_g)\le2s\,\kenergy\pi{\Ces{2s}(P)}x$, and some $g<s$ satisfies
$u_g+s\,q_g\le2\,\kenergy\pi{\Ces{2s}(P)}x$. Put $y=y^g$.

For $l\in U$ and $z\in X$ we have $V_{L_{l\bullet},y}(z)=\tfrac12\bigl(d(z,y_l)^2+V_{P_{l\bullet},y}(z)\bigr)$
and $d(y_l,y_j)^2\le2d(y_l,z)^2+2d(z,y_j)^2$, so that
$\sum_jP_{lj}\,d(y_l,y_j)^2\le4V_{L_{l\bullet},y}(z)$. At $z=y^{g+1}_l$, multiplied by $\pi_l$ and summed
over $l$, this gives $\kenergy\pi Py\le4q_g$. Therefore
$u_g+2s\,\kenergy\pi Py\le u_g+8s\,q_g\le8(u_g+s\,q_g)\le16\,\kenergy\pi{\Ces{2s}(P)}x$.

(d) Let $y$ be given by (c) and write $u=\sum_i\pi_i\,d(x_i,y_i)^2$ and $E=\kenergy\pi{\Ces{2s}(P)}x$,
which is nonnegative as $\Ces{2s}(P)$ is stochastic. The triangle inequality along
$x_i,y_i,y_j,x_j$ gives $d(x_i,x_j)^2\le3\bigl(d(x_i,y_i)^2+d(y_i,y_j)^2+d(y_j,x_j)^2\bigr)$.
Multiplying by $D(i,j)\ge0$, summing and using the two marginal identities of $D$,
\[
\energy Dx\le3\bigl(2u+\energy Dy\bigr)\le6u+3\beta\,\kenergy\pi Py .
\]
By (c), $u\le16E$ and $s\,\kenergy\pi Py\le8E$, as both terms on its left are nonnegative. Hence
$\energy Dx\le96E+24\beta E/s\le96E+48\beta E/s=96(1+\beta/(2s))E$.
\end{proof}

\subsection{The size obstruction}\label{sec:smoothing-size}

\begin{proposition}\label{prop:size}
Assume \hypH{}.
\begin{enumerate}[label=(\alph*)]
\item Let $d\in\N$ with $d\ge1$, let $G=(V,a)$ be a regular multigraph of degree $d$ with
$\card V\ge2$, and let $b\ge1$ be a real number such that $G$ satisfies $\PB GXb$ for every Hadamard
space $X$. Then
\[
\lb\card V\le\bigl(4(\fl{3462\,b}+1)+1\bigr)\lb(d+1)\qquad\text{and}\qquad\lb\card V\le27701\,b\,\lb(d+1).
\]
\item Let $W$ be a finite set with $\card W\ge2$, let $P$ be a stochastic matrix on $W$ with
$P_{ij}=P_{ji}$ for all $i,j$, let $d\in\N$ with $d\ge1$ be such that for every $i\in W$ there are at
most $d$ elements $j\in W$ with $P_{ij}>0$, and let $b\ge1$ be a real number such that for every
Hadamard space $X$ and every $f\colon W\to X$
\[
\frac1{\card W^2}\sum_{i\in W}\sum_{j\in W}d(f(i),f(j))^2\le
\frac b{\card W}\sum_{i\in W}\sum_{j\in W}P_{ij}\,d(f(i),f(j))^2 .
\]
Then $\lb\card W\le110804\,b\,\lb(d+1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a regular multigraph $G'=(V',a')$ of degree $r\ge1$ with $N=\card{V'}$, the \emph{walk matrix}
$K(G')_{uv}=a'_{uv}/r$ is stochastic and symmetric, and the uniform law $\pi=1/N$ is stationary for
it. The positive entries of $L(K(G'))^h$ lie among those of $(I+a')^h$, whose row sums are
$(r+1)^h$, and the entries of $(I+a')^h$ are nondecreasing in $h$; so every row of $\Ces t(K(G'))$
has at most $(r+1)^t$ positive entries.

Smoothing on graphs. Let $X$ be a Hadamard space, $\gamma\ge0$ with $\PB{G'}X\gamma$, $s\ge1$
and $z\colon V'\to X$. The bound $\PB{G'}X\gamma$ says that the constant weight $D=1/N^2$, whose
marginals are $\pi$, satisfies $\energy Dy\le\gamma\,\kenergy\pi{K(G')}y$ for every $y$, and $X$ is
nonempty as $V'$ is; so \cref{lem:smoothing}(d), multiplied by $N^2$, gives
\begin{equation}\label{eq:size-smooth}
\sum_{u,v}d(z_u,z_v)^2\le96\Bigl(1+\frac\gamma{2s}\Bigr)N\sum_{u,v}\Ces{2s}(K(G'))_{uv}\,d(z_u,z_v)^2 .
\end{equation}

Rounding. Let $n\in\N$, let $S$ be a stochastic matrix on $V'$ and $c\in\N$ with $2c\le n$ such
that every row of $S$ has at most $c$ positive entries. Put $R_{uv}=\ceil{nS_{uv}/2}$, and
$M_{uv}=R_{uv}$ for $u\ne v$, $M_{uu}=n-\sum_{v\ne u}R_{uv}$. Since $R_{uv}\le nS_{uv}/2+1$ when
$S_{uv}>0$ and $R_{uv}=0$ otherwise, $\sum_vR_{uv}\le n/2+c\le n$. Hence $M$ has natural entries,
$R\le M$ entrywise, row sums $n$, it is symmetric when $S$ is, and $S_{uv}\le2M_{uv}/n$ when $n>0$.

Replacement of vertices. Let $G=(V,a)$ have degree $d$, $n=\card V$, and let $M$ be a symmetric
matrix of natural numbers on $V'$ with row sums $n$. Partitioning each fibre $\{u\}\times V$ into
blocks of sizes $M_{uv}$, $v\in V'$, and matching the block of $(u,v)$ with that of $(v,u)$ gives an
involution $\iota$ of $V'\times V$ with $\sum_iF(\iota(u,i)_1)=\sum_vM_{uv}F(v)$ for every
$F\colon V'\to\R$, where $p_1$ is the first coordinate of $p$. The \emph{step graph}
$\Sigma(G,G',M)$ on $V'\times V$ has adjacency
$\sigma(p,q)=[p_1=q_1]\,a(p_2,q_2)+[\iota(p)=q]\,d$, where $[\,\cdot\,]$ is $1$ or $0$; it is a
regular multigraph of degree $2d$, and for $x\colon V'\times V\to X$
\begin{equation}\label{eq:size-edges}
\sum_{p,q}\sigma(p,q)\,d(x_p,x_q)^2=I+d\,M_0,\qquad
I=\sum_{u\in V'}\sum_{i,j\in V}a_{ij}\,d(x_{(u,i)},x_{(u,j)})^2,\quad
M_0=\sum_pd(x_p,x_{\iota(p)})^2 .
\end{equation}

The step. Let $d\ge1$, let $G=(V,a)$ have degree $d$ and $n=\card V$, let $G'=(V',a')$ have
degree $2d$ and $N=\card{V'}$, let $s\ge1$ with $2(2d+1)^{2s}\le n$, and let $X$ be a Hadamard space
and $\beta,b,\gamma$ real numbers with $\PB GX\beta$, $1\le b$, $\beta\le b$, $0\le\gamma$ and
$\PB{G'}X\gamma$. The rounding applies to $S=\Ces{2s}(K(G'))$ with $c=(2d+1)^{2s}$ and gives $M$
with $\Ces{2s}(K(G'))\le2M/n$. We show that $\Sigma=\Sigma(G,G',M)$, a regular multigraph of degree
$2d$ with $Nn$ vertices, satisfies $\PB\Sigma X{6924\,b\,(1+\gamma/(2s))}$.

Let $x\colon V'\times V\to X$. In each fibre choose $j(u)\in V$ minimising
$j\mapsto\sum_id(x_{(u,j)},x_{(u,i)})^2$ and put $z_u=x_{(u,j(u))}$. By minimality and
$\PB GX\beta$, the deviation $V_0=\sum_pd(x_p,z_{p_1})^2$ satisfies $d\,V_0\le\beta I\le bI$. We use
the temporary notation
\[
S_x=\sum_{p,q}d(x_p,x_q)^2,\qquad S_z=\sum_{u,v}d(z_u,z_v)^2,\qquad
R_0=\sum_{u,v}M_{uv}\,d(z_u,z_v)^2,\qquad\rho=192\Bigl(1+\frac\gamma{2s}\Bigr).
\]
The triangle inequality along $z_{p_1},x_p,x_{\iota(p)},z_{\iota(p)_1}$, summed over $p$ with the
identity for $\iota$, gives $R_0\le3(2V_0+M_0)$, and along $x_p,z_{p_1},z_{q_1},x_q$ it gives
$S_x\le6Nn\,V_0+3n^2S_z$. By \eqref{eq:size-smooth} and $\Ces{2s}(K(G'))\le2M/n$, $nS_z\le\rho NR_0$.
Hence
\begin{align*}
S_x&\le6Nn\,V_0+3\rho Nn\,R_0\le Nn\bigl((6+18\rho)V_0+9\rho M_0\bigr),\\
d\,S_x&\le Nn\bigl((6+18\rho)\,b\,I+9\rho\,d\,M_0\bigr)\le Nn\,(6+18\rho)\,b\,(I+dM_0),
\end{align*}
using $b\ge1$. Since $6+18\rho=3462+3456\gamma/(2s)\le3462(1+\gamma/(2s))$, dividing by $d\,(Nn)^2$ and
using \eqref{eq:size-edges} gives
$S_x/(Nn)^2\le6924\,b(1+\gamma/(2s))\,(I+dM_0)/(Nn\cdot2d)$, which is the claimed bound.

Proof of (a). We first show: if $s\ge1$ and $2(2d+1)^{2s}\le\card V$, then $s\le3462\,b$. Suppose
instead $s>3462\,b$ and put $\gamma_*=6924\,b\,s/(s-3462\,b)$, so that $\gamma_*\ge0$ and
$6924\,b(1+\gamma_*/(2s))=\gamma_*$. The step provides for every regular multigraph $G'$ of degree
$2d$ a regular multigraph $F(G')$ of degree $2d$ with $\card V$ times as many vertices such that,
for every Hadamard space $X$ and every $\gamma\ge0$, $\PB{G'}X\gamma$ implies
$\PB{F(G')}X{6924\,b(1+\gamma/(2s))}$ (take $\beta=b$). Let $G_0$ be the graph on one vertex with
the single entry $2d$, which satisfies $\PB{G_0}X0$ and hence $\PB{G_0}X{\gamma_*}$, and put
$G_{k+1}=F(G_k)$. Induction gives $\PB{G_k}X{\gamma_*}$ for every $k$ and every Hadamard space $X$.
Inductively $\card{V(G_k)}=\card V^k\to\infty$, while all the graphs have degree $2d$ and the common
bound $\gamma_*$ for every Hadamard target. This contradicts \hypH{}.

Now put $s=\fl{3462\,b}+1>3462\,b$. The claim just shown gives $\card V<2(2d+1)^{2s}$. As
$2d+1\le(d+1)^2$ and $2\le d+1$, $2(2d+1)^{2s}\le(d+1)^{4s+1}$, so $\lb\card V\le(4s+1)\lb(d+1)$.
Finally $\lb(d+1)\ge0$ and $4s+1\le4(3462\,b+1)+1\le27701\,b$ as $b\ge1$.

Proof of (b). The rounding applied to $S=P$, $c=d$ and $n=2d$ gives a symmetric matrix $M$ with row
sums $2d$, the adjacency of a regular multigraph $G_P$ of degree $2d$ on $W$, with
$P_{ij}\le2M_{ij}/(2d)$. Hence the hypothesis of (b) gives $\PB{G_P}X{2b}$ for every Hadamard space
$X$. By (a), $\lb\card W\le27701\cdot2b\,\lb(2d+1)$, and $\lb(2d+1)\le2\lb(d+1)$.
\end{proof}

For a prime $p$ let $G_p$ be the Cayley multigraph of $\SL_3(\F_p)$ with the generators
$e_{ij}(\pm1)$ of \cref{sec:defs-heights}: its vertices are the elements of $\SL_3(\F_p)$, and the
entry at $(g,h)$ is the number of triples $(i,j,\varepsilon)$ with $i,j\in\Fin3$, $i\ne j$,
$\varepsilon\in\{1,-1\}$ and $h=g\,e_{ij}(\varepsilon)$. Since $h=g\,e_{ij}(\varepsilon)$ exactly
when $g=h\,e_{ij}(-\varepsilon)$, it is a regular multigraph of degree $12$.

\begin{corollary}\label{cor:sl3}
Assume \hypH. Let $c$ be a real number with $0<c<1/(27701\lb13)$. There is $p_0\in\N$ such that
for every prime $p\ge p_0$ there is a Hadamard space $X$ for which $\PB{G_p}X{c\log p}$ fails.
\end{corollary}

\begin{proof}
Put $p_0=\ceil{e^{1/c}}+2$ and let $p\ge p_0$ be prime, so that $b=c\log p\ge1$ and $p\ge2$.
The map $t\mapsto e_{01}(t)$ is injective, so $\card{\SL_3(\F_p)}\ge p$. If $\PB{G_p}Xb$ held for
every Hadamard space $X$, \cref{prop:size}(a) with $d=12$ would give
$\lb p\le\lb\card{\SL_3(\F_p)}\le27701\,c\log p\,\lb13<\log p$, whereas $\log p<\lb p$.
\end{proof}

\subsection{Entropy of translations}\label{sec:smoothing-translations}

The following consequence of \cref{prop:size}(b) bounds the dimension of $Q=Q_{m,k}$ of
\cref{def:cesaro}(c) by the entropy of a law of increments whose energy controls the variance. It is
applied in \cref{sec:comparison} to the law produced by a walk on cells and lamps.

\begin{lemma}\label{lem:translations}
Assume \hypH{}. Let $k,m\in\N$ with $km\ge1$, let $p$ be a law on $Q=Q_{m,k}$ and $K_0\ge1$ a real
number such that $V_Q(f)\le K_0\,E_p(f)$ for every Hadamard space $X$ and every $f\colon Q\to X$. Then
\[
km\le221608\,K_0\bigl(8K_0(\ent p+1)+2\bigr).
\]
\end{lemma}

\begin{proof}
Two elementary facts are used. First, for every metric space $X$, $f\colon Q\to X$ and $z\in Q$,
\begin{equation}\label{eq:translations-shift}
\sum_{s\in Q}\frac1{\card Q}\,d(f(s),f(s+z))^2\le4V_Q(f),
\end{equation}
by $d(f(s),f(s+z))^2\le2d(f(s),f(t))^2+2d(f(t),f(s+z))^2$ averaged over $t\in Q$, as $s\mapsto s+z$
is a bijection of $Q$. Second, for a law $p$ on a finite set and $\theta>0$,
\begin{equation}\label{eq:translations-tail}
\sum_{z:\,p(z)<2^{-\theta}}p(z)\le\frac{\ent p}\theta ,
\end{equation}
because $p(z)\theta\le\negml(p(z))/\log2$ when $0<p(z)<2^{-\theta}$ and every term
$\negml(p(z))/\log2$ is nonnegative.

Put $\theta=8K_0(\ent p+1)>0$, which uses $\ent p\ge0$. Put $G=\{z:p(z)\ge2^{-\theta}\}$,
$\tau=\sum_{z\notin G}p(z)$, and $p'(z)=p(z)\mathbf1_G(z)+\tau\mathbf1_{\{0\}}(z)$. Then $p'$ is a
law and, by \eqref{eq:translations-tail}, $\tau\le\ent p/\theta\le1/(8K_0)$. For every Hadamard space
$X$ and $f\colon Q\to X$, the increment $0$ contributes nothing to $E_p(f)$ or $E_{p'}(f)$, so by
\eqref{eq:translations-shift} $E_p(f)\le E_{p'}(f)+4\tau V_Q(f)$. Since $4K_0\tau\le1/2$, the
hypothesis gives $V_Q(f)\le K_0E_{p'}(f)+V_Q(f)/2$, that is $V_Q(f)\le2K_0E_{p'}(f)$.

Let $P_{ss'}=p'(s'-s)$ on $Q$. It is stochastic, as $s'\mapsto s'-s$ is a bijection, and symmetric, as
$s'-s=s-s'$ in $Q$. The positive entries of the row of $s$ lie in $s+(G\cup\{0\})$, and $G$ has at
most $2^\theta$ elements, each carrying mass at least $2^{-\theta}$; so every row has at most
$c=\fl{2^\theta}+1$ positive entries. Moreover $V_Q(f)=\card Q^{-2}\sum_{s,s'}d(f(s),f(s'))^2$ and
$E_{p'}(f)=\card Q^{-1}\sum_{s,s'}P_{ss'}\,d(f(s),f(s'))^2$, so $P$ satisfies the inequality of
\cref{prop:size}(b) with $b=2K_0\ge1$. As $\card Q=2^{km}\ge2$, \cref{prop:size}(b) gives
$km=\lb\card Q\le110804\cdot2K_0\,\lb(c+1)$. Finally $c+1\le2^\theta+2\le2^{\theta+2}$, so
$\lb(c+1)\le\theta+2$, and $110804\cdot2K_0(\theta+2)=221608\,K_0(8K_0(\ent p+1)+2)$.
\end{proof}

\section{From energy to conditional information}\label{sec:comparison}

This section proves \cref{thm:energy-comparison}: under \hypH{} some $C>0$ has the comparison property
of \cref{def:comparison-property}. The theorem is used in \cref{sec:partitions} and in
\cref{sec:sofic}. Its core is a kernel version (\cref{def:kernel-comparison}), proved by a
common colouring (\cref{lem:coloring}), a walk on cells and lamps (\cref{prop:lamps}) and its
entropy (\cref{lem:walk-entropy}), with the dimension bound of \cref{lem:translations}.

Throughout, for a finite set $\Omega$ and $r\in\N$ we write $\Omega^r$ for the set of maps
$\Fin r\to\Omega$, and for $\nu\colon\Omega\to\R$ and $D\colon\Omega\times\Omega\to\R$ we put
\[
\nu^{\otimes r}(u)=\prod_{i\in\Fin r}\nu(u_i),\qquad D^{\otimes r}(u,u')=\prod_{i\in\Fin r}D(u_i,u'_i)
\qquad(u,u'\in\Omega^r).
\]
If $\nu$ is a law, so is $\nu^{\otimes r}$, and if $D$ is stochastic, so is $D^{\otimes r}$.

\begin{definition}\label{def:kernel-comparison}
A real number $C$ has the \emph{kernel comparison property} if for every finite set $\Omega$, every
law $\nu$ on $\Omega$, all stochastic matrices $P,D$ on $\Omega$ for which $\nu$ is stationary and
every real $\beta\ge1$ such that $\kenergy\nu Df\le\beta\,\kenergy\nu Pf$ for every Hadamard space $X$
and every $f\colon\Omega\to X$,
\[
\kent\nu D\le C\beta\bigl(1+\kent\nu P\bigr).
\]
\end{definition}

\subsection{A common colouring}\label{sec:comparison-coloring}

\begin{lemma}\label{lem:coloring}
Let $\Omega$ be a finite set, $\nu$ a law on $\Omega$ and $D$ a stochastic matrix on $\Omega$ with
$\kent\nu D>0$. There is $R_0\in\N$ such that for every $r\in\N$ with $r\ge R_0$, with
$k=\fl{r\kent\nu D/4}$, there are a map $\kappa\colon\Omega^r\to\F_2^k$ and a set
$G\subseteq\Omega^r$ such that
\[
\frac1{\card{\F_2^k}}\le4\sum_{u'\in\Omega^r}D^{\otimes r}(u,u')\,\bigl[\kappa(u')=z\bigr]
\quad\text{for all }u\in G\text{ and }z\in\F_2^k,
\qquad
\frac12\le\sum_{u\in G}\nu^{\otimes r}(u),
\]
where $[\kappa(u')=z]$ is $1$ if $\kappa(u')=z$ and $0$ otherwise.
\end{lemma}

\begin{proof}
We use Chebyshev's inequality for a sum of independent coordinates: for finite sets $A$ and
$\iota$, a law $\mu$ on $A$, maps $g_i\colon A\to\R$ with means $\bar g_i=\sum_a\mu(a)g_i(a)$ and
$t>0$,
\begin{equation}\label{eq:coloring-cheb}
\sum_{u\in A^\iota}\mu^{\otimes\iota}(u)\,\Bigl[t\le\Bigl|\sum_i(g_i(u_i)-\bar g_i)\Bigr|\Bigr]
\le\frac1{t^2}\sum_i\sum_a\mu(a)(g_i(a)-\bar g_i)^2 .
\end{equation}

Many rows are spread out. Write $h=\kent\nu D$. On $\Omega\times\Omega$ let
$w(a)=\nu(a_1)D(a_1,a_2)$, a law, and $\xi(a)=-\lb D(a_1,a_2)$. Then $\sum_aw(a)\xi(a)=h$; let
$v=\sum_aw(a)(\xi(a)-h)^2$. For $\theta\in\R$ and $u\in\Omega^r$ put
\[
\mathrm{bad}_\theta(u)=\sum_{u'\in\Omega^r}D^{\otimes r}(u,u')\Bigl[\sum_i\xi(u_i,u'_i)<\theta\Bigr].
\]
Identifying pairs $(u,u')$ with maps $\Fin r\to\Omega\times\Omega$, so that
$\nu^{\otimes r}(u)D^{\otimes r}(u,u')=w^{\otimes r}$, and noting that $\sum_i\xi<3rh/4$ implies
$\abs{\sum_i(\xi-h)}\ge rh/4$, \eqref{eq:coloring-cheb} with $t=rh/4$ gives for $r\ge1$
\begin{equation}\label{eq:coloring-bad}
\sum_{u}\nu^{\otimes r}(u)\,\mathrm{bad}_{3rh/4}(u)\le\frac{16v}{rh^2}.
\end{equation}
If $\mathrm{bad}_\theta(u)\le1/2$, then the weights
$c_u(u')=D^{\otimes r}(u,u')\,[D^{\otimes r}(u,u')\le2^{-\theta}]$ satisfy $1/2\le\sum_{u'}c_u(u')\le1$
and $0\le c_u(u')\le2^{-\theta}$, since $\lb D^{\otimes r}(u,u')=-\sum_i\xi(u_i,u'_i)\le-\theta$
whenever $\sum_i\xi(u_i,u'_i)\ge\theta$ and $D^{\otimes r}(u,u')>0$.

Random colourings. Let $\iota$ be a finite set, $c\colon\iota\to\R$ with $0\le c_i\le E$,
$E\ge0$ and $1/2\le\sum_ic_i\le1$, and let $z\in\F_2^k$ and $q=\card{\F_2^k}=2^k$. Under the uniform
law on colourings $\kappa\colon\iota\to\F_2^k$, the mass $\sum_ic_i[\kappa_i=z]$ has mean
$\sum_ic_i/q\ge1/(2q)$, and its $i$th term has variance at most $c_i^2/q$, with
$\sum_ic_i^2\le E\sum_ic_i\le E$. If the mass is below $1/(4q)$ its deviation from the mean is at
least $1/(4q)$, so \eqref{eq:coloring-cheb} gives
\begin{equation}\label{eq:coloring-fail}
\sum_{\kappa}q^{-\card\iota}\Bigl[\sum_ic_i[\kappa_i=z]<\frac1{4q}\Bigr]\le16qE .
\end{equation}

Choice of $R_0$ and of the colouring. Put $R_0=\ceil{128v/h^2+24/h}+1$ and let $r\ge R_0$; then
$128v\le rh^2$ and $24\le rh$. Let $k=\fl{rh/4}$, $q=2^k$, $\theta_0=3rh/4$ and $E=2^{-\theta_0}$. By
\eqref{eq:coloring-bad} and $16v/(rh^2)\le1/8$, the set $G_0$ of $u$ with
$\mathrm{bad}_{\theta_0}(u)\le1/2$ has $\sum_{u\in G_0}\nu^{\otimes r}(u)\ge3/4$. For $u\in G_0$,
\eqref{eq:coloring-fail} with $\iota=\Omega^r$ and the weights $c_u$, summed over the $q$ colours,
bounds the probability that some colour receives $c_u$-mass below $1/(4q)$ by $16q^2E$. Averaging
over $u$, some colouring $\kappa\colon\Omega^r\to\F_2^k$ has failing $\nu^{\otimes r}$-mass in $G_0$
at most $16q^2E=16\cdot2^{2k-3rh/4}\le16/64=1/4$, as $2k-3rh/4\le-rh/4\le-6$. Let $G$ be the set of
$u\in G_0$ for which no colour fails. Then $\sum_{u\in G}\nu^{\otimes r}(u)\ge1/2$, and for $u\in G$
and every $z$,
\[
\frac1{4q}\le\sum_{u'}c_u(u')\,[\kappa(u')=z]\le\sum_{u'}D^{\otimes r}(u,u')\,[\kappa(u')=z],
\]
which is the first assertion after multiplication by $4$.
\end{proof}

\subsection{A walk on cells and lamps}\label{sec:comparison-lamps}

The energy comparison of $D$ against $P$ concerns maps on $\Omega$, while \cref{lem:translations}
needs a translation kernel on a group $Q$ whose dimension $km$ is at least of the order of $r\kent\nu D$. The
walk on cells and lamps connects the two. Its state is a configuration $u\in\Omega^r$ of $r$ cells
and a lamp configuration $s\in Q$; a cell moves by one step of $P$, and a lamp $J$ adds the colour
$\kappa(u)$ of the present cells. For a map $f$ of the lamps alone, the resampling coupling, which
replaces the lamps by a uniform configuration when the cells lie in the good set $G$ of
\cref{lem:coloring}, has energy at least $V_Q(f)/2$; the common colouring and the energy comparison
bound this energy by that of the walk, and smoothing passes to a Ces\`aro average of the walk, which
acts on $f$ as the translation kernel of its lamp weight. The entropy of that weight is at most the
information produced by $T$ steps of the walk, which \cref{lem:walk-entropy}(e) bounds essentially by
$T(1+\kent\nu P)$; the number of steps $T=2\ceil{mr\beta}$ is chosen so that the factor
$1+60mr\beta/T$ that \cref{lem:smoothing}(d) produces from \cref{prop:lamps}(b) stays bounded.

\begin{definition}\label{def:lamp-walk}
Let $\Omega$ be a finite set, $r,m,k\in\N$, $Q=Q_{m,k}$ as in \cref{def:cesaro}(c) and
$S=\Omega^r\times Q$. For $J\in\Fin m$ and $z\in\F_2^k$ let $e_J(z)\in Q$ be the map with value $z$ at
$J$ and $0$ elsewhere, and for $u\in\Omega^r$, $c\in\Fin r$ and $y\in\Omega$ let $u[c\mapsto y]$ be
$u$ with the value at $c$ replaced by $y$. Put $w_{\mathrm c}=(1-1/r)(1/r)$ and
$w_{\mathrm l}=(1/r)(1/m)$.
\begin{enumerate}[label=(\alph*)]
\item For a matrix $P$ on $\Omega$ and $\kappa\colon\Omega^r\to\F_2^k$, the \emph{walk on cells and
lamps} is the matrix $W=W(P,\kappa)$ on $S$ with
\[
W\bigl((u,s),q\bigr)=w_{\mathrm c}\sum_{c\in\Fin r}\sum_{y\in\Omega}P(u_c,y)\,
\bigl[q=(u[c\mapsto y],s)\bigr]+w_{\mathrm l}\sum_{J\in\Fin m}\bigl[q=(u,s+e_J(\kappa(u)))\bigr].
\]
\item For $\nu\colon\Omega\to\R$ let $\nu_S(u,s)=\nu^{\otimes r}(u)/\card Q$ on $S$. For
$G\subseteq\Omega^r$ the \emph{resampling coupling} is the weight $\Xi_G$ on $S\times S$ with
$\Xi_G\bigl((u,s),(u',s')\bigr)=\nu_S(u,s)\,[u'=u]/\card Q$ if $u\in G$ and
$\Xi_G\bigl((u,s),(u',s')\bigr)=\nu_S(u,s)\,[(u',s')=(u,s)]$ if $u\notin G$.
\item For a matrix $M$ on $S$ and $\nu\colon\Omega\to\R$ the \emph{lamp weight} $p_{M,\nu}$ is
given by
$p_{M,\nu}(z)=\sum_{u\in\Omega^r}\nu^{\otimes r}(u)\sum_{u'\in\Omega^r}M\bigl((u,0),(u',z)\bigr)$ for
$z\in Q$. It is a law when $M$ is stochastic and $\nu$ is a law.
\end{enumerate}
\end{definition}

For finite sets $A$ and $\iota$, $u,u'\in A^\iota$ and $T\subseteq\iota$ we write $u\triangleleft_Tu'$ for the element of $A^\iota$
equal to $u'_i$ for $i\in T$ and to $u_i$ for $i\notin T$, and for $w\colon A\times A\to\R$ we put
$w^{\otimes\iota}(u,u')=\prod_{i\in\iota}w(u_i,u'_i)$.

\begin{proposition}\label{prop:lamps}
\begin{enumerate}[label=(\alph*)]
\item Let $A$ and $\iota$ be finite sets, $w\colon A\times A\to\R$ with $w(a,b)\ge0$ and
$w(a,b)=w(b,a)$ for all $a,b$, $X$ a Hadamard space, $F\colon A^\iota\to X$ and $T\subseteq\iota$. Then
\[
\sum_{u,u'\in A^\iota}w^{\otimes\iota}(u,u')\,d\bigl(F(u),F(u\triangleleft_Tu')\bigr)^2\le
\sum_{c\in T}\sum_{u,u'\in A^\iota}w^{\otimes\iota}(u,u')\,d\bigl(F(u),F(u\triangleleft_{\{c\}}u')\bigr)^2 .
\]
\end{enumerate}
Let $\Omega$ be a finite set, $\nu$ a law on $\Omega$, $P,D$ stochastic matrices on $\Omega$ with
$\nu$ stationary for $D$ and $\nu_xD_{xy}=\nu_yD_{yx}$ for all $x,y$, and $\beta\ge1$ a real number
such that $\kenergy\nu Df\le\beta\,\kenergy\nu Pf$ for every Hadamard space $X$ and every
$f\colon\Omega\to X$. Let $r,m,k\in\N$ with $r\ge2$ and $m\ge1$, let $\kappa\colon\Omega^r\to\F_2^k$
and $G\subseteq\Omega^r$ be such that
$1/\card{\F_2^k}\le4\sum_{u'}D^{\otimes r}(u,u')[\kappa(u')=z]$ for all $u\in G$ and
$z\in\F_2^k$, and let $S$, $Q$, $W=W(P,\kappa)$, $\nu_S$ and $\Xi_G$ be as in
\cref{def:lamp-walk}.
\begin{enumerate}[label=(\alph*),resume]
\item For every Hadamard space $X$ and every $F\colon S\to X$,
$\energy{\Xi_G}F\le60\,m\,r\,\beta\;\kenergy{\nu_S}WF$.
\item Assume moreover that $\nu$ is stationary for $P$ and $\sum_{u\in G}\nu^{\otimes r}(u)\ge1/2$, and
let $T=2\ceil{mr\beta}$ and $p=p_{\Ces T(W),\nu}$. Then for every Hadamard space $X$ and every
$f\colon Q\to X$,
\[
V_Q(f)\le5952\,E_p(f).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Write $W(u,u')=w^{\otimes\iota}(u,u')$, and for $T\subseteq\iota$ let $\sigma_T$ be the map
$(u,u')\mapsto(u\triangleleft_Tu',u'\triangleleft_Tu)$ of $A^\iota\times A^\iota$. It is an
involution and preserves $W$, because $w$ is symmetric; hence $\sum W\cdot\Phi\circ\sigma_T=\sum W\cdot\Phi$
for every $\Phi\colon A^\iota\times A^\iota\to\R$. We argue by induction on $T$; for $T=\emptyset$ both
sides vanish. Let $c\notin T$ and, for $(u,u')$, consider the four points
\[
x_1=F(u),\quad x_2=F(u\triangleleft_{\{c\}}u'),\quad x_3=F(u\triangleleft_{T\cup\{c\}}u'),\quad
x_4=F(u\triangleleft_Tu').
\]
Multiply \cref{lem:smoothing}(a) for them by $W(u,u')\ge0$ and sum over $(u,u')$; write $A_{ij}$ for
the resulting sum of $W\,d(x_i,x_j)^2$. Under $\sigma_{\{c\}}$ the pair $(x_2,x_4)$ becomes $(x_1,x_3)$,
since $(u\triangleleft_{\{c\}}u')\triangleleft_T(u'\triangleleft_{\{c\}}u)=u\triangleleft_{T\cup\{c\}}u'$
when $c\notin T$; so $A_{24}=A_{13}$. In the same way $\sigma_{\{c\}}$ carries $(x_1,x_4)$ to
$(x_2,x_3)$, so $A_{23}=A_{41}$, and $\sigma_T$ carries $(x_1,x_2)$ to $(x_4,x_3)$, so $A_{34}=A_{12}$.
The summed inequality $A_{13}+A_{24}\le A_{12}+A_{23}+A_{34}+A_{41}$ thus becomes
$A_{13}\le A_{12}+A_{41}$. Here $A_{13}$ is the left side for $T\cup\{c\}$, $A_{12}$ is the term of $c$,
and $A_{41}$ is the left side for $T$, which is bounded by the induction hypothesis.

(b) For $u\in\Omega^r$ write $F_u=F(u,\cdot)\colon Q\to X$, and $\varepsilon_J(u)=e_J(\kappa(u))$. The
proof applies (a) twice, to two product structures, and joins them by a path of three steps:
\[
\begin{array}{lll}
\text{lamps:}&A=\F_2^k,\ \iota=\Fin m,\ A^\iota=Q,&\text{one-coordinate moves }s\mapsto s+e_J(z);\\
\text{cells:}&A=\Omega,\ \iota=\Fin r,\ A^\iota=\Omega^r,&\text{one-coordinate moves }u\mapsto u[c\mapsto y];
\end{array}
\]
\[
\begin{array}{ccc}
(u,s)&\xrightarrow{\ \text{cells}\ }&(u',s)\\
&&\Big\downarrow{\scriptstyle\text{lamp }J}\\
(u,s+\varepsilon_J(u'))&\xleftarrow{\ \text{cells}\ }&(u',s+\varepsilon_J(u'))
\end{array}
\]
By the definition of $\Xi_G$, pairs with $u\notin G$ have equal endpoints, and
$\energy{\Xi_G}F=\sum_{u\in G}\nu^{\otimes r}(u)\,V_Q(F_u)$.

Lamps. Apply (a) with $A=\F_2^k$, $\iota=\Fin m$, constant weight $w=\card{\F_2^k}^{-2}$, the map
$F_u$ and $T=\Fin m$. Then $w^{\otimes m}=\card Q^{-2}$, $s\triangleleft_{\Fin m}s'=s'$, and
$s\triangleleft_{\{J\}}s'=s+e_J(s'_J-s_J)$; summing over $s'$ and substituting $z=s'_J-s_J$ gives
\[
V_Q(F_u)\le\sum_{J\in\Fin m}\sum_{s\in Q}\frac1{\card Q}\sum_{z\in\F_2^k}\frac1{\card{\F_2^k}}\,
d\bigl(F_u(s),F_u(s+e_J(z))\bigr)^2 .
\]
For $u\in G$ and $\varphi\ge0$ on $\F_2^k$, multiplying the colour inequality by $\varphi(z)$ and
summing over $z$ gives $\sum_z\card{\F_2^k}^{-1}\varphi(z)\le4\sum_{u'}D^{\otimes r}(u,u')\varphi(\kappa(u'))$.
With this, extending the sum over $u$ from $G$ to $\Omega^r$, and writing
$\omega(u,u')=\nu^{\otimes r}(u)D^{\otimes r}(u,u')$,
\begin{equation}\label{eq:lamps-A}
\energy{\Xi_G}F\le4\sum_{u,u'}\omega(u,u')\sum_J\sum_s\frac1{\card Q}\,
d\bigl(F(u,s),F(u,s+\varepsilon_J(u'))\bigr)^2 .
\end{equation}
Routing. By the triangle inequality along the three-step path displayed above, each squared distance
in \eqref{eq:lamps-A} is at most three times the sum of the squared lengths of the three steps.
Summed over $s$, the third step gives the same as the first, by the substitution
$s\mapsto s+\varepsilon_J(u')$; summed over $J$, each gives a factor $m$. In the middle step,
$\sum_u\omega(u,u')=\nu^{\otimes r}(u')$ by stationarity of $\nu$ for $D$. Hence the right side of
\eqref{eq:lamps-A} is at most $12(2mE'+E_l)$, where
\[
E'=\sum_s\frac1{\card Q}\sum_{u,u'}\omega(u,u')\,d(F(u,s),F(u',s))^2,\qquad
E_l=\sum_J\sum_{(u,s)\in S}\nu_S(u,s)\,d\bigl(F(u,s),F(u,s+\varepsilon_J(u))\bigr)^2 .
\]
Cells. Fix $s\in Q$ and apply (a) with $A=\Omega$, $\iota=\Fin r$, $w(x,y)=\nu_xD_{xy}$, which is
symmetric by hypothesis, so that $w^{\otimes r}=\omega$, the map $u\mapsto F(u,s)$ and $T=\Fin r$.
Then $u\triangleleft_{\{c\}}u'=u[c\mapsto u'_c]$, and summing out the coordinates of $u'$ other than
$c$, as $D$ is stochastic,
\[
\sum_{u,u'}\omega(u,u')\,d(F(u,s),F(u',s))^2\le\sum_{c\in\Fin r}\sum_u\nu^{\otimes r}(u)\sum_{y}D(u_c,y)\,
d\bigl(F(u,s),F(u[c\mapsto y],s)\bigr)^2 .
\]
For any matrix $K$ on $\Omega$, integrating the coordinate $u_c$ against $\nu$ writes
$\sum_u\nu^{\otimes r}(u)\sum_yK(u_c,y)\,d(F(u,s),F(u[c\mapsto y],s))^2$ as
$\sum_u\nu^{\otimes r}(u)\,\kenergy\nu K{F(u[c\mapsto\cdot],s)}$. Applying this to $K=D$, the
hypothesis to each map $x\mapsto F(u[c\mapsto x],s)$, and this again to $K=P$, we obtain
$E'\le\beta E_c$ with
\[
E_c=\sum_{c\in\Fin r}\sum_{(u,s)\in S}\nu_S(u,s)\sum_yP(u_c,y)\,d\bigl(F(u,s),F(u[c\mapsto y],s)\bigr)^2 .
\]
Constants. So $\energy{\Xi_G}F\le12(2m\beta E_c+E_l)$. Expanding the definition of $W$,
$\kenergy{\nu_S}WF=w_{\mathrm c}E_c+w_{\mathrm l}E_l$, with $E_c,E_l\ge0$. Since $r\ge2$,
$w_{\mathrm c}\ge1/(2r)$, so $E_c\le2r\,\kenergy{\nu_S}WF$, and $w_{\mathrm l}=1/(rm)$, so
$E_l\le rm\,\kenergy{\nu_S}WF$. Hence $\energy{\Xi_G}F\le12(4mr\beta+rm)\kenergy{\nu_S}WF\le60mr\beta\,\kenergy{\nu_S}WF$,
as $\beta\ge1$.

(c) Since $r\ge1$ and $m\ge1$, the matrix $W$ is stochastic, as $r\,w_{\mathrm c}+m\,w_{\mathrm l}=1$,
and $\nu_S$ is stationary for $W$: a cell move at $c$ preserves $\nu^{\otimes r}$ by stationarity of
$\nu$ for $P$ in the coordinate $c$, and a lamp move is a translation of $Q$ for fixed $u$. The
weight $\Xi_G$ is nonnegative with both marginals equal to $\nu_S$. Put $s_0=\ceil{mr\beta}\ge1$, so
$T=2s_0$, let $X$ be a Hadamard space and $f\colon Q\to X$; $X$ is nonempty as it contains $f(0)$.
By (b), \cref{lem:smoothing}(d) applies on $S$ with $\pi=\nu_S$, the matrix $W$, the weight $\Xi_G$,
the constant $60mr\beta$ and $s=s_0$, to the map $F(u,s)=f(s)$; as $s_0\ge mr\beta$,
\[
\energy{\Xi_G}F\le96\Bigl(1+\frac{60mr\beta}{2s_0}\Bigr)\kenergy{\nu_S}{\Ces T(W)}F\le96\cdot31\,
\kenergy{\nu_S}{\Ces T(W)}F .
\]
On the left, $F_u=f$ for every $u$, so
$\energy{\Xi_G}F=\bigl(\sum_{u\in G}\nu^{\otimes r}(u)\bigr)V_Q(f)\ge V_Q(f)/2$. On the right, call
a matrix $M$ on $S$ translation invariant if $M((u,s+t),(u',s'+t))=M((u,s),(u',s'))$ for all
$u,u',s,s',t$. The matrix $W$ is translation invariant, and the class of translation invariant matrices
contains the identity and is closed under $L(\cdot)$, products, powers and Ces\`aro averages, so
$\Ces T(W)$ is translation invariant. For translation invariant $M$, substituting $s'=s+z$ and using
$M((u,s),(u',s+z))=M((u,0),(u',z))$,
\[
\kenergy{\nu_S}MF=\sum_{s}\frac1{\card Q}\sum_z p_{M,\nu}(z)\,d(f(s),f(s+z))^2=E_{p_{M,\nu}}(f).
\]
Therefore $V_Q(f)/2\le2976\,E_p(f)$.
\end{proof}

\subsection{The information cost of the walk}\label{sec:comparison-entropy}

\begin{lemma}\label{lem:walk-entropy}
\begin{enumerate}[label=(\alph*)]
\item Let $\alpha$ be a finite set, $p$ a law on $\alpha$ and $\ell\colon\alpha\to\R$ with
$\sum_a2^{-\ell(a)}\le1$. Then $\ent p\le\sum_ap(a)\ell(a)$.
\item Let $\alpha$ be a finite set, $I$ a finite set of indices, and for $i\in I$ let $c_i\ge0$ and
$p_i$ a law on $\alpha$. Then
$\ent{\sum_{i\in I}c_ip_i}\le\sum_{i\in I}\bigl(c_i\ent{p_i}+\negml(c_i)/\log2\bigr)$.
\item Let $\alpha,\alpha'$ be finite sets, $x$ a law on $\alpha$ and $K\colon\alpha\times\alpha'\to\R$
such that $K(a,\cdot)$ is a law for every $a$. Then
$\ent{\sum_ax(a)K(a,\cdot)}\le\ent x+\sum_ax(a)\ent{K(a,\cdot)}$.
\item Let $\Omega$ be a finite set, $\nu\colon\Omega\to\R$ with $\nu\ge0$, and $P$ a stochastic matrix on
$\Omega$ for which $\nu$ is stationary. Then $\kent\nu{P^n}\le n\,\kent\nu P$ for every $n\in\N$.
\item Let $\Omega$ be a finite set, $\nu$ a law on $\Omega$, $P$ a stochastic matrix on $\Omega$ for
which $\nu$ is stationary, $r,m,k\in\N$ with $r\ge1$ and $m\ge1$, $\kappa\colon\Omega^r\to\F_2^k$
any map, $W=W(P,\kappa)$, $T\in\N$ with $T\ge1$, and $\theta=1/(2r)$. Then
\[
\ent{p_{\Ces T(W),\nu}}\le\lb T+\Bigl(r\,\ent\nu+T\bigl(1+\kent\nu P\bigr)
+(T\theta+1)\bigl(r+\lb m+\lb(T+1)\bigr)\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) to (d) are standard information inequalities: (a) is the Gibbs inequality for the
subprobability $2^{-\ell}$, from $\negml(t)\le-t\log q+(q-t)$ for $q>0$, $t\ge0$; (b) follows from the
subadditivity $\negml(\sum_jt_j)\le\sum_j\negml(t_j)$ for $t_j\ge0$ and the identity
$\negml(ct)=c\,\negml(t)+t\,\negml(c)$; (c) is (b) with $I=\alpha$, $c_a=x(a)$ and $p_a=K(a,\cdot)$;
and (d) follows by induction on $n$ from (c) applied to the rows $\sum_y(P^n)_{xy}P_{y\bullet}$ of
$P^{n+1}$, with $\sum_x\nu_x(P^n)_{xy}=\nu_y$.

(e) We use the notation of \cref{def:lamp-walk}, write $xM$ for the vector $q\mapsto\sum_px(p)M(p,q)$
for $x\colon S\to\R$ and a matrix $M$ on $S$, and say that $x$ has \emph{cell marginal}
$\nu^{\otimes r}$ if $\sum_sx(u,s)=\nu^{\otimes r}(u)$ for every $u$. Put $\mathcal J=\kent\nu P\ge0$.

Decomposition of the lazy walk. For $\gamma\colon\Fin r\to\N$ let $\Pi_\gamma$ be the matrix on
$S$ with $\Pi_\gamma((u,s),(u',s'))=\prod_i(P^{\gamma_i})(u_i,u'_i)\,[s'=s]$, which moves every cell
$i$ by $\gamma_i$ steps of $P$ and leaves the lamps unchanged; then $\Pi_\gamma\Pi_{\gamma'}=\Pi_{\gamma+\gamma'}$
and $\Pi_0=1$. Let $\Lambda_J((u,s),q)=[q=(u,s+e_J(\kappa(u)))]$ and $\Lambda=\frac1m\sum_J\Lambda_J$.
Writing $\delta_c$ for the indicator of $c$, the cell move at $c$ is $\Pi_{\delta_c}$, so
$W=w_{\mathrm c}\sum_c\Pi_{\delta_c}+w_{\mathrm l}\sum_J\Lambda_J$ and
\[
L(W)=(1-\theta)R+\theta\Lambda,\qquad
R=\frac{1/2}{1-\theta}\,\Pi_0+\sum_{c\in\Fin r}\frac{w_{\mathrm c}/2}{1-\theta}\,\Pi_{\delta_c},
\]
since $w_{\mathrm l}/2=\theta/m$; the coefficients of $R$ are nonnegative with sum $1$, so $R$ and
$\Lambda$ are stochastic. For matrices with $L=aR+b\Lambda$, induction on $n$ gives
\begin{equation}\label{eq:walk-expand}
L^n=a^nR^n+\sum_{t<n}b\,a^{n-1-t}\,L^t\Lambda R^{n-1-t}.
\end{equation}
Expanding by the last lamp update in this way, the walk splits into blocks of cell moves between
successive lamp updates.

Blocks without lamps. Between successive lamp updates the cell operators commute, so a block is
determined by the multiplicities of its cell moves; we encode these multiplicities, not the ordered
list of cell choices. Let $x$ be a law on $S$ with cell marginal $\nu^{\otimes r}$ and $n\in\N$. We
show
\begin{equation}\label{eq:walk-block}
\ent{xR^n}\le\ent x+n(1+\mathcal J)+r .
\end{equation}
Expanding $R^n$ as a sum over words $w\in(\{\ast\}\cup\Fin r)^n$, with $\Pi_{\delta_\ast}=\Pi_0$, the
multiplicativity of $\Pi$ gives $R^n=\sum_\gamma v(\gamma)\Pi_\gamma$, where $\gamma$ runs over maps
$\Fin r\to\{0,\dots,n\}$ and $v(\gamma)\ge0$ is the total coefficient of the words in which every
letter $c$ occurs $\gamma_c$ times; so $\sum_\gamma v(\gamma)=1$ and
$\sum_\gamma v(\gamma)\sum_i\gamma_i\le n$, as every letter is one cell or none. By (b),
$\ent{xR^n}\le\sum_\gamma v(\gamma)\ent{x\Pi_\gamma}+\sum_\gamma\negml(v(\gamma))/\log2$. The lengths
$\ell(\gamma)=\sum_i(\gamma_i+1)$ satisfy $\sum_\gamma2^{-\ell(\gamma)}=\prod_i\sum_{j=0}^n2^{-(j+1)}\le1$,
so (a), applied to the law $v$, bounds the second sum by $\sum_\gamma v(\gamma)\ell(\gamma)\le n+r$.
For the first, (c) gives $\ent{x\Pi_\gamma}\le\ent x+\sum_px(p)\ent{\Pi_\gamma(p,\cdot)}$. For each
$\gamma$, the conditional law of the updated cells given $(u,s)$ is the product of the rows
$(P^{\gamma_i})_{u_i\bullet}$, with a deterministic lamp coordinate. Expanding the logarithm on its
positive atoms and summing the other coordinates shows that its entropy is the sum of the row
entropies. Zero atoms contribute zero. So $\ent{\Pi_\gamma((u,s),\cdot)}=\sum_i\ent{(P^{\gamma_i})_{u_i\bullet}}$,
and as $x$ has cell marginal $\nu^{\otimes r}$ and the $i$th coordinate of $\nu^{\otimes r}$ has law
$\nu$, $\sum_px(p)\ent{\Pi_\gamma(p,\cdot)}=\sum_i\kent\nu{P^{\gamma_i}}\le\bigl(\sum_i\gamma_i\bigr)\mathcal J$
by (d). Averaging over $\gamma$ gives $\sum_\gamma v(\gamma)\ent{x\Pi_\gamma}\le\ent x+n\mathcal J$, and
\eqref{eq:walk-block} follows.

A lamp move. For every law $x$ on $S$, $\ent{x\Lambda}\le\ent x+\lb m$: each $x\Lambda_J$ is the
image of $x$ under a map of $S$, so $\ent{x\Lambda_J}\le\ent x$ by the subadditivity of $\negml$, and
(b) with the weights $1/m$ adds $m\,\negml(1/m)/\log2=\lb m$.

Cell marginals. Let $x_0(u,s)=\nu^{\otimes r}(u)[s=0]$, a law with $\ent{x_0}=r\,\ent\nu$. Every
$\Pi_\gamma$ preserves the property of having cell marginal $\nu^{\otimes r}$, by stationarity of $\nu$
for each $P^{\gamma_i}$, and so do $R$, the $\Lambda_J$, which do not move the cells, and $W$ and $L(W)$.
In particular every $x_0L(W)^t$ has cell marginal $\nu^{\otimes r}$.

The walk. Fix $N\in\N$ and put
\[
B_N(n)=r\,\ent\nu+n(1+\mathcal J)+(n\theta+1)\,\ell_N,\qquad\ell_N=r+\lb m+\lb(N+1).
\]
We show $\ent{x_0L(W)^n}\le B_N(n)$ for $n\le N$, by strong induction on $n$. By
\eqref{eq:walk-expand} with $a=1-\theta$ and $b=\theta$, $x_0L(W)^n=\sum_{i=0}^n\lambda_iy_i$ with
$\lambda_i=\theta(1-\theta)^{n-1-i}$ and $y_i=x_0L(W)^i\Lambda R^{n-1-i}$ for $i<n$, and
$\lambda_n=(1-\theta)^n$, $y_n=x_0R^n$. The $y_i$ are laws, $\lambda_i\ge0$ as $\theta\le1/2$, and
$\sum_i\lambda_i=1$. By (b), $\ent{x_0L(W)^n}$ is at most $\sum_i\lambda_i\ent{y_i}$ plus the entropy
of the weights $\lambda_i$, which is at most $\lb(n+1)\le\lb(N+1)$ by (a) with constant lengths. For
$t<n$, the lamp move, \eqref{eq:walk-block} and the induction hypothesis give
\[
\ent{y_t}\le B_N(t)+\lb m+(n-1-t)(1+\mathcal J)+r
=r\,\ent\nu+(n-1)(1+\mathcal J)+\lb m+r+(t\theta+1)\,\ell_N,
\]
and \eqref{eq:walk-block} gives $\ent{y_n}\le r\,\ent\nu+n(1+\mathcal J)+r$. We sum with the weights
$\lambda_t$, using
\[
\sum_{t<n}\theta(1-\theta)^{n-1-t}(t\theta+1)=n\theta,\qquad\sum_{t<n}\lambda_t=1-(1-\theta)^n\in[0,1],
\]
the first by induction on $n$, together with $\lb m\ge0$ and $1+\mathcal J\ge0$. This gives
$\ent{x_0L(W)^n}\le r\,\ent\nu+n(1+\mathcal J)+r+\lb m+n\theta\,\ell_N+\lb(N+1)=B_N(n)$.

The lamp weight. By the definitions,
$p_{\Ces T(W),\nu}(z)=\sum_{h<T}\frac1T\sum_{u'}(x_0L(W)^{h+1})(u',z)$. Each summand
$z\mapsto\sum_{u'}(x_0L(W)^{h+1})(u',z)$ is a law, the image of $x_0L(W)^{h+1}$ under the projection
to $Q$, so its entropy is at most $\ent{x_0L(W)^{h+1}}\le B_T(h+1)\le B_T(T)$, as $h+1\le T$. By (b)
with the $T$ weights $1/T$, whose entropy is $\lb T$, the entropy of $p_{\Ces T(W),\nu}$ is at most
$\lb T+B_T(T)$, which is the claim.
\end{proof}

\subsection{Energy comparison}\label{sec:comparison-proof}

\begin{theorem}\label{thm:energy-comparison}
Let $D_0=221608\cdot5952\cdot(8\cdot5952+2)$ and $C_0=68D_0+2$.
\begin{enumerate}[label=(\alph*)]
\item Assume \hypH{}. Then $2C_0$ has the kernel comparison property.
\item If $C>0$ has the kernel comparison property, then $12C$ has the comparison property.
\item Assume \hypH{}. Then some real number $C>0$ has the comparison property.
\end{enumerate}
\end{theorem}

\begin{proof}
Steps 1 and 2 prove the kernel comparison for a reversible $D$, which carries the substance of the
theorem. Steps 3 to 5 are elementary: they pass to a general $D$ by symmetrisation and to arbitrary
pair laws by mixing with diagonal laws, and Step 6 combines the two.

The reversible case. Step 1: a reversible pair with chosen parameters. Assume \hypH{}. Let
$\Omega$, $\nu$, $P$, $D$ and $\beta$ be as in \cref{prop:lamps}(c) without $r,m,k,\kappa,G$, that is:
$\nu$ a law, $P,D$ stochastic, $\nu$ stationary for both, $\nu_xD_{xy}=\nu_yD_{yx}$, $\beta\ge1$ and
the energy comparison for all Hadamard targets. Write $J_P=\kent\nu P\ge0$ and $J_D=\kent\nu D$. Let
$r,m,k\in\N$ with $r\ge2$, $m\ge1$, $\ent\nu\le m$, $\lb m+\lb(4m\beta)\le r$, $k\ge1$ and
$rJ_D/4-1<k$, and let $\kappa\colon\Omega^r\to\F_2^k$ and $G\subseteq\Omega^r$ satisfy the two
displayed properties of \cref{lem:coloring}. We show $J_D\le C_0\beta(1+J_P)$.

Let $T=2\ceil{mr\beta}$ and $p=p_{\Ces T(W),\nu}$, a law on $Q$ as $\Ces T(W)$ is stochastic and $\nu$
is a law. By \cref{prop:lamps}(c), $V_Q\le5952E_p$ for every Hadamard target, and $km\ge1$, so
\cref{lem:translations} with $K_0=5952$ gives $km\le221608\cdot5952\,(8\cdot5952(\ent p+1)+2)\le
D_0(\ent p+1)$, as $\ent p\ge0$. We bound $\ent p$ by \cref{lem:walk-entropy}(e) with $\theta=1/(2r)$.
Since $m\ge1$, $r\ge2$ and $\beta\ge1$ we have $m\beta\ge1$ and $mr\beta\ge2$, and, using
$\lb n\le n$ for $n\in\N$,
\[
\begin{gathered}
\lb T\le T\le2mr\beta+2\le3mr\beta,\qquad T+1\le4m\beta\cdot r,\qquad T\theta\le m\beta+1,\\
r+\lb m+\lb(T+1)\le r+\lb m+\lb(4m\beta)+\lb r\le3r,\\
(T\theta+1)\bigl(r+\lb m+\lb(T+1)\bigr)\le(m\beta+2)\,3r\le9mr\beta,
\end{gathered}
\]
and $r\,\ent\nu\le rm\le mr\beta$. Together, $\ent p+1\le17\,mr\beta\,(1+J_P)$. So
$km\le17D_0\,mr\beta(1+J_P)$, and cancelling $m\ge1$, $k\le17D_0\,r\beta(1+J_P)$. Then
\[
rJ_D<4k+4\le68D_0\,r\beta(1+J_P)+4\le\bigl(68D_0\beta(1+J_P)+2\bigr)\,r,
\]
as $r\ge2$, so $J_D<68D_0\beta(1+J_P)+2\le C_0\beta(1+J_P)$, as $\beta(1+J_P)\ge1$.

Step 2: reversible pairs. Under the hypotheses of Step 1 on $\Omega,\nu,P,D,\beta$ alone,
$J_D\le C_0\beta(1+J_P)$. If $J_D\le0$ this holds as the right side is nonnegative. Otherwise let
$m=\ceil{\ent\nu}+1$, let $R_0$ be given by \cref{lem:coloring}, and
$r=R_0+\ceil{\lb m+\lb(4m\beta)}+\ceil{4/J_D}+2$. Then $r\ge R_0$, $r\ge2$,
$\lb m+\lb(4m\beta)\le r$ and $rJ_D\ge4$, so $k=\fl{rJ_D/4}\ge1$ and $rJ_D/4-1<k$. With $\kappa,G$ from
\cref{lem:coloring}, Step 1 applies.

Symmetrisation. Step 3: half mixtures. For $t,T\in\R$ let $\phi(t,T)=\negml(t)+t\log T$, so that
$\phi(t,T)=t(\log T-\log t)$ and $\phi(0,T)=0$, and for $a\colon V\to\R$ put
$\Phi(a)=\sum_y\phi(a_y,\sum_{y'}a_{y'})$. For $w\ge0$ on $V\times V$, $\cent w=\sum_x\Phi(w(x,\cdot))/\log2$
by \cref{def:finite-laws}(c). For $0\le t_i\le T_i$ ($i=1,2$):
\[
\phi(t_1,T_1)+\phi(t_2,T_2)\le\phi(t_1+t_2,T_1+T_2)\le\phi(t_1,T_1)+\phi(t_2,T_2)+\frac{t_1T_2}{T_1}+\frac{t_2T_1}{T_2}.
\]
The first inequality is trivial if $t_1=0$ or $t_2=0$, by monotonicity of $\log$; otherwise it follows
from $\log s\le s-1$ at $s=T_i(t_1+t_2)/(t_i(T_1+T_2))$, multiplied by $t_i(T_1+T_2)$ and added. For
the second, expand both sides by $\phi(t,T)=t(\log T-\log t)$. For each index with $t_i>0$, we have
$T_i>0$ and may use $\log(t_1+t_2)\ge\log t_i$ and $\log(T_1+T_2)-\log T_i\le T_{3-i}/T_i$, the latter
by $\log s\le s-1$. Indices with $t_i=0$ contribute zero to the expanded difference and to the
corresponding error term. If both $t_i$ vanish, the claim is immediate. Moreover
$\phi(t/2,T/2)=\phi(t,T)/2$ for $0\le t\le T$, and $\sum_ya_yc/\sum_{y'}a_{y'}\le c$ for $a\ge0$ and
$c\ge0$. Applying these to the rows, for $w_1,w_2\ge0$ on $V\times V$:
\begin{enumerate}[label=(\roman*)]
\item $\cent{w_1}/2+\cent{w_2}/2\le\cent{(w_1+w_2)/2}$;
\item $\cent{(w_1+w_2)/2}\le\cent{w_1}/2+\cent{w_2}/2+\bigl(\sum w_1/2+\sum w_2/2\bigr)/\log2$, where
$\sum w$ is the sum of all values of $w$.
\end{enumerate}
In particular $\cent w\ge0$ for $w\ge0$ (each $\phi(a_y,\sum a)\ge0$), and the diagonal weight
$\Delta_\rho(x,y)=\rho_x[x=y]$ of a $\rho\ge0$ has $\cent{\Delta_\rho}=0$ and energy $0$.

Step 4: proof of (a). For a weight $w$ on $\Omega\times\Omega$ with $w\ge0$ and
$\sum_yw(x,y)=\nu_x$ for every $x$, let $K_w(x,y)=w(x,y)/\nu_x$ if $\nu_x\ne0$ and
$K_w(x,y)=\delta_{xy}$ if $\nu_x=0$. If $\nu_x=0$ then $w(x,\cdot)=0$, so $\nu_xK_w(x,y)=w(x,y)$ for
all $x,y$. Hence $K_w$ is stochastic, $\kenergy\nu{K_w}f=\energy wf$, and $\kent\nu{K_w}=\cent w$ by
\cref{def:finite-laws}(c) and \cref{def:kernels}; if moreover $w$ is symmetric, $\nu$ is stationary for
$K_w$ and $\nu_xK_w(x,y)=\nu_yK_w(y,x)$.

Let $\Omega,\nu,P,D,\beta$ be as in \cref{def:kernel-comparison} and $w(x,y)=\nu_xD_{xy}$. Its row sums
are $\nu$ as $D$ is stochastic, and the row sums of its symmetrisation $\symz w$ are $\nu$ as $\nu$
is stationary for $D$. The matrix $D'=K_{\symz w}$ is stochastic, $\nu$ is stationary for it and it is
reversible, and $\kenergy\nu{D'}f=\energy{\symz w}f=\energy wf=\kenergy\nu Df\le\beta\,\kenergy\nu Pf$,
since the energy of $w(y,x)$ equals that of $w$. By Step 2, $\kent\nu{D'}\le C_0\beta(1+J_P)$. Finally
$\kent\nu D=\kent\nu{K_w}=\cent w$, as the rows of $D$ and $K_w$ with $\nu_x\ne0$ agree, and
$\cent w\le2\,\cent{\symz w}=2\,\kent\nu{D'}$ by (i) of Step 3 applied to $w$ and
$(x,y)\mapsto w(y,x)$, whose conditional entropy is nonnegative.

Step 5: proof of (b). Let $V$ be a finite set, $\mu,\alpha$ pair laws on $V$ and $\beta\ge0$ with
$\energy\mu f\le\beta\,\energy\alpha f$ for every Hadamard space $X$ and every $f\colon V\to X$. Let
$\rho$ and $\sigma$ be the row sums of $\symz\mu$ and $\symz\alpha$, laws on $V$, and $\nu=(\rho+\sigma)/2$.
The weights $l_D=(\symz\mu+\Delta_\sigma)/2$ and $l_P=(\symz\alpha+\Delta_\rho)/2$ are symmetric with row
sums $\nu$, and the energies of a half mixture are the half sums of the energies, so
$\energy{l_D}f=\energy\mu f/2$ and $\energy{l_P}f=\energy\alpha f/2$. By Step 4, $K_{l_D}$ and $K_{l_P}$
are stochastic with $\nu$ stationary, and
$\kenergy\nu{K_{l_D}}f\le\beta\,\kenergy\nu{K_{l_P}}f\le\max(1,\beta)\,\kenergy\nu{K_{l_P}}f$. The kernel
comparison property with $\max(1,\beta)\ge1$ gives
$\cent{l_D}\le C\max(1,\beta)\bigl(1+\cent{l_P}\bigr)$. By (i) applied twice and nonnegativity,
$\cent\mu/4\le\cent{\symz\mu}/2\le\cent{l_D}$. By (ii), $\cent{\Delta_\rho}=0$ and the total masses $1$,
$\cent{l_P}\le\cent{\symz\alpha}/2+1/\log2<\cent{\symz\alpha}/2+2$, since $\log2>1/2$. With
$\max(1,\beta)\le1+\beta$ and $C>0$,
\[
\cent\mu\le4C(1+\beta)\Bigl(3+\tfrac12\cent{\symz\alpha}\Bigr)\le12C(1+\beta)\bigl(1+\cent{\symz\alpha}\bigr).
\]

Step 6: proof of (c). By (a), $2C_0>0$ has the kernel comparison property, and by (b) the
number $C=12\cdot2C_0>0$ has the comparison property.
\end{proof}

\section{Simultaneous geometric realisation of lengths}\label{sec:realization}

This section turns the comparison property of \cref{def:comparison-property} into a geometric
statement about one configuration. Given lengths $c(x,y)$ on a finite set that satisfy the Kraft
inequality in every row, \cref{thm:kraft-realization} produces points of one Hadamard space whose
squared distances are bounded by the lengths and whose rows all satisfy the exponential bound
$\sum_y2^{-Kd(f(x),f(y))^2}\le2^K$. The proof minimises a smooth function of the squared distance
array over the compact convex set of admissible arrays (\cref{lem:realizable}) and controls the
minimiser by duality (\cref{lem:dual-prices}). The two constructions of
\cref{def:realizable}, weighted products and ultralimits, are used again in
\cref{sec:partitions,sec:sofic}. The section ends with the proof of \cref{cor:three-conditions}.

\subsection{Products, ultralimits and realisable arrays}\label{sec:realization-arrays}

\begin{definition}\label{def:realizable}
\begin{enumerate}[label=(\alph*)]
\item Let $\iota$ be a finite set, $w\colon\iota\to\R$ a map with $w_i>0$ for every $i$, and
$(X_i)_{i\in\iota}$ a family of metric spaces. The \emph{weighted product} of the $X_i$ is the set
$\prod_iX_i$ with
\[
d(f,g)=\Bigl(\sum_{i\in\iota}w_i\,d(f_i,g_i)^2\Bigr)^{1/2}.
\]
For a finite nonempty set $V$ and a metric space $X$, the \emph{normalised square product}
$L^2(V;X)$ is the weighted product of copies of $X$ indexed by $V$ with all weights $1/\card V$;
a permutation $\tau$ of $V$ acts on it by $(\tau\cdot\varphi)(v)=\varphi(\tau^{-1}v)$.
\item Fix once and for all a non-principal ultrafilter $\mathfrak U$ on $\N$, namely the
hyperfilter of Mathlib, which is finer than the cofinite filter. For a real sequence $a$, $\ulim a$
is the limit of $a$ along $\mathfrak U$ when this limit exists, and a fixed real number otherwise.
Let $(X_n)_{n\in\N}$ be metric spaces and $p=(p_n)$ a sequence with $p_n\in X_n$. A
\emph{bounded sequence} based at $p$ is a sequence $x=(x_n)$ with $x_n\in X_n$ for which there is
$C$ with $d(x_n,p_n)\le C$ for every $n$. On the set of bounded sequences put
$d(x,y)=\ulim\bigl(d(x_n,y_n)\bigr)_n$. The \emph{ultralimit} $\ulim(X_n,p_n)$ is the quotient of
the set of bounded sequences by the relation $d(x,y)=0$, with the induced distance; $[x]$ denotes
the class of $x$.
\item Let $G$ be a group and $\rho_n\colon G\to\Isom(X_n)$ homomorphisms such that for every $g\in G$
there is $C$ with $d(\rho_n(g)p_n,p_n)\le C$ for every $n$. The \emph{limit action} of $G$ on
$\ulim(X_n,p_n)$ is given by $\rho(g)[x]=[(\rho_n(g)x_n)_n]$.
\item Let $V$ be a set. An array $D\colon V\times V\to\R$ is \emph{realisable} if there are a
Hadamard space $X$ and a map $f\colon V\to X$ with $D(u,v)=d(f(u),f(v))^2$ for all $u,v\in V$; the
set of realisable arrays is $\Rset V$. For $c\colon V\times V\to\R$ put
\[
\Bc c=\{D\in\Rset V:\ D(x,y)\le c(x,y)\text{ for all }x\ne y\}.
\]
For finite $V$, $\mu\colon V\times V\to\R$ and $D\colon V\times V\to\R$ put
$\ip\mu D=\sum_{x\in V}\sum_{y\in V}\mu(x,y)D(x,y)$.
\end{enumerate}
\end{definition}

For a Hadamard space $X$ and $x,y\in X$ we write $\mathrm{mid}(x,y)$ for the midpoint of $x$ and
$y$ given by \cref{def:hadamard}; by CN applied with $z$ equal to another midpoint it is the only
point at distance $d(x,y)/2$ from both. The midpoint map satisfies
\[
d(\mathrm{mid}(x,y),\mathrm{mid}(x',y'))\le\tfrac12d(x,x')+\tfrac12d(y,y'),
\]
and is therefore $1$-Lipschitz for the maximum product metric; indeed CN applied twice gives
$d(\mathrm{mid}(x,y),\mathrm{mid}(x,y'))\le d(y,y')/2$, and the triangle inequality through
$\mathrm{mid}(x,y')$ gives the display.

\begin{lemma}\label{lem:realizable}
\begin{enumerate}[label=(\alph*)]
\item In the situation of \cref{def:realizable}(a), $d$ is a metric on $\prod_iX_i$; it is
complete if every $X_i$ is complete, and it is a Hadamard space if every $X_i$ is a Hadamard space,
with midpoint $(\mathrm{mid}(f_i,g_i))_i$. Every permutation of $V$ acts on $L^2(V;X)$ by a
surjective isometry, and $\tau\mapsto(\varphi\mapsto\tau\cdot\varphi)$ is a homomorphism
$\Sym(V)\to\Isom(L^2(V;X))$.
\item In the situation of \cref{def:realizable}(b), if $\abs{a_n}\le C$ for every $n$ then $a$
converges to $\ulim a$ along $\mathfrak U$. The distance of \cref{def:realizable}(b) is a metric
on $\ulim(X_n,p_n)$, the ultralimit is complete, and if every $X_n$ is a Hadamard space then so is
$\ulim(X_n,p_n)$, with midpoint $[(\mathrm{mid}(x_n,y_n))_n]$ of $[x]$ and $[y]$.
\item In the situation of \cref{def:realizable}(c) the limit action is well defined and is a
homomorphism $G\to\Isom(\ulim(X_n,p_n))$.
\item Let $V$ be a set. The zero array is realisable. For a finite set $\iota$, weights $w_i>0$ and
realisable arrays $D_i$, $i\in\iota$, the array $\sum_iw_iD_i$ is realisable; in particular
$D+D'$ and $rD$ are realisable for realisable $D,D'$ and real $r\ge0$. A realisable array $D$
satisfies $D(x,y)\ge0$ and $D(x,x)=0$ for all $x,y$. If $V$ is finite and nonempty, $\Rset V$ is a
closed subset of $\R^{V\times V}$.
\item Let $V$ be a set and $c\colon V\times V\to\R$. The set $\Bc c$ is convex, and it contains
the zero array if $c(x,y)\ge0$ for all $x\ne y$. If $V$ is finite and nonempty, $\Bc c$ is
compact.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) These are the standard facts on weighted $\ell^2$ products. The triangle inequality is
Minkowski's inequality for the weighted sum, $d(f,g)=0$ forces $f=g$ as every $w_i>0$, and since
$\sqrt{w_i}\,d(f_i,g_i)\le d(f,g)$ a Cauchy sequence converges coordinatewise and hence in the
product. The point $m=(\mathrm{mid}(f_i,g_i))_i$ has $d(f,m)=d(m,g)=d(f,g)/2$, and CN in the
product is the sum of CN in the coordinates multiplied by $w_i$. A permutation of $V$ permutes the
terms of the distance of $L^2(V;X)$, and $(\sigma\tau)\cdot\varphi=\sigma\cdot(\tau\cdot\varphi)$.

(b) The image of $\mathfrak U$ under a bounded sequence $a$ is an ultrafilter on a compact interval,
so it converges, to a unique limit. For bounded sequences $x,y$ the sequence $d(x_n,y_n)$ is bounded,
so $d(x_n,y_n)\to d(x,y)$ along $\mathfrak U$, and symmetry and the triangle inequality pass to the
limit; hence $d$ is a pseudometric on bounded sequences and a metric on the quotient.

Completeness. It suffices that every sequence $(u_k)$ with $d(u_j,u_k)<2^{-N}$ for $j,k\ge N$
converges, since every Cauchy sequence has such a subsequence and a Cauchy sequence with a
convergent subsequence converges. Choose representatives $x^{(k)}$ of
$u_k$, and let $A_k$ be the set of $n\ge k$ with $d(x^{(j)}_n,x^{(j+1)}_n)<2^{-j}$ for all $j<k$. As
$d(x^{(j)},x^{(j+1)})<2^{-j}$, finite intersection and cofinality give $A_k\in\mathfrak U$, and
$A_0=\N$. Let $\kappa(n)$ be the largest $k\le n$ with $n\in A_k$ and $z_n=x^{(\kappa(n))}_n$. Since
$n\in A_{\kappa(n)}$,
\[
d(z_n,x_n^{(0)})\le\sum_{j<\kappa(n)}2^{-j}\le2 .
\]
Thus $z$ is bounded. On $A_k$ we have $\kappa(n)\ge k$, so $d(z_n,x_n^{(k)})\le2^{1-k}$. Taking
ultralimits gives $d(u_k,[z])\le2^{1-k}$, which proves convergence of the sequence $(u_k)$.

If every $X_n$ is a Hadamard space, the midpoints $m_n=\mathrm{mid}(x_n,y_n)$ form a bounded
sequence with $d([x],[m])=d([m],[y])=d([x],[y])/2$, and CN for $x_n,y_n,m_n,z_n$ passes to the limit
along $\mathfrak U$.

(c) If $d(x_n,p_n)\le C$ and $d(\rho_n(g)p_n,p_n)\le D$, then $d(\rho_n(g)x_n,p_n)\le C+D$. As every
$\rho_n(g)$ is an isometry, the map passes to the quotient and is an isometry there, the identities
$\rho_n(1)=1$ and $\rho_n(gh)=\rho_n(g)\rho_n(h)$ hold termwise, and $\rho(g^{-1})$ is an inverse of
$\rho(g)$.

(d) The zero array is realised by a constant map to the real line, and $\sum_iw_iD_i$, with $D_i$
realised by $f_i\colon V\to X_i$, by $v\mapsto(f_i(v))_i$ in the weighted product of (a); this covers
$D+D'$, $rD$ for $r>0$, and $0\cdot D=0$. Squared distances are nonnegative and vanish on the
diagonal. Let $V$ be finite and nonempty, and let $D$ be a limit of realisable arrays $D_k$, realised
by $f_k\colon V\to X_k$. Fix $v_0\in V$. For every $v$ the sequence $D_k(v,v_0)$ converges, so
$(f_k(v))_k$ is a bounded sequence based at $(f_k(v_0))_k$, with class $F(v)$ in the ultralimit,
which is a Hadamard space by (b). By (b), $d(f_k(u),f_k(v))^2\to d(F(u),F(v))^2$ along
$\mathfrak U$, and the same sequence tends to $D(u,v)$ along the cofinite filter, hence along the
finer filter $\mathfrak U$. Thus $D(u,v)=d(F(u),F(v))^2$, and $\Rset V$ is closed.

(e) Convexity follows from (d), and so does $0\in\Bc c$ when $c(x,y)\ge0$ for all $x\ne y$. If $V$ is finite and nonempty, $\Bc c$ is the
intersection of the closed set $\Rset V$ with the closed sets $\{D:D(x,y)\le c(x,y)\}$, $x\ne y$,
and by (d) it lies in the compact box $0\le D(x,y)\le\abs{c(x,y)}$; hence it is compact.
\end{proof}

\subsection{Dual prices}\label{sec:realization-dual}

The following lemma obtains dual prices from the separation theorem. A duality argument through the
separation theorem of this kind passes from nonlinear spectral comparison to embeddings in
\cite[Theorem~1.3 and its proof in Section~3]{Nao14}.

\begin{lemma}\label{lem:dual-prices}
Let $V$ be a finite nonempty set.
\begin{enumerate}[label=(\alph*)]
\item Let $\mu,c\colon V\times V\to\R$ with $c(x,y)\ge0$ for all $x,y$, and let $M\in\R$ be such
that $\ip\mu D\le M$ for every $D\in\Bc c$. Then for every real $\varepsilon>0$ there is
$w\colon V\times V\to\R$ with $w(x,y)\ge0$ and $w(x,x)=0$ for all $x,y$, with
$\ip\mu D\le\ip wD$ for every realisable $D$, and with $\ip wc<M+\varepsilon$.
\item Let $C>0$ have the comparison property, and let $c\colon V\times V\to\R$ satisfy
$c(x,y)=c(y,x)$ for all $x,y$, $c(x,y)\ge1$ for $x\ne y$, $c(x,x)\ge0$ for every $x$, and
$\sum_{y\ne x}2^{-c(x,y)}\le1$ for every $x$. Let $\mu$ be a pair law on $V$ and $M\in\R$ such that
$\ip\mu D\le M$ for every $D\in\Bc c$. Then $\cent\mu\le4C(1+M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathcal K$ be the set of pairs $(a,t)\in\R^{V\times V}\times\R$ for which there is a
realisable $D$ with $D\le a$ entrywise and $t\le\ip\mu D$. By \cref{lem:realizable}(d), $\mathcal K$
contains $0$ and is closed under addition and under multiplication by nonnegative reals. It is
closed: if $(a_k,t_k)\in\mathcal K$, with witnesses $D_k$, converge to $(a,t)$, then the $a_k$ are
bounded entrywise by some $R$, so the $D_k$ lie in the compact set of realisable arrays with entries
in $[0,R]$ (\cref{lem:realizable}(d)); a subsequence converges to a realisable $D_0$, and passing to
the limit in $D_k\le a_k$ and $t_k\le\ip\mu{D_k}$ shows $(a,t)\in\mathcal K$ with witness $D_0$.
Since $0\in\Bc c$ (\cref{lem:realizable}(e)), $M\ge\ip\mu0=0$. The point $(c,M+\varepsilon)$ is not
in $\mathcal K$: a witness $D\le c$ lies in $\Bc c$ and would give $M+\varepsilon\le\ip\mu D\le M$.

By the separation theorem for closed convex cones in a finite-dimensional space there is a linear
functional $\ell$ with $\ell\ge0$ on $\mathcal K$ and $\ell(c,M+\varepsilon)<0$. Write
$\ell(a,t)=\sum_{x,y}a(x,y)w_0(x,y)+t\tau$, with $w_0(x,y)=\ell(\mathbf 1_{(x,y)},0)$ and
$\tau=\ell(0,1)$. Testing $\ell$ on $(\mathbf 1_{(x,y)},0)$ and on $(0,-1)$, both in $\mathcal K$
with witness $D=0$, gives $w_0\ge0$ and $\tau\le0$. From
$\sum_{x,y}c(x,y)w_0(x,y)+(M+\varepsilon)\tau<0$, $c\ge0$, $w_0\ge0$ and $M+\varepsilon>0$ we get
$\tau<0$. Put $w(x,y)=w_0(x,y)/(-\tau)$ for $x\ne y$ and $w(x,x)=0$. For realisable $D$ the pair
$(D,\ip\mu D)$ lies in $\mathcal K$, so $\sum D w_0+\ip\mu D\,\tau\ge0$, that is
$\ip\mu D\le\sum Dw_0/(-\tau)=\ip wD$, because $D$ vanishes on the diagonal. Finally
$\ip wc\le\sum cw_0/(-\tau)<M+\varepsilon$, since the diagonal terms dropped are nonnegative.

(b) The hypotheses give $c\ge0$ everywhere. Let $\varepsilon>0$ and apply (a) with
$\varepsilon/(4C)$ to obtain $w$. Put $W=\sum_{x,y}w(x,y)$, $S=\ip wc$ and $\beta=\max(1,W)$.
Since $w$ vanishes on the diagonal and $c\ge1$ off it, $0\le W\le S$, so $1\le\beta\le1+S$. Let
$s(x,y)=(w(x,y)+w(y,x))/2$; then $s\ge0$, $s(x,x)=0$, $\sum s=W$, and $\ip sD=\ip wD$ for every
symmetric $D$, in particular $\ip sc=S$. Put $\delta=(1-W/\beta)/\card V\ge0$ and
$\alpha(x,y)=s(x,y)/\beta+\delta\,[x=y]$. Then $\alpha$ is a pair law and $\symz\alpha=\alpha$. For a
Hadamard space $X$ and $f\colon V\to X$ the array $D_f(x,y)=d(f(x),f(y))^2$ is realisable and
symmetric with zero diagonal, hence
\[
\energy\mu f=\ip\mu{D_f}\le\ip w{D_f}=\ip s{D_f}=\beta\,\energy\alpha f .
\]
The comparison property gives $\cent\mu\le C(1+\beta)(1+\cent\alpha)$.

Let $\ell(x,y)=1$ for $y=x$ and $\ell(x,y)=1+c(x,y)$ for $y\ne x$. Then
$\sum_y2^{-\ell(x,y)}=\tfrac12+\tfrac12\sum_{y\ne x}2^{-c(x,y)}\le1$ for every $x$. Applying
\cref{lem:walk-entropy}(a) to the normalised rows of $\alpha$, a null row contributing nothing, and
using $\alpha(x,y)\ell(x,y)=\alpha(x,y)+s(x,y)c(x,y)/\beta$, valid on and off the diagonal since
$s(x,x)=0$, we get $\cent\alpha\le\sum_{x,y}\alpha(x,y)\ell(x,y)=1+S/\beta$. Finally
$(1+\beta)(2+S/\beta)=2+2\beta+S+S/\beta\le4(1+S)$, from $\beta\le1+S$ and $S/\beta\le S$. Therefore
\[
\cent\mu\le C(1+\beta)(2+S/\beta)\le4C(1+S)<4C\bigl(1+M+\varepsilon/(4C)\bigr)=4C(1+M)+\varepsilon,
\]
and since $\varepsilon>0$ was arbitrary, $\cent\mu\le4C(1+M)$.
\end{proof}

\subsection{The uniform Kraft realisation}\label{sec:realization-kraft}

\begin{theorem}\label{thm:kraft-realization}
Let $V$ be a finite nonempty set, let $C>0$ have the comparison property, and let
$c\colon V\times V\to\R$ satisfy $c(x,y)=c(y,x)$ for all $x,y$, $c(x,y)\ge1$ for $x\ne y$,
$c(x,x)\ge0$ for every $x$, and $\sum_{y\ne x}2^{-c(x,y)}\le1$ for every $x$. Then there are a
Hadamard space $X$ and a map $f\colon V\to X$ with $d(f(x),f(y))^2\le c(x,y)$ for all $x\ne y$ and
\[
\sum_{y\in V}2^{-4C\,d(f(x),f(y))^2}\le2^{4C}\qquad\text{for every }x\in V.
\]
\end{theorem}

The conclusion bounds every row sum $Z_x(D)=\sum_y2^{-KD(x,y)}$, $K=4C$, of one array $D\in\Bc c$.
The proof minimises $\Phi_{m+1}(D)=\sum_xZ_x(D)^{m+1}$ over $\Bc c$, a smooth substitute for the
largest row sum. Its first-order condition at a minimiser $D_m$ says that $D_m$ maximises
$\ip\mu\cdot$ over $\Bc c$ for the Gibbs pair law $\mu(x,y)\propto Z_x(D_m)^m2^{-KD_m(x,y)}$, whose
rows are the normalised rows of $2^{-KD_m}$; \cref{lem:dual-prices}(b) then bounds $\cent\mu$, and
for a Gibbs law the conditional entropy is $K\ip\mu{D_m}$ plus the mean of $\lb Z_x(D_m)$ under the
first marginal. That marginal is proportional to $Z_x(D_m)^{m+1}$ and so gives weight to the
largest rows, which yields the bound for every row up to $\lb\card V/(m+1)$; a limit $m\to\infty$
removes this error.

\begin{proof}
Put $K=4C>0$. For an array $D$ and $x\in V$ let $Z_x(D)=\sum_{y}2^{-KD(x,y)}>0$, and for
$m\in\N$ let $\Phi_m(D)=\sum_xZ_x(D)^m$; both are continuous in $D$. By \cref{lem:realizable}(e)
the set $\Bc c$ is compact, convex and nonempty, so for every $m\in\N$ there is $D_m\in\Bc c$
minimising $\Phi_{m+1}$ on $\Bc c$.

First, for every $D\in\Bc c$,
\begin{equation*}\tag{$\ast$}
\sum_xZ_x(D_m)^m\sum_y2^{-KD_m(x,y)}\bigl(D(x,y)-D_m(x,y)\bigr)\le0 .
\end{equation*}
Indeed, by convexity $D_m+\tau(D-D_m)\in\Bc c$ for $\tau\in[0,1]$, so
$g(\tau)=\Phi_{m+1}(D_m+\tau(D-D_m))$ satisfies $g(0)\le g(\tau)$ on $[0,1]$. The function $g$ is
differentiable at $0$ with derivative
$-(m+1)K\log2\sum_xZ_x(D_m)^m\sum_y2^{-KD_m(x,y)}(D(x,y)-D_m(x,y))$, and a function with a
minimum on $[0,1]$ at $0$ has nonnegative derivative there. Dividing by $(m+1)K\log2>0$ gives ($\ast$).

Next consider the pair law $\mu(x,y)=Z_x(D_m)^m\,2^{-KD_m(x,y)}/\Phi_{m+1}(D_m)$, whose first
marginal is $a_x=Z_x(D_m)^{m+1}/\Phi_{m+1}(D_m)$ and whose normalised row at $x$ is
$y\mapsto2^{-KD_m(x,y)}/Z_x(D_m)$. The inequality ($\ast$) says $\ip\mu D\le\ip\mu{D_m}$ for every
$D\in\Bc c$, so \cref{lem:dual-prices}(b) with $M=\ip\mu{D_m}$ gives $\cent\mu\le K(1+\ip\mu{D_m})$.
For a row of the form $q(y)=2^{-\ell(y)}/Z$ with $Z=\sum_y2^{-\ell(y)}$ one has
$\ent q=\sum_yq(y)\ell(y)+\lb Z$; with $\ell(y)=KD_m(x,y)$ and summed against $a_x$ this gives
\[
\cent\mu=K\ip\mu{D_m}+\sum_xa_x\lb Z_x(D_m),\qquad
\ent a=\lb\Phi_{m+1}(D_m)-(m+1)\sum_xa_x\lb Z_x(D_m),
\]
the second identity by substituting $a_x$ into $\negml$. The first identity and the bound on
$\cent\mu$ give $\sum_xa_x\lb Z_x(D_m)\le K$. Since $\ent a\le\lb\card V$ and
$Z_x(D_m)^{m+1}\le\Phi_{m+1}(D_m)$ for every $x$,
\[
(m+1)\lb Z_x(D_m)\le\lb\Phi_{m+1}(D_m)\le\lb\card V+(m+1)K,
\qquad\text{so}\qquad
\lb Z_x(D_m)\le K+\frac{\lb\card V}{m+1}.
\]

Finally, by compactness a subsequence $D_{m_k}$ converges to some $D\in\Bc c$. By continuity of
$Z_x$ and of $\lb$ on $(0,\infty)$, $\lb Z_x(D)\le K$ for every $x$, that is $Z_x(D)\le2^K$. Let
$f\colon V\to X$ realise $D$. Then $d(f(x),f(y))^2=D(x,y)\le c(x,y)$ for $x\ne y$, and
$Z_x(D)=\sum_y2^{-Kd(f(x),f(y))^2}\le2^{4C}$.
\end{proof}

\begin{proof}[Proof of \cref{cor:three-conditions}]
It suffices to prove three implications. First, \hypH{} gives some $C>0$ with the comparison
property by \cref{thm:energy-comparison}(c). Second, let $C>0$ have the comparison property and put
$C'=\max(C,\frac14)$; by \cref{lem:permutation-models}(c) $C'$ has it too, and
\cref{thm:kraft-realization} with $C'$ shows that $K=4C'\ge1$ has the Kraft realisation property.

Third, let $K\ge1$ have the Kraft realisation property; we prove \hypH. Let $d>0$ and let $(G_k)$ be
a sequence of regular multigraphs of degree $d$ whose numbers $n_k$ of vertices tend to infinity;
write $G_k=(V_k,a)$. On $V_k$ define $c_k(x,x)=0$, and for $x\ne y$ put $c_k(x,y)=\lb(2d)$ if
$a_{xy}\ne0$ and $c_k(x,y)=\lb(2n_k)$ if $a_{xy}=0$. Then $c_k$ is symmetric and $c_k(x,y)\ge1$ for
$x\ne y$, since $d,n_k\ge1$. For $y\ne x$, $2^{-c_k(x,y)}\le(2n_k)^{-1}+a_{xy}(2d)^{-1}$, and summing
over $y$ with $\sum_ya_{xy}=d$ gives $\sum_{y\ne x}2^{-c_k(x,y)}\le\frac12+\frac12=1$. The Kraft
realisation property gives a Hadamard space $X_k$ and $f_k\colon V_k\to X_k$ with
$d(f_k(x),f_k(y))^2\le c_k(x,y)$ for $x\ne y$ and with row sums at most $2^K$. Hence
\[
a_{uv}\,d(f_k(u),f_k(v))^2\le a_{uv}\lb(2d)\quad\text{for all }u,v,\qquad
\sum_{u,v\in V_k}2^{-K\,d(f_k(u),f_k(v))^2}\le n_k2^K,
\]
the first because the left side vanishes if $u=v$ or $a_{uv}=0$.

Fix a vertex $v_k$ of each $G_k$, put $o_k=f_k(v_k)$ and let $Y=\PLtwo o$ be the pointed square
sum of the spaces $X_k$ (\cref{def:pointed-l2}(a)), a Hadamard space by
\cref{lem:uniform-fixed}(a). The map $\iota_k\colon X_k\to Y$ that puts $x$ in coordinate $k$ and
$o_j$ in every coordinate $j\ne k$ is an isometry, so $F_k=\iota_k\circ f_k$ satisfies the same two
displayed inequalities. We show that $Y$ witnesses \hypH{} for $(G_k)$; the space is chosen before
$\gamma$. Let $\gamma\in\R$ and choose $k$ with $n_k>2^{K+K\max(\gamma,0)\lb(2d)}$; write $n=n_k$,
$D(u,v)=d(F_k(u),F_k(v))^2$ and $M=n^{-2}\sum_{u,v}D(u,v)$. By convexity of $t\mapsto2^{-Kt}$,
in the form $2^{-KD(u,v)}\ge2^{-KM}\bigl(1-K\log2\,(D(u,v)-M)\bigr)$ obtained from $e^z\ge1+z$,
summing over all ordered pairs gives $n^22^{-KM}\le n2^K$, that is $n\le2^{K+KM}$. On the other
hand $\sum_{u,v}a_{uv}D(u,v)\le\lb(2d)\,nd$. If $\PB{G_k}Y\gamma$ held, then
\[
M\le\gamma\,\frac{\sum_{u,v}a_{uv}D(u,v)}{nd}\le\max(\gamma,0)\lb(2d),
\]
since the quotient lies between $0$ and $\lb(2d)$, and then $n\le2^{K+K\max(\gamma,0)\lb(2d)}$,
contrary to the choice of $k$. So $G_k$ violates $\PB{G_k}Y\gamma$.
\end{proof}

\section{Geometry of finite-entropy partitions}\label{sec:partitions}

This section proves \cref{thm:partitions}. A label of finite entropy is approximated by its
truncations $\min(p,n)$ (\cref{lem:truncation}); a pair of truncated labels is sampled
independently $N$ times, which turns the pair into a pair of words; the words of a fixed length
are placed in one Hadamard space by \cref{thm:kraft-realization} applied to lengths given by
conditional type classes (\cref{lem:types,prop:word-table}); and the sampling error is controlled
uniformly (\cref{lem:sample}). The point $x_p$ is an ultralimit of the resulting maps of finite
range (\cref{sec:partitions-proof}). Throughout, the entropies of labels are those of
\cref{def:label-entropy}.

\subsection{Finite conditional entropies and truncated laws}\label{sec:partitions-finite}

\begin{definition}\label{def:entropy-gap}
\begin{enumerate}[label=(\alph*)]
\item For a finite set $T$ and $u\colon T\to\R$ the \emph{entropy gap} is
$G_T(u)=\sum_{r\in T}\negml(u_r)-\negml\bigl(\sum_{r\in T}u_r\bigr)$.
\item For finite sets $A,B$ and $\nu\colon A\times B\to\R$ the \emph{natural conditional entropy}
is
\[
\mathcal J(\nu)=\sum_{a\in A}G_B\bigl(\nu(a,\cdot)\bigr)
=\sum_{(a,b)}\negml(\nu(a,b))-\sum_{a}\negml\Bigl(\sum_b\nu(a,b)\Bigr),
\]
and $\nu^\top\colon B\times A\to\R$ is $\nu^\top(b,a)=\nu(a,b)$. For $A=B$ put
$\bar h(\nu)=\max\bigl(\mathcal J(\nu),\mathcal J(\nu^\top)\bigr)/\log2$.
\item Let $\Omega$ be a measurable space with a probability measure $\mu$. For labels $p,q$ and
$n\in\N$ the \emph{truncated law} is the map $\lambda_n^{p,q}\colon\Fin{n+1}\times\Fin{n+1}\to\R$,
\[
\lambda_n^{p,q}(a,b)=\mu\{\omega:\ \min(p(\omega),n)=a,\ \min(q(\omega),n)=b\}.
\]
For a label $p$ and $k\in\N$ we write $p_k=\min(p,k)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:truncation}
\begin{enumerate}[label=(\alph*)]
\item For a finite set $T$ and $u,v\colon T\to\R$ with $u,v\ge0$, $G_T(u)\ge0$ and
$G_T(u)+G_T(v)\le G_T(u+v)$.
\item Let $A,B$ be finite sets and $\nu\colon A\times B\to\R$ with $\nu\ge0$ and $\sum\nu\le1$.
Then $\mathcal J(\nu)\le\sum_{b\in B}\negml\bigl(\sum_{a\in A}\nu(a,b)\bigr)$. For every $\nu\colon A\times B\to\R$, if there is a map
$f\colon A\to B$ with $\nu(a,b)=0$ whenever $b\ne f(a)$, then $\mathcal J(\nu)=0$.
\end{enumerate}
Let now $\Omega$ be a measurable space with a probability measure $\mu$, and let $p,q$ be
measurable labels of finite entropy.
\begin{enumerate}[label=(\alph*),resume]
\item $\entm\mu{p_n}\to\entm\mu p$ as $n\to\infty$.
\item The family $\bigl(\negml(\mu\{\omega:(p(\omega),q(\omega))=r\})\bigr)_{r\in\N\times\N}$ is
summable, $\jentm\mu{p_n}{q_n}\to\jentm\mu pq$ and $\hm\mu{p_n}{q_n}\to\hm\mu pq$ as
$n\to\infty$.
\item For every $n\in\N$, $\hm\mu{p_n}{q_n}=\bar h(\lambda_n^{p,q})$, and
\[
\frac{\mathcal J(\lambda_n^{p,q})+\mathcal J\bigl((\lambda_n^{p,q})^\top\bigr)}{\log2}\le
\entm\mu p+\entm\mu q .
\]
\item For $k\le n$,
\[
\frac{\mathcal J(\lambda_n^{p,p_k})+\mathcal J\bigl((\lambda_n^{p,p_k})^\top\bigr)}{\log2}\le
\entm\mu p-\entm\mu{p_k} .
\]
\end{enumerate}
In (e) the first identity holds for all measurable labels $p,q$, and (c) and (f) hold for every
measurable label $p$ of finite entropy.
\end{lemma}

\begin{proof}
(a) and (b) are the standard information inequalities written with $\negml$. Since $\log$ is
increasing, $\negml(\sum_it_i)\le\sum_i\negml(t_i)$ for finitely many $t_i\ge0$, which is
$G_T(u)\ge0$. For $U=\sum u>0$ the identity $\negml(Ut)=t\negml(U)+U\negml(t)$ gives
$G_T(u)=U\sum_r\negml(u_r/U)$, and $G_T(u)=0$ for $U=0$; the second assertion of (a) is then the
concavity of $\negml$ with the weights $U/(U+V)$ and $V/(U+V)$, applied for each $r$ (it is an
identity if $U=0$ or $V=\sum v=0$). For (b), (a) and induction over $A$ give
$\mathcal J(\nu)\le G_B\bigl(\sum_a\nu(a,\cdot)\bigr)\le\sum_b\negml\bigl(\sum_a\nu(a,b)\bigr)$,
the last step because $0\le\sum\nu\le1$ gives $\negml(\sum\nu)\ge0$; and a row that vanishes
outside one entry has gap zero.

(c) For $k<n$ the atoms $\{p_n=k\}$ and $\{p=k\}$ coincide, the atom $\{p_n=n\}$ is the disjoint
union of the atoms $\{p=k\}$, $k\ge n$, and $\{p_n=k\}=\emptyset$ for $k>n$. Hence
\[
\frac1{\log2}\sum_{k<n}\negml\bigl(\mu(p^{-1}(k))\bigr)\le\entm\mu{p_n}\le\entm\mu p .
\]
The left inequality drops the nonnegative term $k=n$. The right one uses that for a summable
family of nonnegative masses $t_i\le1$ with sum $t$ and summable $\negml(t_i)$ one has
$\negml(t)\le\sum_i\negml(t_i)$: finite subadditivity passes to the limit by continuity of
$\negml$. The left side tends to $\entm\mu p$, and the squeeze gives (c).

(d) Let $u\subseteq\N\times\N$ be finite, and choose $m\in\N$ sufficiently large that
$u\subseteq\Fin m\times\Fin m$. On $\Fin m\times\Fin m$ the atoms of $(p,q)$ and of $(p_m,q_m)$
coincide, so (b) for $\lambda_m^{p,q}$, whose marginals are the laws of $p_m$ and $q_m$, and the
right inequality of (c) give
\[
\sum_{r\in u}\negml\bigl(\mu\{(p,q)=r\}\bigr)\le\log2\cdot\jentm\mu{p_m}{q_m}
\le\log2\,\bigl(\entm\mu p+\entm\mu q\bigr).
\]
Bounded partial sums of a nonnegative family give summability. The squeeze of (c), now with the
atoms in $\Fin n\times\Fin n$, gives $\jentm\mu{p_n}{q_n}\to\jentm\mu pq$, and with (c) and the
continuity of the minimum $\hm\mu{p_n}{q_n}\to\hm\mu pq$.

(e) Write $\lambda=\lambda_n^{p,q}$, with marginals $\lambda_1,\lambda_2$, the laws of $p_n$ and
$q_n$. Since $\mathcal J(\lambda)=\sum\negml(\lambda)-\sum\negml(\lambda_1)$ and
$\mathcal J(\lambda^\top)=\sum\negml(\lambda)-\sum\negml(\lambda_2)$, subtracting the smaller of
the two marginal entropies from the joint entropy gives $\hm\mu{p_n}{q_n}=\bar h(\lambda)$. The
inequality is (b) for $\lambda$ and $\lambda^\top$, which gives
$\mathcal J(\lambda)\le\log2\cdot\entm\mu{q_n}$ and $\mathcal J(\lambda^\top)\le
\log2\cdot\entm\mu{p_n}$, together with (c).

(f) Put $\nu=\lambda_n^{p,p_k}$. Since $\min(\min(a,n),k)=\min(a,k)$ for $k\le n$, $\nu(a,b)=0$
unless $b=\min(a,k)$, so $\mathcal J(\nu)=0$ by (b), and therefore
$\mathcal J(\nu^\top)=\sum\negml(\nu_1)-\sum\negml(\nu_2)$ for the laws $\nu_1,\nu_2$ of $p_n$
and $p_k$. Thus $\mathcal J(\nu^\top)/\log2=\entm\mu{p_n}-\entm\mu{p_k}\le\entm\mu p-
\entm\mu{p_k}$ by (c).
\end{proof}

\subsection{Conditional types}\label{sec:partitions-types}

In this subsection $A$ is a finite set, $a=\card A$, $N\in\N$, and words are elements of
$A^{\Fin N}$. Permutations $\sigma$ of $\Fin N$ act on words by $x\mapsto x\circ\sigma^{-1}$.

\begin{definition}\label{def:types}
For words $x,y$ the \emph{joint type} of $(x,y)$ is the map $n^{x,y}\colon A\times A\to\N$,
$n^{x,y}(\alpha,\beta)=\card{\{i\in\Fin N:(x_i,y_i)=(\alpha,\beta)\}}$, and the letter counts of
$x$ are $n^x(\alpha)=\card{\{i:x_i=\alpha\}}$. The \emph{conditional type class} of $y$ given $x$
is $\Tcl xy=\{y'\in A^{\Fin N}:n^{x,y'}=n^{x,y}\}$, and
\[
\etype xy=\sum_{r\in A\times A}\negml\bigl(n^{x,y}(r)\bigr)-\sum_{\alpha\in A}\negml\bigl(n^x(\alpha)\bigr)
=\sum_\alpha n^x(\alpha)\log n^x(\alpha)-\sum_rn^{x,y}(r)\log n^{x,y}(r).
\]
\end{definition}

\begin{lemma}\label{lem:types}
Let $x,y$ be words.
\begin{enumerate}[label=(\alph*)]
\item The set of joint types $\{n^{x,y'}:y'\in A^{\Fin N}\}$ has at most $(N+1)^{a^2}$ elements,
and $\sum_{y'}1/\card{\Tcl x{y'}}$ equals its number of elements.
\item For every $y'\in\Tcl xy$ there is a permutation $\sigma$ of $\Fin N$ with
$x\circ\sigma^{-1}=x$ and $y\circ\sigma^{-1}=y'$.
\item $\card{\Tcl xy}\prod_rn^{x,y}(r)!=\prod_\alpha n^x(\alpha)!$.
\item $\log\card{\Tcl xy}\le\etype xy\le a^2\log(N+1)+\log\card{\Tcl xy}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A joint type is a map on the $a^2$ pairs with values in $\{0,\dots,N\}$, and the words $y'$
of a given joint type with $x$ form one class $\Tcl x{y'}$, which contributes $1$ to the sum.

(b) and (c) are the orbit argument. For every pair $c$ the fibres $\{i:(x_i,y'_i)=c\}$ and
$\{i:(x_i,y_i)=c\}$ have the same cardinality, and bijections between them give $\tau$ with
$(x_{\tau(i)},y_{\tau(i)})=(x_i,y'_i)$; put $\sigma=\tau^{-1}$. So the group of permutations
fixing $x$, which has $\prod_\alpha n^x(\alpha)!$ elements, acts transitively on $\Tcl xy$ by
$\sigma\mapsto y\circ\sigma$, with stabiliser the permutations fixing $x$ and $y$, of which there
are $\prod_rn^{x,y}(r)!$; this is (c).

(d) This is the standard conditional type class estimate. For natural numbers $k_\beta$ with
$s=\sum_\beta k_\beta$, the multinomial expansion of $s^s=(\sum_\beta k_\beta)^s$ gives
\[
s!\prod_\beta k_\beta^{k_\beta}\le\Bigl(\prod_\beta k_\beta!\Bigr)s^s\le(s+1)^{\card A}\,
s!\prod_\beta k_\beta^{k_\beta},
\]
with $0^0=1$: the first because the term with exponents $k$ is at most the sum, the second
because there are at most $(s+1)^{\card A}$ terms and each is at most the term with exponents
$k$, which follows from $l!\,l^m\le m!\,l^l$ for $l,m\in\N$. When $l=0$, the last inequality is
equality for $m=0$ and has zero left side for $m>0$; for $l>0$, compare the successive factors
between $l$ and $m$ with $l$. Apply this to every row $k_\beta=n^{x,y}(\alpha,\beta)$,
$s=n^x(\alpha)\le N$, multiply over $\alpha$, replace $\prod_\alpha n^x(\alpha)!/\prod_r
n^{x,y}(r)!$ by $\card{\Tcl xy}$ using (c), and take logarithms, since
$\etype xy=\log\prod_\alpha n^x(\alpha)^{n^x(\alpha)}-\log\prod_rn^{x,y}(r)^{n^{x,y}(r)}$.
\end{proof}

\subsection{The word table}\label{sec:partitions-table}

\Cref{thm:kraft-realization} bounds the squared distances of a configuration only from above, by
prescribed lengths, and controls them from below only on average, through the exponential row
sums. The word table turns this into a pointwise lower bound. The lengths are taken invariant
under simultaneous permutations of the coordinates, and averaging over these permutations makes
the squared distance from $x$ constant on the conditional type class $\Tcl xy$; the row sum at $x$
then contains $\card{\Tcl xy}$ equal terms, which forces this common value to be at least
$\lb\card{\Tcl xy}/K-1$, and by \cref{lem:types}(d) this is the conditional information up to the
error $b$.

\begin{proposition}\label{prop:word-table}
Let $A$ be a finite nonempty set with $a=\card A$, let $C>0$ have the comparison property, let
$N\in\N$ with $N>0$, and put $K=\max(1,4C)$, $b=a^2\lb(N+1)$ and, for words $x,y\in A^{\Fin N}$,
$w(x,y)=\max\bigl(\etype xy,\etype yx\bigr)/\log2$. There are a Hadamard space $Y$ and a map
$g\colon A^{\Fin N}\to Y$ such that for all words $x,y$
\[
K^{-1}\,\frac{w(x,y)}N-\frac{1+b}N\le d(g(x),g(y))^2\le\frac{w(x,y)}N+\frac{1+b}N .
\]
\end{proposition}

\begin{proof}
For words $x\ne y$ put
\[
c(x,y)=1+\lb\Bigl((N+1)^{a^2}\max\bigl(\card{\Tcl xy},\card{\Tcl yx}\bigr)\Bigr),
\]
and $c(x,x)=0$. Then $c$ is symmetric, $c(x,y)\ge1$ for $x\ne y$ since the argument of $\lb$ is at
least $1$, and $c(x\circ\sigma^{-1},y\circ\sigma^{-1})=c(x,y)$ for every permutation $\sigma$ of
$\Fin N$, because joint types and hence the cardinalities of type classes are invariant under
simultaneous permutation. For $x\ne y$, $2^{-c(x,y)}\le\frac12(N+1)^{-a^2}/\card{\Tcl xy}$, so by
\cref{lem:types}(a)
\[
\sum_{y\ne x}2^{-c(x,y)}\le\tfrac12(N+1)^{-a^2}\sum_y\frac1{\card{\Tcl xy}}\le\tfrac12\le1 .
\]
By \cref{lem:types}(d) and $\lb t=\log t/\log2$,
$\lb\max(\card{\Tcl xy},\card{\Tcl yx})\le w(x,y)$, hence
\begin{equation*}
c(x,y)\le1+b+w(x,y)\quad(x\ne y),\qquad
w(x,y)-b\le\lb\max\bigl(\card{\Tcl xy},\card{\Tcl yx}\bigr).
\tag{$\ast$}
\end{equation*}

\Cref{thm:kraft-realization}, applied on the finite nonempty set $A^{\Fin N}$, gives a Hadamard
space $X_0$ and $f\colon A^{\Fin N}\to X_0$ with $d(f(x),f(y))^2\le c(x,y)$ for $x\ne y$ and
$\sum_y2^{-4Cd(f(x),f(y))^2}\le2^{4C}$ for every $x$. Since $4C\le K$, also
$\sum_y2^{-Kd(f(x),f(y))^2}\le2^{4C}\le2^K$. Let
\[
\bar D(x,y)=\frac1{N!}\sum_{\sigma\in\Sym(\Fin N)}d\bigl(f(x\circ\sigma^{-1}),f(y\circ\sigma^{-1})\bigr)^2 .
\]
Then $\bar D$ is symmetric, $\bar D(x,x)=0$, $\bar D(x\circ\tau^{-1},y\circ\tau^{-1})=\bar D(x,y)$
for every permutation $\tau$, and $\bar D(x,y)\le c(x,y)$ for $x\ne y$, since every term is at most
$c(x\circ\sigma^{-1},y\circ\sigma^{-1})=c(x,y)$. By convexity of $t\mapsto2^t$, then reindexing
$y\mapsto y\circ\sigma^{-1}$ in each row,
\[
\sum_y2^{-K\bar D(x,y)}\le\frac1{N!}\sum_\sigma\sum_y2^{-Kd(f(x\circ\sigma^{-1}),f(y))^2}\le2^K .
\]
If $y'\in\Tcl xy$, \cref{lem:types}(b) gives $\sigma$ with $x\circ\sigma^{-1}=x$ and
$y\circ\sigma^{-1}=y'$, so $\bar D(x,y')=\bar D(x,y)$. Keeping only the terms $y'\in\Tcl xy$ in
the row sum gives $\card{\Tcl xy}2^{-K\bar D(x,y)}\le2^K$, that is
$\lb\card{\Tcl xy}/K-1\le\bar D(x,y)$; by symmetry of $\bar D$ the same holds with $\Tcl yx$, so
$\lb\max(\card{\Tcl xy},\card{\Tcl yx})/K-1\le\bar D(x,y)$. With ($\ast$), $K\ge1$ and $b\ge0$,
\[
K^{-1}w(x,y)-1-b\le\frac{w(x,y)-b}K-1\le\bar D(x,y)\le1+b+w(x,y),
\]
where the upper bound uses ($\ast$) for $x\ne y$ and $\bar D(x,x)=0\le1+b+w(x,x)$.

Finally let $Y$ be the weighted product of copies of $X_0$ indexed by $\Sym(\Fin N)$ with all
weights $1/(N\cdot N!)>0$ (\cref{def:realizable}(a), \cref{lem:realizable}(a)), and
$g(x)=(f(x\circ\sigma^{-1}))_\sigma$. Then $d(g(x),g(y))^2=\bar D(x,y)/N$, and dividing the last
display by $N$ gives the assertion.
\end{proof}

\subsection{Sampling}\label{sec:partitions-sampling}

For a finite set $R$, $N\in\N$, a word $z\in R^{\Fin N}$ and $P\subseteq R$ we write
$F_P(z)=\card{\{i:z_i\in P\}}/N$ for the frequency of $P$ in $z$, and for a law $w$ on $R$ we write
$w^{\otimes N}(z)=\prod_{i\in\Fin N}w(z_i)$, which is a law on $R^{\Fin N}$. For a finite set $A$ a
word $z\in(A\times A)^{\Fin N}$ has coordinate words $z^1,z^2\in A^{\Fin N}$. For $N>0$, define
the empirical law by $\hat z(r)=F_{\{r\}}(z)$ for $r\in A\times A$.

\begin{lemma}\label{lem:sample}
\begin{enumerate}[label=(\alph*)]
\item For every real $\varepsilon>0$ there is $M\in\R$ such that for every finite set $R$, every law
$w$ on $R$, every $P\subseteq R$ and every $N\in\N$ with $N>0$,
\[
\sum_{z\in R^{\Fin N}}w^{\otimes N}(z)\,\Bigl|\negml\bigl(F_P(z)\bigr)-\negml\Bigl(\sum_{\alpha\in P}w(\alpha)\Bigr)\Bigr|
\le\varepsilon+\frac MN .
\]
\end{enumerate}
Let $A$ be a finite set, $N\in\N$ with $N>0$, and let $w(x,y)$ be as in \cref{prop:word-table}.
\begin{enumerate}[label=(\alph*),resume]
\item For every $z\in(A\times A)^{\Fin N}$, $w(z^1,z^2)/N=\bar h(\hat z)$.
\item For every law $\nu$ on $A\times A$,
\[
\sum_z\nu^{\otimes N}(z)\,\frac{w(z^1,z^2)}N\le\frac{\mathcal J(\nu)+\mathcal J(\nu^\top)}{\log2}.
\]
\item Let $\varepsilon>0$ and $M\ge0$ satisfy the conclusion of (a), let $\nu$ be a law on
$A\times A$ and $S\subseteq A\times A$ with $\nu(r)=0$ for $r\notin S$. Then
\[
\sum_z\nu^{\otimes N}(z)\,\Bigl|\frac{w(z^1,z^2)}N-\bar h(\nu)\Bigr|\le
\frac{4\card S(\varepsilon+M/N)}{\log2}.
\]
\end{enumerate}
For $n\in\N$ put $N_n=(n+1)^4$ and $s_n=\bigl(1+(n+1)^2\lb(N_n+1)\bigr)/N_n$, and for a law
$\nu$ on $\Fin{n+1}\times\Fin{n+1}$ put
$\mathcal E_n(\nu)=\sum_{z}\nu^{\otimes N_n}(z)\,w(z^1,z^2)/N_n$, the sum over
$z\in(\Fin{n+1}\times\Fin{n+1})^{\Fin{N_n}}$.
\begin{enumerate}[label=(\alph*),resume]
\item $0\le s_n\le6/(n+1)$ for every $n$; in particular $s_n\to0$.
\item Let $c,n_0\in\N$ and $L\in\R$, and for every $n$ let $\nu_n$ be a law on
$\Fin{n+1}\times\Fin{n+1}$ and $S_n\subseteq\Fin{n+1}\times\Fin{n+1}$ with $\card{S_n}\le c$ and
$\nu_n(r)=0$ for $r\notin S_n$, such that $\bar h(\nu_n)=L$ for every $n\ge n_0$. Then
$\mathcal E_n(\nu_n)\to L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the law of large numbers for a finite alphabet, uniformly in the law. By uniform
continuity of $\negml$ on $[0,1]$ choose $\delta>0$ with $\abs{\negml(s)-\negml(t)}<\varepsilon$
for $s,t\in[0,1]$, $\abs{s-t}<\delta$, and put $M=\delta^{-2}$; as $0\le\negml\le e^{-1}$ on
$[0,1]$, the integrand is at most $\varepsilon$ plus the indicator of
$\{\abs{F_P-\sum_{\alpha\in P}w(\alpha)}\ge\delta\}$, whose mass is at most $1/(N\delta^2)$ by
the Chebyshev inequality for the $N$ independent terms $[z_i\in P]/N$ of variance at most
$1/N^2$.

(b) With $n^{z^1,z^2}(r)=N\hat z(r)$, $n^{z^1}(\alpha)=N\sum_\beta\hat z(\alpha,\beta)$ and
$\negml(Nt)=N\negml(t)-Nt\log N$, the terms with $\log N$ cancel and
$\etype{z^1}{z^2}/N=\mathcal J(\hat z)$; exchanging the coordinates gives the transpose.

(c) By $G_T(cu)=c\,G_T(u)$ for $c\ge0$ and \cref{lem:truncation}(a), $\mathcal J$ and
$\nu\mapsto\mathcal J(\nu^\top)$ are concave and nonnegative on nonnegative arrays, so
$\bar h(\hat z)\le(\mathcal J(\hat z)+\mathcal J(\hat z^\top))/\log2$. The mean of $\hat z$ under
$\nu^{\otimes N}$ is $\nu$, and Jensen's inequality with (b) gives (c).

(d) Expanding $\mathcal J$, $\abs{\mathcal J(\hat z)-\mathcal J(\nu)}$ is at most the sum of
$\abs{\negml(\hat z(r))-\negml(\nu(r))}$ over $r$ and of the corresponding differences of the
row sums over $\alpha$. Terms with $r\notin S$, or with $\alpha$ not a first coordinate of an
element of $S$, vanish almost surely; each other term has mean at most $\varepsilon+M/N$ by (a),
with $P=\{r\}$ or $P=\{r:r_1=\alpha\}$. The transpose is treated by swapping the two coordinates
of every letter, and $\abs{\max(a,b)-\max(a',b')}\le\abs{a-a'}+\abs{b-b'}$ and (b) give (d).

(e) With $m=n+1$, $\lb(m^4+1)\le1+4m$, so $s_n\le(1+m^2(1+4m))/m^4\le6/m$.

(f) Given $\theta>0$, put $\varepsilon=\theta\log2/(8(c+1))$, take $M$ from (a), replace it by $\max(M,0)$, which also satisfies (a), and take $N_0$
with $M/N_n\le\varepsilon$ for $n\ge N_0$; this is the diagonal choice of the sample sizes. For
$n\ge\max(N_0,n_0)$, (d) gives $\abs{\mathcal E_n(\nu_n)-L}\le8c\varepsilon/\log2<\theta$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:partitions}}{the embedding theorem}}\label{sec:partitions-proof}

Assume \hypH{}. By \cref{thm:energy-comparison} there is $C>0$ with the comparison property; put
$K=\max(1,4C)\ge1$. The proof has six steps; the first fixes everything that does not depend on the
probability space.

\medskip\noindent Step 1 (tables and the law function). For $n\in\N$ apply \cref{prop:word-table} to the
alphabet $\Fin{n+1}$ and the length $N_n=(n+1)^4$ of \cref{lem:sample}; since
$\card{\Fin{n+1}}^2=(n+1)^2$, the additive error $(1+b)/N_n$ is $s_n$. We obtain Hadamard spaces
$Y_n$ and maps $g_n\colon\Fin{n+1}^{\Fin{N_n}}\to Y_n$ with
\[
K^{-1}\frac{w(x,y)}{N_n}-s_n\le d(g_n(x),g_n(y))^2\le\frac{w(x,y)}{N_n}+s_n .
\]
For $\nu\colon\Fin{n+1}\times\Fin{n+1}\to\R$ put
$\mathcal D_n(\nu)=\sum_z\prod_{i\in\Fin{N_n}}\nu(z_i)\,d(g_n(z^1),g_n(z^2))^2$. For a law $\nu$, summing the display
against the law $\nu^{\otimes N_n}$ gives
\begin{equation*}
K^{-1}\mathcal E_n(\nu)-s_n\le\mathcal D_n(\nu)\le\mathcal E_n(\nu)+s_n .
\tag{$\ast$}
\end{equation*}
For a measure $\xi$ on $\N\times\N$ let $\xi_n(a,b)$ be the real value, in the sense of
\cref{sec:conventions}, of $\xi\{(k,l):\min(k,n)=a,\ \min(l,n)=b\}$ for $(a,b)\in
\Fin{n+1}\times\Fin{n+1}$, and put $\delta(\xi)=\ulim\bigl(\mathcal D_n(\xi_n)\bigr)_n$, with
$\ulim$ as in \cref{def:realizable}(b). This defines $\delta$ on all measures on $\N\times\N$.

\medskip\noindent Step 2 (the space). Fix a measurable space $\Omega$ with a probability measure
$\mu$. For $n\in\N$ let $S_n$ be the set of maps $F\colon\Omega^{\Fin{N_n}}\to Y_n$ with finite
range and measurable fibres, with $d(F,G)^2=\int d(F(\omega),G(\omega))^2\,d\mu^{\otimes N_n}(\omega)$,
a pseudometric by the Cauchy--Schwarz inequality. The pointwise midpoint of $F$ and $G$ lies in
$S_n$, and the midpoint identities and CN hold in $S_n$ by integration of those of $Y_n$. The
ultralimit completeness argument of \cref{lem:realizable}(b) applies to pseudometric factors
without completeness, and its midpoint argument requires only the midpoint identities and CN in
each factor; so \cref{def:realizable}(b),(c) and \cref{lem:realizable}(b),(c) apply to the
spaces $S_n$. Equivalently, one can first pass to the metric quotients of the $S_n$.

For a measurable label $p$ let $P_n(p)\in S_n$ be the map
$\omega\mapsto g_n\bigl((\min(p(\omega_i),n))_{i}\bigr)$, and let $o_n=P_n(0)$ for the constant
label $0$. The word $(\min(p(\omega_i),n),\min(q(\omega_i),n))_i$ has the law
$(\lambda_n^{p,q})^{\otimes N_n}$ under the product measure, so
\begin{equation*}
d\bigl(P_n(p),P_n(q)\bigr)^2=\mathcal D_n(\lambda_n^{p,q})
\qquad\text{for measurable labels }p,q.
\tag{$\ast\ast$}
\end{equation*}
If $p$ is measurable of finite entropy, then by ($\ast\ast$), ($\ast$),
\cref{lem:sample}(c),(e) and \cref{lem:truncation}(e) for the pair $(p,0)$, together with
$\entm\mu0=0$,
\[
d\bigl(P_n(p),o_n\bigr)^2\le\mathcal E_n(\lambda_n^{p,0})+s_n\le\entm\mu p+\entm\mu0+6
=\entm\mu p+6 .
\]
So $(P_n(p))_n$ is a bounded sequence based at $(o_n)_n$. Let $X$ be the ultralimit of the
$S_n$ based at $(o_n)$, a Hadamard space by the preceding paragraph, and for every label $p$ put
$x_p=[(P_n(p))_n]$ if $p$ is measurable of finite entropy and $x_p=[(o_n)_n]$ otherwise.

\medskip\noindent Step 3 (the law function). Let $p,q$ be measurable of finite entropy. By
\cref{lem:realizable}(b) and ($\ast\ast$), $\mathcal D_n(\lambda_n^{p,q})\to d(x_p,x_q)^2$ along
$\mathfrak U$. For $\xi=(p,q)_*\mu$ we have $\xi_n=\lambda_n^{p,q}$, since the preimage under
$(p,q)$ of $\{(k,l):(\min(k,n),\min(l,n))=(a,b)\}$ is the atom defining $\lambda_n^{p,q}(a,b)$.
Hence $d(x_p,x_q)^2=\delta((p,q)_*\mu)$.

\medskip\noindent Step 4 (bounded labels). Let $p,q$ be measurable with $p,q\le n_0$ everywhere; they have
finite entropy since $p=p_{n_0}$ and $q=q_{n_0}$ take finitely many values. Let $S_n'$ be the image
of $\Fin{n_0+1}\times\Fin{n_0+1}$ under $(k,l)\mapsto(\min(k,n),\min(l,n))$; then
$\card{S_n'}\le(n_0+1)^2$ and $\lambda_n^{p,q}$ vanishes outside $S_n'$. For $n\ge n_0$,
\cref{lem:truncation}(e) gives $\bar h(\lambda_n^{p,q})=\hm\mu{p_n}{q_n}=\hm\mu pq$. By
\cref{lem:sample}(f), $\mathcal E_n(\lambda_n^{p,q})\to\hm\mu pq$, and $s_n\to0$ by
\cref{lem:sample}(e). Passing to the limit along $\mathfrak U$, which is finer than the cofinite
filter, in ($\ast$) with $\nu=\lambda_n^{p,q}$, and using Step 3,
\[
K^{-1}\hm\mu pq\le d(x_p,x_q)^2\le\hm\mu pq .
\]

\medskip\noindent Step 5 (general labels). Let $p$ be measurable of finite entropy and $k\in\N$; then $p_k$ is
measurable of finite entropy. For $n\ge k$, which holds along $\mathfrak U$, ($\ast\ast$),
($\ast$), \cref{lem:sample}(c) and \cref{lem:truncation}(f) give
$d(P_n(p),P_n(p_k))^2\le\entm\mu p-\entm\mu{p_k}+s_n$, hence in the limit
\[
d(x_p,x_{p_k})^2\le\entm\mu p-\entm\mu{p_k},
\]
which tends to $0$ as $k\to\infty$ by \cref{lem:truncation}(c). Let now $p,q$ be measurable of
finite entropy. By the triangle inequality,
$\abs{d(x_{p_k},x_{q_k})-d(x_p,x_q)}\le d(x_{p_k},x_p)+d(x_{q_k},x_q)\to0$. By Step 4 applied to
$p_k,q_k\le k$,
$K^{-1}\hm\mu{p_k}{q_k}\le d(x_{p_k},x_{q_k})^2\le\hm\mu{p_k}{q_k}$, and
$\hm\mu{p_k}{q_k}\to\hm\mu pq$ by \cref{lem:truncation}(d). Letting $k\to\infty$ gives
$K^{-1}\hm\mu pq\le d(x_p,x_q)^2\le\hm\mu pq$.

\medskip\noindent Step 6 (the action). Let $\Gamma$ act on $\Omega$ such that every translation
$\omega\mapsto\gamma\omega$ is measurable and carries $\mu$ to $\mu$. Then the diagonal translation
$(\omega_i)_i\mapsto(\gamma\omega_i)_i$ carries $\mu^{\otimes N_n}$ to $\mu^{\otimes N_n}$. For
$F\in S_n$ put $(\rho_n(\gamma)F)(\omega)=F(\gamma^{-1}\omega)$. By the change of variables formula,
$\rho_n(\gamma)$ preserves $d$; we have $\rho_n(1)F=F$ and
$\rho_n(\gamma\gamma')=\rho_n(\gamma)\rho_n(\gamma')$, so $\rho_n$ is a homomorphism into the
surjective isometries of $S_n$. Since $o_n$ is constant, $\rho_n(\gamma)o_n=o_n$, so the condition
of \cref{def:realizable}(c) holds with $C=0$, and the limit action is a homomorphism
$\rho\colon\Gamma\to\Isom(X)$. If $p$ is measurable of finite entropy, so is
$p(\gamma^{-1}\cdot)$: it is measurable, and its atoms $\{p(\gamma^{-1}\cdot)=k\}$ are preimages
of the atoms of $p$ under a measure preserving map, so they have the same masses. Pointwise
$\rho_n(\gamma)P_n(p)=P_n(p(\gamma^{-1}\cdot))$, hence
$\rho(\gamma)x_p=x_{p(\gamma^{-1}\cdot)}$.

Steps 3, 5 and 6 are the three assertions of \cref{thm:partitions}, with $K=\max(1,4C)$ and the
function $\delta$ of Step 1, which was chosen before the probability space.

\section{Actions from finite permutations}\label{sec:sofic}

This section proves \cref{thm:sofic-gaussian,cor:sofic-actions}. A sofic group is
modelled by permutations of finite sets (\cref{lem:permutation-models}); on each model the vertices
are placed in a Hadamard space by \cref{thm:kraft-realization}, with lengths given by the
generators; the permutations act on the normalised square product of \cref{def:realizable}(a),
and the action of $\Gamma$ is obtained in an ultralimit (\cref{sec:sofic-proof}). The exponential
orbit bound then gives metric properness, and with a fixed point it forces finiteness
(\cref{sec:sofic-proper}).

\begin{definition}\label{def:sofic}
For a finite nonempty set $V$ and $\sigma,\tau\in\Sym(V)$ the \emph{normalised Hamming distance}
is $\dH(\sigma,\tau)=\card{\{v\in V:\sigma(v)\ne\tau(v)\}}/\card V$. A group $\Gamma$ is
\emph{sofic} if for every finite set $F\subseteq\Gamma$ and every real $\varepsilon>0$ there are
$n\in\N$ and a map $\sigma\colon\Gamma\to\Sym(\Fin{n+1})$ with $\sigma(1)=1$,
$\dH(\sigma(gh),\sigma(g)\sigma(h))\le\varepsilon$ for all $g,h\in F$, and
$\dH(\sigma(g),1)\ge1-\varepsilon$ for every $g\in F$ with $g\ne1$.
\end{definition}

For a set $\iota$ let $F(\iota)$ be the free group on $\iota$, with generators also written
$i\in\iota$; for a group $\Gamma$ and $s\colon\iota\to\Gamma$ let $\pi_s\colon F(\iota)\to\Gamma$
be the homomorphism with $\pi_s(i)=s_i$. The normalised Hamming distance
satisfies $0\le\dH\le1$, is symmetric, satisfies the triangle inequality, and
$\dH(\rho\sigma,\rho\tau)=\dH(\sigma\rho,\tau\rho)=\dH(\sigma^{-1},\tau^{-1})=\dH(\sigma,\tau)$,
$\dH(\sigma^{-1},\tau)=\dH(1,\sigma\tau)$, and the proportion of fixed points of $\rho$ is
$1-\dH(\rho,1)$.

\subsection{Permutation models}\label{sec:sofic-models}

\begin{lemma}\label{lem:permutation-models}
\begin{enumerate}[label=(\alph*)]
\item Let $\Gamma$ be a countable sofic group, $\iota$ a countable set and $s\colon\iota\to\Gamma$
a map. There are $m\colon\N\to\N$, homomorphisms $\sigma_n\colon F(\iota)\to\Sym(\Fin{m_n+1})$
and finite sets $I_n\subseteq\iota$ such that $\sigma_n(i)=1$ for $i\notin I_n$, and for every
$w\in F(\iota)$, $\dH(\sigma_n(w),1)\to0$ if $\pi_s(w)=1$ and $\dH(\sigma_n(w),1)\to1$ if
$\pi_s(w)\ne1$.
\item Let $V$ be a finite nonempty set, $I\subseteq\iota$ finite, $\tau\colon\iota\to\Sym(V)$ and
$c\colon\iota\to\R$. For $x,y\in V$ let $\mathcal N(x,y)=\{i\in I:\ y=\tau_ix\text{ or }x=\tau_iy\}$
and
\[
\ell(x,y)=\begin{cases}0,&x=y,\\ \min_{i\in\mathcal N(x,y)}c_i,&x\ne y,\ \mathcal N(x,y)\ne\emptyset,\\
\lb(2\card V),&x\ne y,\ \mathcal N(x,y)=\emptyset.\end{cases}
\]
Then $\ell$ is symmetric and vanishes on the diagonal; if $c_i\ge1$ for every $i$, then
$\ell(x,y)\ge1$ for $x\ne y$; $\ell(x,\tau_ix)\le c_i$ for $i\in I$ and $x\ne\tau_ix$; and if
$\sum_{i\in I}2^{1-c_i}\le\frac12$, then $\sum_{y\ne x}2^{-\ell(x,y)}\le1$ for every $x$.
\item If $C$ has the comparison property and $C\le C'$, then $C'$ has the comparison property.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the standard passage from sofic approximations to homomorphisms of the free group. Enumerate
$\Gamma$ as $\gamma(0),\gamma(1),\dots$ and $\iota$ by an injection $e\colon\iota\to\N$, put
$F_n=\{\gamma(0),\dots,\gamma(n)\}$, $\varepsilon_n=1/(n+1)$ and $I_n=\{i:e(i)<n\}$, take
$\sigma'_n\colon\Gamma\to\Sym(\Fin{m_n+1})$ from \cref{def:sofic} for $F_n$ and $\varepsilon_n$,
and let $\sigma_n$ be the homomorphism with $\sigma_n(i)=\sigma'_n(s_i)$ for $i\in I_n$ and
$\sigma_n(i)=1$ otherwise. By induction on $w$, using the invariance of $\dH$ under
multiplication, the triangle inequality, the bound
$\dH(\sigma'_n(gh),\sigma'_n(g)\sigma'_n(h))\le\varepsilon_n$ for $g,h\in F_n$ (every element of
$\Gamma$ lies in $F_n$ for large $n$) and $\dH(\sigma^{-1},\tau)=\dH(1,\sigma\tau)$ for inverse
letters, $\dH(\sigma_n(w),\sigma'_n(\pi_s(w)))\to0$; this gives both limits, since
$\sigma'_n(1)=1$ and $\dH(\sigma'_n(g),1)\ge1-\varepsilon_n$ for $1\ne g\in F_n$.

(b) Symmetry and the diagonal are clear, and $\lb(2\card V)\ge1$ gives $\ell\ge1$ off the
diagonal when $c\ge1$. For $i\in I$ and $x\ne\tau_ix$ we have $i\in\mathcal N(x,\tau_ix)$, so
$\ell(x,\tau_ix)\le c_i$. For $y\ne x$, $2^{-\ell(x,y)}\le\sum_{i\in\mathcal N(x,y)}2^{-c_i}+
1/(2\card V)$. Each $\tau_i$ contributes at most two neighbours $\tau_ix$ and $\tau_i^{-1}x$ of $x$,
which may coincide, so summing over $y\ne x$ gives at most $\sum_{i\in I}2\cdot2^{-c_i}+\frac12\le1$.

(c) In \cref{def:comparison-property}, $\cent{\symz\alpha}\ge0$, every row term
$w_x\negml(w(x,y)/w_x)$ being nonnegative, and $\beta\ge0$; so
$C(1+\beta)(1+\cent{\symz\alpha})\le C'(1+\beta)(1+\cent{\symz\alpha})$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:sofic-gaussian}}{the Gaussian action theorem}}\label{sec:sofic-proof}

Assume \hypH{}. By \cref{thm:energy-comparison} there is $C>0$ with the comparison property; by
\cref{lem:permutation-models}(c) so has $C'=\max(C,\frac14)>0$. Put $K=4C'$, so $K\ge1$. Let
$\Gamma$, $s$ and $c$ be as in \cref{thm:sofic-gaussian}, and write $\iota$ for its countable index
set $I$.

\medskip\noindent Step 1 (finite configurations). Let $m$, $\sigma_n$ and $I_n$ be given by
\cref{lem:permutation-models}(a), and put $V_n=\Fin{m_n+1}$. Since the terms are positive,
$\sum_{i\in I_n}2^{1-c_i}\le\sum_i2^{1-c_i}\le\frac12$. \Cref{lem:permutation-models}(b) with
$\tau_i=\sigma_n(i)$ and \cref{thm:kraft-realization} with the constant $C'$ give a Hadamard space
$X_n$ and $f_n\colon V_n\to X_n$ with $d(f_n(x),f_n(y))^2\le\ell(x,y)$ for $x\ne y$ and
$\sum_y2^{-Kd(f_n(x),f_n(y))^2}\le2^K$ for every $x$. Then
\[
d\bigl(f_n(x),f_n(\sigma_n(i)x)\bigr)^2\le c_i\qquad\text{for all }i\in\iota,\ x\in V_n:
\]
if $\sigma_n(i)x=x$ the left side is $0\le c_i$; otherwise $i\in I_n$, because $\sigma_n(i)=1$ for
$i\notin I_n$, and the left side is at most $\ell(x,\sigma_n(i)x)\le c_i$.

\medskip\noindent Step 2 (path bounds). For every $w\in F(\iota)$ there is $L_w\ge0$ such that for
every finite set $V$, every homomorphism $\tau\colon F(\iota)\to\Sym(V)$, every pseudometric space
$X$ and every $f\colon V\to X$ with $d(f(x),f(\tau(i)x))^2\le c_i$ for all $i,x$,
$d(f(x),f(\tau(w)^{-1}x))\le L_w$ for every $x$. For each $w$, choose a reduced word and let $L_w$
be the sum of $\sqrt{\max(c_i,0)}$ over its letters, counting multiplicity and ignoring signs.
Concatenation and cancellation give $L_{uv}\le L_u+L_v$. The path estimate follows by the triangle
inequality along the chosen word, since a letter $i$ or $i^{-1}$ moves a point by at most
$\sqrt{\max(c_i,0)}$, by the hypothesis applied at $\tau(i)^{-1}x$ or at $x$.

\medskip\noindent Step 3 (the limit action of the free group). Let $A_n=L^2(V_n;X_n)$, a Hadamard
space by \cref{lem:realizable}(a), with the point $p_n=f_n$, and let $F(\iota)$ act on $A_n$ by
$\rho_n(w)\varphi=\sigma_n(w)\cdot\varphi$. For $w\in F(\iota)$ the coordinate $v$ of
$\rho_n(w)p_n$ is $f_n(\sigma_n(w)^{-1}v)$, which equals $f_n(v)$ when $\sigma_n(w)v=v$, so by
Step 2
\[
d\bigl(\rho_n(w)p_n,p_n\bigr)^2\le L_w^2\,\dH\bigl(\sigma_n(w),1\bigr)\le L_w^2 .
\]
Hence the condition of \cref{def:realizable}(c) holds, and by \cref{lem:realizable}(b),(c) the
ultralimit $Z$ of the $A_n$ based at $(p_n)$ is a Hadamard space with the limit action $\rho$ of
$F(\iota)$; let $o=[(p_n)_n]$. Then $d(\rho_n(w)p_n,p_n)\to d(\rho(w)o,o)$ along $\mathfrak U$.

\medskip\noindent Step 4 (the kernel). If $\pi_s(w)=1$, then $\dH(\sigma_n(w),1)\to0$ by
\cref{lem:permutation-models}(a), so $d(\rho_n(w)p_n,p_n)\to0$ along the cofinite filter and
hence along $\mathfrak U$, and $\rho(w)o=o$. Let $S=\{\rho(u)o:u\in F(\iota)\}$, which is countable
because $F(\iota)$ is countable. If $\pi_s(w)=1$, then $\pi_s(u^{-1}wu)=1$ for every $u$, so
$\rho(w)\rho(u)o=\rho(u)\rho(u^{-1}wu)o=\rho(u)o$: every element of the kernel of $\pi_s$ fixes $S$
pointwise.

\medskip\noindent Step 5 (the hull). Let $S_0=S$, let $S_{j+1}$ be $S_j$ together with all
midpoints $\mathrm{mid}(x,y)$, $x,y\in S_j$, and let $H$ be the closure of $\bigcup_jS_j$. Every
$S_j$ is countable, so $H$ is separable. The union is closed under midpoints and $\mathrm{mid}$ is
continuous, so $H$ is closed under midpoints; being closed in a complete space, $H$ is complete, and
with the restricted metric it is a Hadamard space. An isometry of $Z$ maps midpoints to midpoints,
by uniqueness of midpoints; hence an isometry $\phi$ with $\phi(S)\subseteq S$ satisfies
$\phi(S_j)\subseteq S_j$ for all $j$ and, by continuity, $\phi(H)\subseteq H$, and an isometry
fixing $S$ pointwise fixes $H$ pointwise. Every $\rho(u)$ and its inverse $\rho(u^{-1})$ map $S$
into $S$, so $\rho$ restricts to a homomorphism $\rho_H\colon F(\iota)\to\Isom(H)$, and by Step 4
the kernel of $\pi_s$ lies in the kernel of $\rho_H$. Since $s$ generates $\Gamma$, $\pi_s$ is
surjective, and there is a homomorphism $\rho_\Gamma\colon\Gamma\to\Isom(H)$ with
$\rho_\Gamma(\pi_s(w))=\rho_H(w)$ for all $w$. The point $o=\rho(1)o$ lies in $S\subseteq H$.

\medskip\noindent Step 6 (generators). For $i\in\iota$,
\[
d\bigl(p_n,\rho_n(i)p_n\bigr)^2=\frac1{\card{V_n}}\sum_vd\bigl(f_n(v),f_n(\sigma_n(i)^{-1}v)\bigr)^2
\le c_i
\]
by Step 1 applied at $\sigma_n(i)^{-1}v$. In the limit,
$d(o,\rho_\Gamma(s_i)o)^2=d(o,\rho(i)o)^2\le c_i$.

\medskip\noindent Step 7 (the orbit sum). Choose $w_g\in F(\iota)$ with $\pi_s(w_g)=g$ for every
$g\in\Gamma$, and let $E\subseteq\Gamma$ be finite. Fix $n$, write $V=V_n$, $f=f_n$,
$\tau_g=\sigma_n(w_g)$ and $\Phi(x,y)=2^{-Kd(f(x),f(y))^2}\in(0,1]$, and let $B$ be the set of
$x\in V$ for which $\tau_g^{-1}x=\tau_{g'}^{-1}x$ for some $g\ne g'$ in $E$. By convexity of
$t\mapsto2^t$,
\[
2^{-Kd(p_n,\rho_n(w_g)p_n)^2}=2^{\frac1{\card V}\sum_x(-Kd(f(x),f(\tau_g^{-1}x))^2)}
\le\frac1{\card V}\sum_x\Phi(x,\tau_g^{-1}x).
\]
For $x\notin B$ the points $\tau_g^{-1}x$, $g\in E$, are distinct, so
$\sum_{g\in E}\Phi(x,\tau_g^{-1}x)\le\sum_y\Phi(x,y)\le2^K$; for $x\in B$ the sum is at most
$\card E$. Summing over $g\in E$ and exchanging the sums,
\[
\sum_{g\in E}2^{-Kd(p_n,\rho_n(w_g)p_n)^2}\le2^K+\card E\,\frac{\card B}{\card V}.
\]
Every $x\in B$ is a fixed point of $\tau_g\tau_{g'}^{-1}$ for some pair $g\ne g'$ in $E$, so
$\card B/\card V\le\sum_{g\ne g'}\bigl(1-\dH(\tau_g\tau_{g'}^{-1},1)\bigr)$. For $g\ne g'$ the word
$w_gw_{g'}^{-1}$ satisfies $\pi_s(w_gw_{g'}^{-1})=gg'^{-1}\ne1$, so
$\dH(\sigma_n(w_gw_{g'}^{-1}),1)\to1$ by \cref{lem:permutation-models}(a), and the right side of
the last display tends to $2^K$ as $n\to\infty$. The left side tends along $\mathfrak U$ to
$\sum_{g\in E}2^{-Kd(o,\rho(w_g)o)^2}=\sum_{g\in E}2^{-Kd(o,\rho_\Gamma(g)o)^2}$ by Step 3 and
continuity. Hence every finite partial sum of the nonnegative family
$(2^{-Kd(o,\rho_\Gamma(g)o)^2})_{g\in\Gamma}$ is at most $2^K$, so the family is summable and its
sum is at most $2^K$.

The space $H$ is a separable Hadamard space, and $\rho_\Gamma$ and $o$ have the properties of
\cref{thm:sofic-gaussian} with $K=4\max(C,\frac14)$.

\subsection{Properness and fixed points}\label{sec:sofic-proper}

An orbit sum as in \cref{thm:sofic-gaussian} forces metric properness: if $\rho$ is an isometric
action of a group $\Gamma$ on a metric space $X$, $o\in X$, $K\ge0$ and
$(2^{-Kd(o,\rho(g)o)^2})_{g\in\Gamma}$ is summable with sum at most $2^K$, then for every $R\in\R$
each $g$ with $d(o,\rho(g)o)\le R$ contributes at least $2^{-KR^2}$ to a sum of at most $2^K$, so
the set of these $g$ is finite, and since $d(o,\rho(g)o)\le d(x,\rho(g)x)+2d(o,x)$ the action is
metrically proper. For a countable set $\Gamma$ and an injection $e\colon\Gamma\to\N$ the costs
$c_g=3+e(g)\ge1$ satisfy $2^{1-c_g}=\frac14(\frac12)^{e(g)}$, so $(2^{1-c_g})_g$ is summable with
sum at most $\frac12$. Finally, a residually finite group $\Gamma$, that is, a group in which the
intersection of all normal subgroups of finite index is trivial, is sofic: for finite
$F\subseteq\Gamma$ the intersection $N$ of finitely many normal subgroups of finite index avoiding
the elements $g\ne1$ of $F$ is normal of finite index, and left translation on $\Gamma/N$,
transported to $\Fin{k}$ with $k=\card{\Gamma/N}$, is a homomorphism under which every $g\in F$
with $g\ne1$ moves every point, since $gxN=xN$ would give $g\in N$ by normality.

\begin{proof}[Proof of \cref{cor:sofic-actions}]
Assume \hypH{} for (a), (b) and (d). (a) Let $\Gamma$ be a countable sofic group. Apply
\cref{thm:sofic-gaussian} to $I=\Gamma$, $s$ the identity, which generates $\Gamma$, and the
costs $c_g=3+e(g)$ of the preceding paragraph. This gives a separable Hadamard space $X$, a
homomorphism $\rho\colon\Gamma\to\Isom(X)$ and $o\in X$ with an orbit sum at most $2^K$, so $\rho$
is metrically proper, and $X$ is nonempty since $o\in X$. (b) A countable residually finite group
is sofic, and (a) applies.

(d) Let $\Gamma$ be a countable group with $\FHad$. If $\Gamma$ is not sofic there is nothing to
prove. If it is sofic, (a) gives a metrically proper action $\rho$ on a nonempty separable
Hadamard space $X$; let $o\in X$. By $\FHad$ there is $q\in X$ with $\rho(g)q=q$ for every $g$,
and then
\[
d(o,\rho(g)o)\le d(o,q)+d(q,\rho(g)o)=d(o,q)+d(\rho(g)q,\rho(g)o)=2d(o,q)
\]
for every $g\in\Gamma$. Properness at $o$ with $R=2d(o,q)$ shows that $\Gamma$ is finite.

(c) Let $\Gamma$ be an infinite countable sofic group with $\FHad$. If \hypH{} held, (d) would
make $\Gamma$ finite or not sofic, which it is not; hence \hypH{} fails.
\end{proof}

\section{Rational heights and the inner product obstruction}\label{sec:height}


This section proves \cref{thm:height} and, in \cref{sec:inner}, \cref{thm:no-coarse}. The box labels $\bxl g$ of \cref{def:box} cut
$\F_p^d$ into boxes of side $\fl{\sqrt p}$ after the change of variables $g^{-1}$, and the
conditional entropy between $\bxl1$ and $\bxl g$ is controlled by the rational height
$\mht pg$. \Cref{lem:line-box} counts the points of an affine line modulo $p$ in a square box in
terms of the rational height of its slope; \cref{prop:lower-height} turns this count into the
lower bound, \cref{prop:upper-height} gives the upper bound, and \cref{sec:height-proof} combines
them with \cref{thm:partitions}. The lower bound and the upper bound for $d=3$ are used again in
\cref{sec:inner}.

\subsection{Rational heights and box partitions}\label{sec:defs-heights}

\begin{definition}\label{def:height}
Let $p\in\N$. For $a\in\Z/p$ the \emph{rational height} $\rht pa\in\N$ is the infimum of the set of
$L\in\N$ for which there are integers $u,v$ with $v\not\equiv0$ and $u\equiv av$ in $\Z/p$,
$\abs u\le L$ and $\abs v\le L$. For $d\in\N$ and $g\in\SL_d(\Z/p)$, with rows and columns indexed
by $\Fin d$,
\[
\mht pg=\max_{i,j\in\Fin d}\max\bigl(\rht p{g_{ij}},\rht p{(g^{-1})_{ij}}\bigr).
\]
\end{definition}

\begin{definition}\label{def:box}
Let $p,d\in\N$, put $b=\fl{\sqrt p}$, and let $g\in\SL_d(\Z/p)$. For
$U\in(\Z/p)^{\Fin d}$ the \emph{box vector} $\boxv gU\in\N^{\Fin d}$ has coordinates
\[
\boxv gU_i=\fl{[(g^{-1}U)_i]_p/b},\qquad i\in\Fin d,
\]
where $g^{-1}U$ is the product of the matrix $g^{-1}$ with the column vector $U$, and the \emph{box
label} of $g$ is the label $\bxl g=\enc\circ\boxv g{\cdot}$ on $(\Z/p)^{\Fin d}$, where
$\enc\colon\N^{\Fin d}\to\N$ is the injective encoding \texttt{Encodable.encode} of Mathlib. For a
prime $p$ the space $\F_p^d=(\Z/p)^{\Fin d}$ carries the uniform probability measure $\Unif$, which
gives every point mass $p^{-d}$, and $\bxl 1(U)=\enc\bigl((\fl{[U_i]_p/b})_i\bigr)$.
\end{definition}

For a prime $p$, $i,j\in\Fin3$ and $t\in\F_p$ let $e_{ij}(t)\in\SL_3(\F_p)$ be $I+tE_{ij}$ if
$i\ne j$, where $E_{ij}$ is the matrix unit, and the identity if $i=j$.

Throughout we use the entropy gap $G_T$, the natural conditional entropy $\mathcal J$ and the
transpose $\nu^\top$ of \cref{sec:partitions-finite}; by \cref{lem:truncation}(a),
$\mathcal J(\nu)\ge0$ when $\nu\ge0$. For a finite measure $\mu$ on a finite set $\Omega$ with all
subsets measurable, and for maps $X,Y$ to finite sets, write $\nu_{X,Y}$ for their joint mass
array, $\nu_{X,Y}(x,y)=\mu\{\omega:X(\omega)=x,\ Y(\omega)=y\}$. If $\mu$ is a probability measure
and $P,Q$ are labels with values at most $n$, then $P_n=P$, $Q_n=Q$ and $\nu_{P,Q}=\lambda_n^{P,Q}$
when $P,Q$ are regarded as maps to $\Fin{n+1}$, so by \cref{lem:truncation}(e)
\begin{equation*}\tag{M}
\hm\mu PQ=\frac{\max\bigl(\mathcal J(\nu_{P,Q}),\,\mathcal J(\nu_{P,Q}^{\top})\bigr)}{\log2}.
\end{equation*}

\subsection{A line in a box}\label{sec:height-line}

Integers are mapped to $\F_p$ by
reduction, and a congruence $u\equiv w$ between integers or elements of $\F_p$ means equality in
$\F_p$.

\begin{lemma}\label{lem:line-box}
Let $p$ be a prime, $b=\fl{\sqrt p}$, $a\in\F_p$ and $L=\rht pa$.
\begin{enumerate}[label=(\alph*)]
\item $1\le L\le b+1$.
\item Let $u,v\in\Z$ with $v\not\equiv0$, $u\equiv av$, $\abs u\le L$ and $\abs v\le L$. If
$\tau,\sigma\in\Z$ satisfy $\sigma\equiv a\tau$ and $v\sigma=u\tau$, then there is $r\in\Z$
with $\tau=rv$ and $\sigma=ru$.
\item For $e\in\Z$ and $m\in\N$ let $P(a,e,m)$ be the set of pairs
$(x,y)\in\Fin m\times\Fin m$ with $y\equiv ax+e$. Then
\[
\card{P(a,e,m)}\le\bigl(\fl{m/L}+1\bigr)\bigl(\fl{4Lm/p}+1\bigr).
\]
\item If $p\ge5$, then $\card{P(a,e,b)}\le21b/L$ for every $e\in\Z$, the right side being a
quotient of real numbers.
\item Let $c\in\F_p$ and $m,x,y\in\N$ with $m>0$. The number of $t\in\F_p$ with
$\fl{[t]_p/m}=x$ and $\fl{[at+c]_p/m}=y$ is at most $\card{P(a,e,m)}$ for
$e=[a\,xm+c-ym]_p$, where $xm$ and $ym$ are read in $\F_p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The pair $([a]_p,1)$ shows that the set defining $L$ is nonempty, so the infimum is attained by
some $u,v$ with $v\not\equiv0$, whence $L\ge\abs v\ge1$. The upper bound is Dirichlet's
pigeonhole argument: for $p\ge3$ and $n=b+1$ one has $n<p<n^2$, and among the $n+1$ multiples
$at$, $0\le t\le n$, two have representatives in the same one of $n$ intervals of length
$q=\fl{(p-1)/n}+1\le n$; their difference $t'-t\in(0,n]$ and $r'-r$ with $\abs{r'-r}<q$ give
$L\le n$. For $p=2$, the pair $([a]_2,1)$ gives $L\le1$.

(b) A nonzero pair $(\tau',\sigma')$ of integers with $\sigma'\equiv a\tau'$ has
$\max(\abs{\tau'},\abs{\sigma'})\ge L$, by definition of $L$ if $\tau'\not\equiv0$ and because it
is a nonzero multiple of $p$ otherwise, and $p\ge b+1\ge L$ by (a). Division with remainder $\tau=kv+\varrho$,
$0\le\varrho<\abs v$, gives $\sigma-ku\equiv a\varrho$ and $v(\sigma-ku)=u\varrho$, so
$\abs{\sigma-ku}<\abs u\le L$ if $u\ne0$ and $\sigma-ku=0$ if $u=0$; as also $\varrho<\abs v\le L$,
the pair $(\varrho,\sigma-ku)$ is zero, and $r=k$ works.

(c) Fix $u,v$ attaining $L$ and put $D(x,y)=vy-ux$. On $P(a,e,m)$ all values of $D$ are
congruent to $ve$ and lie in $[-2Lm,2Lm]$, so $D$ takes at most $\fl{4Lm/p}+1$ values there. Two
points of one fibre of $D$ differ by $r(v,u)$ for some $r\in\Z$, by (b); since one of
$\abs u,\abs v$ equals $L$, the corresponding coordinate divided by $L$ separates them, so a
fibre has at most $\fl{m/L}+1$ points.

(d) For $m=b$ and $p\ge5$ one has $b\ge2$, so $b^2\le p$ gives $2b\le p$, and $L\le b+1\le2b$ by
(a). Hence $(\fl{b/L}+1)L\le b+L\le3b$ gives $\fl{b/L}+1\le\fl{3b/L}$, and
$4Lb\le4b^2+4b\le4p+2p=6p$ gives $\fl{4Lb/p}+1\le7$; so (c) gives
$\card{P(a,e,b)}\le7\cdot3b/L=21b/L$.

(e) The map $t\mapsto([t]_p-xm,[at+c]_p-ym)$ is injective and sends the $t$ in question into
$P(a,e,m)$, by reduction modulo $p$.
\end{proof}

\subsection{The lower height estimate}\label{sec:height-lower}

\begin{proposition}\label{prop:lower-height}
Let $d\ge1$, let $p$ be a prime and $g\in\SL_d(\F_p)$. Then
\[
\lb\mht pg-6\le\hm{\Unif}{\bxl1}{\bxl g}.
\]
\end{proposition}

\begin{proof}
Write $B=\mht pg$, $b=\fl{\sqrt p}$, $P=\bxl1$, $Q=\bxl g$ and $\nu=\nu_{P,Q}$. By (M) it suffices to
show $\log B-6\log2\le\max(\mathcal J(\nu),\mathcal J(\nu^\top))$. This is clear if $B\le64$, as
$\mathcal J\ge0$. Let $B>64$ and choose $i,j$ with $B=\rht p{M_{ij}}$ for $M=g^{-1}$ or $M=g$; by
\cref{lem:line-box}(a), $b\ge64$ and $p\ge5$. If $M=g$, replace $\nu$ by $\nu^\top$, which is the
joint law of $\bxl1$ and $U\mapsto\enc\boxv1{gU}$ since $W\mapsto gW$ preserves $\Unif$; so in both
cases we bound $\mathcal J$ of the joint law of $U\mapsto\enc\boxv1U$ and $U\mapsto\enc\boxv1{MU}$.

The bound comes in three steps. First, $\mathcal J(\nu_{X,Y})$ does not increase when
the second map is coarsened or the first refined, by subadditivity of $\negml$ in each row and
\cref{lem:truncation}(a) over the merged rows; so it suffices to bound $\mathcal J(\nu_{X,Y})$ for
the finer input $X(U)=(\enc\boxv1U,U^{(j)})$, $U^{(j)}$ being $U$ with its $j$th coordinate replaced by
$0$, and the coarser output $Y(U)=\fl{[(MU)_i]_p/b}$. Second, call $U$ full if
$\fl{[U_j]_p/b}<\fl{p/b}$. The row of $X$ through a full $U_0$ consists of the $b$ vectors whose
$j$th coordinate $t$ runs through one box, and on it $(MU)_i=M_{ij}t+c_0$; by
\cref{lem:line-box}(e),(d) each value of $Y$ is taken on at most $21b/B$ of them. A row of
nonnegative masses with total $U_x$ and all entries at most $\kappa U_x$ has gap at least
$U_x\log(1/\kappa)$, since $u_r\log(1/\kappa)\le\negml(u_r)+u_r\log U_x$ for $0\le u_r\le\kappa U_x$;
with $\kappa=21/B$ and the mass $\theta=b\fl{p/b}/p$ of the full vectors this gives
$\theta\log(B/21)\le\mathcal J(\nu_{X,Y})$. Third, $\theta\ge1-1/b$ and
$0\le\log(B/21)\le B/21-1\le b$ give $\theta\log(B/21)\ge\log B-\log21-1\ge\log B-6\log2$, because
$21e<64$.
\end{proof}

\subsection{The upper height estimate}\label{sec:height-upper}

For $d,B\in\N$ put $\lambda_d(B)=\bigl((4B+1)^d(4dB+3)\bigr)^d$.

\begin{proposition}\label{prop:upper-height}
\begin{enumerate}[label=(\alph*)]
\item For every $d\in\N$, every prime $p$ and every $g\in\SL_d(\F_p)$,
\[
\hm{\Unif}{\bxl1}{\bxl g}\le\lb\lambda_d\bigl(\mht pg\bigr).
\]
\item For all $d,B\in\N$ with $B\ge1$,
\[
\lb\lambda_d(B)\le d\bigl(d\lb5+\lb(4d+3)\bigr)+d(d+1)\lb B.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $B=\mht pg$, $b=\fl{\sqrt p}$, $P=\bxl1$, $Q=\bxl g$ and $\nu=\nu_{P,Q}$. Let $(\Omega,\mu)$
be a finite probability space, $n\in\N$, and let $P',Q'$ be measurable labels taking values at
most $n$; if every row and every column of $\lambda_n^{P',Q'}$ has at most $M\ge1$ nonzero
entries, then $\hm\mu{P'}{Q'}\le\lb M$, because a row with total $U$ and at most $M$ nonzero
entries has gap $U\sum_r\negml(u_r/U)\le U\log M$ by the bound of the entropy of a law by the
logarithm of the size of its support, the totals of the rows sum to $1$, and
\cref{lem:truncation}(e) applies. So it suffices to count the boxes of outputs met by one box
of inputs. Fix a box $\{U:\boxv1U=z\}$ and a row $a$ of $g^{-1}$, whose entries have rational
height at most $B$, and choose $u_k,v_k$ with $\abs{u_k},\abs{v_k}\le B$ attaining $\rht p{a_k}$.
The integers $J_k(U)$ with $v_k[a_kU_k]_p=u_k[U_k]_p+pJ_k(U)$ lie in $[-2B,2B]$, so $J$ takes at
most $(4B+1)^d$ values. For $U,U_0$ in the box with $J(U)=J(U_0)$ the integers $Z=\sum_k[a_kU_k]_p$
differ by at most $dB(b-1)$, and a set of integers in an interval of length $s$ meets, after
reduction modulo $p$ and division by $b$, at most $2\fl{s/b}+3$ indices, which is at most $4dB+3$
for $s=2dB(b-1)$. Hence each coordinate of $\boxv gU$ takes at most $(4B+1)^d(4dB+3)$ values on
the box, and a row of $\nu$ has at most $\lambda_d(B)$ nonzero entries. Columns are treated in the
same way with the rows of $g$, after the substitution $U=gW$.

(b) For $B\ge1$, $4B+1\le5B$ and $4dB+3\le(4d+3)B$, so
$\lambda_d(B)\le(5^d(4d+3))^dB^{d(d+1)}$; take binary logarithms.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:height}}{the height theorem}}\label{sec:height-proof}

The first assertion of \cref{thm:height}, for $d\ge1$, a prime $p$ and $g\in\SL_d(\F_p)$, is
\cref{prop:lower-height} together with \cref{prop:upper-height}(a) and (b) applied to
$B=\mht pg$; here $B\ge1$ because $B\ge\rht p{g_{00}}\ge1$ by \cref{lem:line-box}(a).

For the second assertion assume \hypH{} and fix $d\ge1$. \Cref{thm:partitions} gives a real
number $K\ge1$ with the properties stated there. Put
\[
A_d=d\bigl(d\lb5+\lb(4d+3)\bigr),\qquad c=K^{-1},\qquad
C=\max\Bigl(\abs{A_d}+1,\ \frac{d(d+1)}{\log2},\ 6\Bigr),
\]
so that $c>0$ and $C\ge6>0$. Let $p$ be a prime and $G=\SL_d(\F_p)$. Apply
\cref{thm:partitions} to $\Omega=\F_p^d$, in which every subset is measurable, with the
probability measure $\Unif$: it gives a Hadamard space $X$ and points $x_q\in X$ for all labels
$q$ on $\F_p^d$. The group $G$ acts on $\F_p^d$ by $g\cdot U=gU$; each $U\mapsto gU$ is a
bijection and therefore measurable and preserves $\Unif$. So \cref{thm:partitions} also gives a
homomorphism $\rho_1\colon G\to\Isom(X)$ with $\rho_1(g)x_q=x_{q(g^{-1}\cdot)}$ for every
measurable label $q$ of finite entropy. On the finite space $\F_p^d$ every label is measurable
and bounded, and a bounded label has finite entropy, since only finitely many of its atoms are
nonempty. As $\bxl1(g^{-1}U)=\enc\boxv1{g^{-1}U}=\bxl g(U)$, we obtain
\[
\rho_1(g)x_{\bxl1}=x_{\bxl g}\qquad(g\in G).
\]

Let $Y=L^2(G;\R)$ of \cref{def:realizable}(a), a Hadamard space on which $G$ acts through the
permutations $v\mapsto gv$ by surjective isometries $(\rho_2(g)\varphi)(v)=\varphi(g^{-1}v)$, both
by \cref{lem:realizable}(a). Let $\delta\in Y$ be the indicator of the identity.
Then $\rho_2(g)\delta$ is the indicator of $g$, so $g\mapsto\rho_2(g)\delta$ is injective, and
$d(\delta,\rho_2(g)\delta)^2\le1$, every term of the sum being at most $1$. Let $Z$ be
the weighted product of $X$ and $Y$ with both weights $1$, a Hadamard space by
\cref{lem:realizable}(a), let
$\rho(g)=\rho_1(g)\times\rho_2(g)$, a homomorphism $G\to\Isom(Z)$, and $o=(x_{\bxl1},\delta)$.
The orbit map $g\mapsto\rho(g)o$ is injective because its second coordinate is, and
\[
d(o,\rho(g)o)^2=D_1+D_2,\qquad D_1=d(x_{\bxl1},x_{\bxl g})^2,\quad D_2=d(\delta,\rho_2(g)\delta)^2\in[0,1].
\]
Fix $g$, let $h=\hm\Unif{\bxl1}{\bxl g}$, $\ell=\log\mht pg\ge0$ and $\epsilon=\log2$, so that
$0<\epsilon<1$. By \cref{thm:partitions}, $K^{-1}h\le D_1\le h$, and by the first assertion,
$\ell/\epsilon-6\le h\le A_d+d(d+1)\ell/\epsilon$. Since $\ell\le\ell/\epsilon$, we get
$K^{-1}(\ell-6)\le K^{-1}h\le D_1$, and $K^{-1}\cdot6\le6\le C$, so
$c\,\ell-C\le D_1\le D_1+D_2$. On the other side
$D_1+D_2\le h+1\le\abs{A_d}+1+\bigl(d(d+1)/\epsilon\bigr)\ell\le C+C\ell=C(1+\ell)$. This
proves the second assertion, with constants $c,C$ that depend only on $d$.

\subsection{The inner product obstruction}\label{sec:inner}

This subsection, \cref{sec:inner-high} and \cref{sec:inner-proof} prove \cref{thm:no-coarse}. The
box labels of \cref{sec:defs-heights} give, for
each prime $p$, a family of finite-range labels on $[0,1]$ indexed by $\SL_3(\F_p)$ whose
distances are $\hm{\Unif}{\bxl1}{\bxl{g^{-1}h}}$; neighbours along the elementary matrices
$e_{ij}(1)$ of \cref{sec:defs-heights} are at bounded distance by \cref{prop:upper-height}, while
\cref{prop:lower-height} bounds these distances below by $\lb\mht p{g^{-1}h}-6$, and the count (H4)
below shows that at least half of the elements $k$ of $\SL_3(\F_p)$ satisfy $\mht pk\ge T$ when
$6(2T+1)^2\le p$. A coarse embedding into an inner product space would
therefore violate a Poincar\'e inequality for $\SL_3(\F_p)$ with a constant independent of $p$
((P) below), and \cref{lem:high-pairs} draws the quantitative consequence for pairs of large
height. Before \cref{thm:no-coarse} we record that binary matrices with the rank distance occur among
finite-range labels.

\begin{corollary}\label{cor:binary-rank}
Let $n\in\N$, let $\mu$ be the uniform probability measure on $\Omega=\F_2^n\times\F_2^n$, let
$e\colon\F_2^n\to\N$ be injective, and for an $n\times n$ matrix $A$ over $\F_2$ let $P_A$ be the
label $P_A(x,y)=e(y+Ax)$. For all such $A,B$,
$\entm\mu{P_A}=n$, $\jentm\mu{P_A}{P_B}=n+\rank(A-B)$,
$\jentm\mu{P_A}{P_B}-\entm\mu{P_B}=\jentm\mu{P_A}{P_B}-\entm\mu{P_A}=\rank(A-B)$
and $\hm\mu{P_A}{P_B}=\rank(A-B)$. Consequently, for every $n\in\N$ there are labels $P'_A$ on the
unit interval $[0,1]$ with its Borel $\sigma$-algebra, indexed by the $n\times n$ matrices $A$ over
$\F_2$, each measurable with finite range, such that $\hm\lambda{P'_A}{P'_B}=\rank(A-B)$ for all
$A,B$, where $\lambda$ is Lebesgue measure.
\end{corollary}

\begin{proof}
If $g\colon\Omega\to\Lambda$ takes $m$ values and each nonempty fibre has $\card\Omega/m$ elements,
then $g$ has the uniform law on its $m$ values, and for $g$ composed with an injective map into
$\N$ the entropy is $\lb m$. For $c\in\F_2^n$ the fibre $\{(x,y):y+Ax=c\}$ is in bijection with
$\F_2^n$ by $(x,y)\mapsto x$, so it has $2^n$ elements, $P_A$ takes $2^n$ values and
$\entm\mu{P_A}=n$, $e$ being injective. The fibre of $(P_A,P_B)$ through $(x_0,y_0)$ consists of the
$(x,y)$ with $y+Ax=y_0+Ax_0$ and $y+Bx=y_0+Bx_0$; it is in bijection with
$\{z:(A-B)z=0\}$ by $(x,y)\mapsto x-x_0$, $y$ being determined by $x$. Rank and nullity give
$\card{\{z:(A-B)z=0\}}\cdot2^{\rank(A-B)}=2^n$, so every nonempty fibre has
$2^{n-\rank(A-B)}$ elements, there are $2^{n+\rank(A-B)}$ of them, and
$\jentm\mu{P_A}{P_B}=n+\rank(A-B)$. The two differences follow, and
$\hm\mu{P_A}{P_B}=n+\rank(A-B)-\min(n,n)$. For the last assertion take for $e$ an enumeration of
$\F_2^n$ and put $P'_A=P_A\circ\theta$ with a measurable $\theta\colon[0,1]\to\Omega$ that pushes
$\lambda$ to $\mu$; these labels are measurable with finite range, as $\Omega$ is finite, and
$\hm\lambda{P'_A}{P'_B}=\hm\mu{P_A}{P_B}$, by (R2) and (R1) of
\cref{sec:inner-proof}.
\end{proof}

Dougherty, Freiling and Zeger write the ranks of subspaces and of their spans in the notation of
entropy and conditional entropy \cite[Section~1.3, p.~5]{DFZ14}.

\begin{corollary}\label{thm:no-coarse}
Let $\lambda$ be Lebesgue measure on the unit interval $[0,1]$ with its Borel $\sigma$-algebra.
There are no real inner product space $E$, map $f$ from the set of labels on $[0,1]$ to $E$ and
nondecreasing functions $\rho_-,\rho_+\colon\R\to\R$ with $\rho_-(t)\to\infty$ as $t\to\infty$
such that
\[
\rho_-\bigl(\hm\lambda PQ\bigr)\le\nrm{f(P)-f(Q)}\le\rho_+\bigl(\hm\lambda PQ\bigr)
\]
for all measurable labels $P,Q$ on $[0,1]$ with finite range.
\end{corollary}

\subsection{Pairs of large height}\label{sec:inner-high}

The proof of \cref{thm:no-coarse} rests on a uniform Poincar\'e inequality for $\SL_3(\F_p)$ and the
elementary generators. For every prime $p$, with $G=\SL_3(\F_p)$ and $N=\card G$, every real inner
product space $E$ and every map $F\colon G\to E$,
\begin{equation*}\tag{P}
\sum_{g\in G}\sum_{h\in G}\nrm{F(g)-F(h)}^2\le10^8N\sum_{i\in\Fin3}\sum_{j\in\Fin3}\sum_{g\in G}
\nrm{F(g\,e_{ij}(1))-F(g)}^2 .
\end{equation*}
The route of the proof is this: after reduction to coordinates in an orthonormal basis of the span
of the values of $F$, Fourier analysis on the column subgroups $\F_p^2$, together with the shears
that conjugation by $e_{ij}(1)$ and $e_{ji}(1)$ induces on them, bounds the displacement of every
$e_{ij}(t)$ by the elementary displacements, and every element of $G$ is a product of at most ten
matrices $e_{ij}(t)$. Kazhdan constants of $\SL_n(\F_p)$ with respect to the elementary matrices
that are bounded below uniformly in $p$ are given by Kassabov \cite[Theorem~A'', p.~2]{Kas03}, and
certified numerical lower bounds for the spectral gaps of $\SL_3(\Z)$ and $\SL_3(\F_p)$ with the
twelve elementary generators by Kaluba and Nowak \cite[Table~2, p.~11]{KN17}.

\begin{lemma}\label{lem:high-pairs}
Let $p$ be a prime, $G=\SL_3(\F_p)$, $E$ a real inner product space and $F\colon G\to E$. Let
$T\in\N$ with $6(2T+1)^2\le p$, and let $E_0,r$ be real numbers with $r\ge0$. Assume that
$\nrm{F(g\,e_{ij}(1))-F(g)}\le E_0$ for all $g\in G$ and $i,j\in\Fin3$, and that
$r\le\nrm{F(g)-F(h)}$ for all $g,h\in G$ with $T\le\mht p{g^{-1}h}$. Then
\[
r^2\le1800000000\,E_0^2 .
\]
\end{lemma}

\begin{proof}
Let $N=\card G$. Four counts are used.
(H1) For $T\in\N$, at most $(2T+1)^2$ elements $a\in\F_p$ have $\rht pa<T$, since each is
$uv^{-1}$ with $\abs u,\abs v\le T$ by \cref{lem:line-box}(a).
(H2) For $i\ne j$, $k$ in $\Fin3$, $c\in\F_p$ and a property $\psi$ of elements of $G$ invariant
under left multiplication by every $e_{ij}(t)$,
$p\,\card{\{g:g_{ik}=c,\ \psi(g)\}}\le N+p\,\card{\{g:g_{jk}=0,\ g_{ik}=c,\ \psi(g)\}}$: as
$(e_{ij}(t)g)_{ik}=g_{ik}+tg_{jk}$ and left multiplication is a bijection, the left side counts the
pairs $(t,g)$ with $g_{ik}+tg_{jk}=c$ and $\psi(g)$, and for fixed $g$ there is at most one such
$t$ unless $g_{jk}=0$.
(H3) For every $c\in\F_p$, $p\,\card{\{g:g_{00}=c\}}\le3N$, by (H2) with $(i,j,k)=(0,1,0)$, then
$(0,2,0)$ with $\psi(g)\Leftrightarrow g_{10}=0$, then $(1,0,0)$ with $c=0$ and
$\psi(g)\Leftrightarrow g_{20}=0$, because the first column of $g$ is not zero.
(H4) For $T\in\N$, $p\,\card{\{g:\mht pg<T\}}\le3(2T+1)^2N$, since $\mht pg<T$ forces
$\rht p{g_{00}}<T$, and by (H1) and (H3).

Let $n_0=\card{\{k\in G:\mht pk\ge T\}}$. By (H4) and $6(2T+1)^2\le p$, $N\le2n_0$. For fixed $g$,
exactly $n_0$ elements $h$ satisfy $T\le\mht p{g^{-1}h}$, and for them
$\nrm{F(g)-F(h)}^2\ge r^2$. By (P) and the assumption on the edges,
$Nn_0r^2\le10^8N\cdot9NE_0^2$, hence $Nr^2\le2n_0r^2\le1800000000\,NE_0^2$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:no-coarse}}{the obstruction theorem}}\label{sec:inner-proof}

Two further facts are used.

(R1) Let $\mu$ be a measure on a measurable space $\Omega$, $\theta\colon\Omega\to\Omega'$
measurable and $P,Q$ measurable labels on $\Omega'$. Then
$\hm{\theta_*\mu}PQ=\hm\mu{P\circ\theta}{Q\circ\theta}$, since
$(\theta_*\mu)(S)=\mu(\theta^{-1}(S))$ for the measurable sets $S=P^{-1}(k)$, $S=Q^{-1}(l)$ and
$S=\{P=k,\ Q=l\}$, so that all atoms entering \cref{def:label-entropy} agree.

(R2) For every nonempty finite set $\alpha$ in which every subset is measurable there is a
measurable $\theta\colon[0,1]\to\alpha$ that pushes $\lambda$ to the uniform probability
measure: with a bijection $\epsilon\colon\alpha\to\Fin{N_\alpha}$, $N_\alpha=\card\alpha$, put
$\theta(y)=\epsilon^{-1}(\min(\fl{N_\alpha y},N_\alpha-1))$; every fibre is an interval of length
$1/N_\alpha$.

\begin{proof}[Proof of \cref{thm:no-coarse}]
Suppose that $E$, $f$, $\rho_-$, $\rho_+$ are as excluded by \cref{thm:no-coarse}. Put
$A=3(3\lb5+\lb15)$, the constant of \cref{prop:upper-height}(b) for $d=3$, and
$\Lambda=1800000000\,\rho_+(A)^2+1$. As $\rho_-(t)\to\infty$, there is $s_0$ with
$\rho_-(t)\ge\Lambda$ for $t\ge s_0$; choose $n\in\N$ with $n\ge s_0+6$, and a prime $p$ with
$p\ge6(2\cdot2^n+1)^2$. Let $G=\SL_3(\F_p)$, let $\theta\colon[0,1]\to\F_p^3$ be as in (R2), and
for $g\in G$ let $P_g=\bxl g\circ\theta$, a measurable label on $[0,1]$ with finite range. Put
$F(g)=f(P_g)$.

For $g,h\in G$, the bijection $W\mapsto gW$ of $\F_p^3$ preserves $\Unif$, and
$\bxl k(gW)=\enc\boxv k{gW}=\enc\boxv{g^{-1}k}W=\bxl{g^{-1}k}(W)$ for every $k$, as
$k^{-1}g=(g^{-1}k)^{-1}$; with (R1) for this bijection and then for $\theta$,
\[
\hm\lambda{P_g}{P_h}=\hm\Unif{\bxl g}{\bxl h}=\hm\Unif{\bxl1}{\bxl{g^{-1}h}}.
\]

The entries of $e_{ij}(1)$ and of $e_{ij}(1)^{-1}=e_{ij}(-1)$ lie in $\{0,1,-1\}$, and each of
these has rational height at most $1$, by the pairs $(0,1)$, $(1,1)$, $(-1,1)$. Hence
$\mht p{e_{ij}(1)}\le1$, $\lb\mht p{e_{ij}(1)}\le0$, and \cref{prop:upper-height} gives
$\hm\Unif{\bxl1}{\bxl{e_{ij}(1)}}\le A$. For $g\in G$ the displayed identity gives
$\hm\lambda{P_g}{P_{ge_{ij}(1)}}\le A$, so the upper control and monotonicity of $\rho_+$ give
$\nrm{F(g\,e_{ij}(1))-F(g)}\le\rho_+(A)$.

If $2^n\le\mht p{g^{-1}h}$, then by \cref{prop:lower-height}
$n-6=\lb2^n-6\le\hm\Unif{\bxl1}{\bxl{g^{-1}h}}=\hm\lambda{P_g}{P_h}$, and the lower control and
monotonicity of $\rho_-$ give $r:=\rho_-(n-6)\le\nrm{F(g)-F(h)}$. Since $n-6\ge s_0$, we have
$r\ge\Lambda\ge1$, in particular $r\ge0$.

\Cref{lem:high-pairs} with $T=2^n$, $E_0=\rho_+(A)$ and this $r$ gives
$r^2\le1800000000\,\rho_+(A)^2=\Lambda-1$. As $r\ge1$, $r\le r^2\le\Lambda-1<\Lambda\le r$, a
contradiction.
\end{proof}

\subsection{Consequences}\label{sec:inner-consequences}

Tomar gives a metric space isometric to a subset of a Hadamard space that admits no coarse
embedding on average into Hilbert space or into $L_p$, $1\le p<\infty$
\cite[Theorem~5.3(a),(c), pp.~22--24]{Tomar26}.

\begin{corollary}\label{cor:mean-orbit}
\begin{enumerate}[label=(\alph*)]
\item Assume \hypH. There are real numbers $c,C>0$ such that for every prime $p$, with
$N=\card{\SL_3(\F_p)}$, there are a Hadamard space $X$, a homomorphism
$\rho\colon\SL_3(\F_p)\to\Isom(X)$ and a point $o\in X$ such that $g\mapsto\rho(g)o$ is injective,
$c\log\mht pg-C\le d(o,\rho(g)o)^2\le C(1+\log\mht pg)$ for every $g$,
$d(o,\rho(e_{ij}(1))o)^2\le C$ for all $i,j\in\Fin3$, and
\[
\frac{c\log T-C}2\le\frac1{N^2}\sum_{g,h}d(\rho(g)o,\rho(h)o)^2
\]
for every $T\in\N$ with $T\ge1$ and $2(2T-1)(T-1)p^2<p^3$.
\item Let $p$ be a prime, $G=\SL_3(\F_p)$, $N=\card G$, $E$ a real inner product space,
$F\colon G\to E$ and $E_0\in\R$ with $\nrm{F(g\,e_{ij}(1))-F(g)}\le E_0$ for all $g\in G$ and
$i,j\in\Fin3$. Then $N^{-2}\sum_{g,h}\nrm{F(g)-F(h)}^2\le600000000\,E_0^2$.
\item Let $p$ be a prime and $N=\card{\SL_3(\F_p)}$. For every $c\in\F_p$,
$(p^3-1)\,\card{\{g\in\SL_3(\F_p):g_{00}=c\}}=(p^2-1)N$ if $c=0$ and $=p^2N$ if $c\ne0$; and for
every $T\in\N$ with $T\ge1$, at most $(2T-1)(T-1)$ elements $a\in\F_p$ have $\rht pa<T$.
\end{enumerate}
\end{corollary}

\begin{proof}
(c) The first column of $g\in\SL_3(\F_p)$ is a nonzero vector, every nonzero vector $u$ is the first
column of some element $r$, and the elements with first column $u$ are those of $rS$, where $S$ is
the set of elements with first column $(1,0,0)$. So each of the $p^3-1$ nonzero vectors is the first
column of exactly $N/(p^3-1)$ elements, and $p^2-1$ nonzero vectors have first entry $0$, $p^2$
have first entry $c\ne0$. If $\rht pa<T$, then $a=uv^{-1}$ with integers $\abs u\le T-1$ and
$1\le v\le T-1$, after a change of sign of $u$ and $v$; there are $(2T-1)(T-1)$ such pairs.

(a) Take $c,C$ and, for $p$, the space $X$, the homomorphism $\rho$ and the point $o$ from
\cref{thm:height} for $d=3$. As in \cref{sec:inner-proof}, $\mht p{e_{ij}(1)}\le1$, so
$\log\mht p{e_{ij}(1)}\le0$ and the upper bound gives $d(o,\rho(e_{ij}(1))o)^2\le C$. If
$\mht pk<T$, then $\rht p{k_{00}}<T$, so by (c) at most $(2T-1)(T-1)p^2N/(p^3-1)$ elements $k$
have $\mht pk<T$, which is at most $N/2$ as $2(2T-1)(T-1)p^2\le p^3-1$. Hence $N\le2n_0$ for the
number $n_0$ of $k\in G$ with $\mht pk\ge T$, and for these $k$ the lower bound and $T\ge1$ give
$d(o,\rho(k)o)^2\ge c\log T-C$. Since $d(\rho(g)o,\rho(h)o)=d(o,\rho(g^{-1}h)o)$ and
$h\mapsto g^{-1}h$ is a bijection, the double sum equals $N\sum_kd(o,\rho(k)o)^2$. If
$c\log T-C>0$ this is at least $Nn_0(c\log T-C)\ge\frac{N^2}2(c\log T-C)$; otherwise the claim
holds because the mean on the right is nonnegative.

(b) The terms of the triple sum on the right of (P) with $i=j$ vanish, as $e_{ii}(1)=I$, and each
of the other six sums over $g$ is at most $NE_0^2$ under the assumption, so the double sum is at
most $10^8N\cdot6NE_0^2=600000000\,N^2E_0^2$.
\end{proof}

Bounded height does not bound the word length in the generators $e_{ij}(\pm1)$. Let $p\ne2$ be a
prime and let $D\in\SL_3(\F_p)$ be the diagonal matrix with diagonal $(2,2^{-1},1)$. Its entries
and those of $D^{-1}$ are $0,1,2,2^{-1}$, of rational height at most $2$ by the pairs
$(u,v)=(0,1),(1,1),(2,1),(1,2)$ of \cref{def:height}, so $\mht pD\le2$. Let $(F_n)$ be the Fibonacci
sequence with $F_0=0$ and $F_1=1$. For every $N\in\N$ with $2F_{N+1}+1<p$, $D$ is not a product of
at most $N$ matrices of the form $e_{ij}(1)$ or $e_{ij}(-1)$ with $i,j\in\Fin3$. Indeed, lift
$e_{ij}(\varepsilon)$ to the integral matrix $U_{ij}(\varepsilon)=I+\varepsilon E_{ij}$ for
$i\ne j$, and put $U_{ii}(\varepsilon)=I$; the product of the lifts reduces to the corresponding
product of matrices $e_{ij}(\pm1)$. For a column $v$ of a product of $k$ lifts, every entry has
absolute value at most $F_{k+1}$, the absolute values of two distinct entries sum to at most
$F_{k+2}$ and those of all three to at most $F_{k+3}$: this holds for $k=0$, and multiplying on the
left by $U_{ij}(\pm1)$, $i\ne j$, replaces $v_i$ by $v_i\pm v_j$, keeps the other entries and so passes the three bounds from $k$ to
$k+1$, by $F_{k+1}+F_{k+2}=F_{k+3}$ and $F_{k+1}+F_{k+3}\le F_{k+4}$. If
$D$ were such a product with $k\le N$ factors, the entry $a\in\Z$ at $(1,1)$ of the integral product
would satisfy $a\equiv2^{-1}$, so $2a-1$ would be an odd, hence nonzero, multiple of $p$, and
$p\le\abs{2a-1}\le2F_{k+1}+1\le2F_{N+1}+1$.

\section{Fixed points, induction and measurable reduction}\label{sec:induction}

This section proves \cref{thm:cocycle-reduction} and prepares \cref{thm:cocycle-entropy}. After the
definition of cocycles we collect three tools. The first, \cref{lem:uniform-fixed}, turns the
Hadamard fixed point property of a group with a finite generating set $S$ into a fixed point at
controlled distance: the squared distance from any point $z$ to some fixed point is bounded by a
constant multiple of the mean squared displacement of $z$ under $S$, uniformly over all actions on
all Hadamard spaces. The second, \cref{lem:induction}, induces an isometric action on a space of
square-integrable maps from a cocycle and an action of the target group, and reads a fixed point of
the induced action as a measurable equivariant map. The third, \cref{lem:one-orbit}, uses
ergodicity and metric properness to move an equivariant map into a single orbit, which yields the
transfer to a finite stabiliser. In \cref{sec:cocycles-reduction} the induced action is applied on a
scaled cone (\cref{sec:cone}), and in \cref{sec:cocycles-entropy} on the space given by
\cref{thm:sofic-gaussian}.

\begin{definition}\label{def:cocycle}
Let $\Gamma$ be a group acting on a measurable space $\Omega$ such that $x\mapsto gx$ is
measurable for every $g\in\Gamma$, let $\mu$ be a probability measure on $\Omega$, and let
$\Lambda$ be a countable group in which every subset is measurable.
\begin{enumerate}[label=(\alph*)]
\item The action \emph{preserves} $\mu$ if $\mu(\{x:gx\in A\})=\mu(A)$ for every $g\in\Gamma$ and
every measurable $A\subseteq\Omega$. It is \emph{ergodic} if it preserves $\mu$ and every measurable
$A\subseteq\Omega$ such that for every $g\in\Gamma$ the sets $\{x:gx\in A\}$ and $A$ agree up to a
$\mu$-null set satisfies $\mu(A)=0$ or $\mu(\Omega\setminus A)=0$.
\item A map $\alpha\colon\Gamma\to(\Omega\to\Lambda)$, $g\mapsto\alpha_g$, is a \emph{cocycle} if
every $\alpha_g$ is measurable and for all $g_1,g_2\in\Gamma$
\[
\alpha_{g_1g_2}(x)=\alpha_{g_1}(g_2x)\,\alpha_{g_2}(x)\qquad\text{for $\mu$-almost every }x\in\Omega .
\]
\end{enumerate}
\end{definition}

\subsection{Pointed square sums and a uniform fixed point constant}\label{sec:induction-uniform}

\begin{definition}\label{def:pointed-l2}
\begin{enumerate}[label=(\alph*)]
\item Let $I$ be a set, $(X_i)_{i\in I}$ a family of metric spaces and $o=(o_i)_{i\in I}$ a point
of $\prod_iX_i$. The \emph{pointed square sum} $\PLtwo o$ is the set of $x\in\prod_iX_i$ for
which the family $(d(x_i,o_i)^2)_{i\in I}$ is summable, with
\[
d(x,y)=\Bigl(\sum_{i\in I}d(x_i,y_i)^2\Bigr)^{1/2}\qquad(x,y\in\PLtwo o);
\]
the family $(d(x_i,y_i)^2)_i$ is summable because
$d(x_i,y_i)^2\le2d(x_i,o_i)^2+2d(o_i,y_i)^2$. Its \emph{base point} is $o$ itself.
\item Let $Y$ be a Hadamard space and $c>0$. The \emph{rescaled space} $Y_c$ is the weighted
product of \cref{def:realizable}(a) with one factor $Y$ and weight $c$; we identify its points with
those of $Y$, so that $d_{Y_c}(y,y')^2=c\,d(y,y')^2$, and a surjective isometry $e$ of $Y$ acts on
$Y_c$ by the same map $y\mapsto e(y)$.
\item In the situation of (a) let $G$ be a group and $\rho_i\colon G\to\Isom(X_i)$ isometric
actions such that for every $g\in G$ the family $(d(o_i,\rho_i(g)o_i)^2)_{i\in I}$ is summable.
The \emph{diagonal action} of $G$ on $\PLtwo o$ is $(\rho(g)x)_i=\rho_i(g)x_i$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:uniform-fixed}
\begin{enumerate}[label=(\alph*)]
\item In the situation of \cref{def:pointed-l2}(a), $d$ is a metric on $\PLtwo o$ with
$d(x,y)^2=\sum_id(x_i,y_i)^2$ and $d(x_i,y_i)\le d(x,y)$ for every $i$. If every $X_i$ is
complete, $\PLtwo o$ is complete; if every $X_i$ is a Hadamard space, $\PLtwo o$ is a Hadamard
space, and $(\mathrm{mid}(x_i,y_i))_i$ is a midpoint of $x,y$ satisfying CN.
\item In the situation of \cref{def:pointed-l2}(b), $Y_c$ is a Hadamard space with
$d_{Y_c}(y,y')^2=c\,d(y,y')^2$, and $e\mapsto e$ is a homomorphism $\Isom(Y)\to\Isom(Y_c)$.
\item In the situation of \cref{def:pointed-l2}(a), let $G$ be a group with isometric actions
$\rho_i\colon G\to\Isom(X_i)$, and let $S\subseteq G$ generate $G$. If the family
$(d(o_i,\rho_i(s)o_i)^2)_i$ is summable for every $s\in S$, then it is summable for every $g\in G$.
If it is summable for every $g\in G$, the diagonal action maps $\PLtwo o$ to itself and is an
isometric action $G\to\Isom(\PLtwo o)$.
\item Let $\Gamma$ be a group with the Hadamard fixed point property $\FHad$ and $S\subseteq\Gamma$
a finite set that generates $\Gamma$. There is a real number $A\ge0$ such that for every Hadamard
space $Y$, every isometric action $\rho\colon\Gamma\to\Isom(Y)$ and every $z\in Y$ there is
$p\in Y$ with $\rho(g)p=p$ for every $g\in\Gamma$ and
\[
\card S\,d(z,p)^2\le A^2\sum_{s\in S}d(z,\rho(s)z)^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $x,y\in\PLtwo o$ the series $\sum_id(x_i,y_i)^2$ converges, as noted in
\cref{def:pointed-l2}(a), and a single term is at most the sum. The triangle inequality follows
from $d(x_i,z_i)\le d(x_i,y_i)+d(y_i,z_i)$ and the triangle inequality of the Euclidean norm on
$\R^F$ for every finite $F\subseteq I$, by passing to the supremum over $F$; and $d(x,y)=0$ forces
$x_i=y_i$ for every $i$. Let every $X_i$ be complete and $(u_n)$ a Cauchy sequence. By
$d((u_m)_i,(u_n)_i)\le d(u_m,u_n)$ every coordinate converges to some $a_i\in X_i$. Given
$\varepsilon>0$ choose $N$ with $d(u_m,u_n)\le\varepsilon$ for $m,n\ge N$; letting $n\to\infty$ in
the finite sums gives $\sum_{i\in F}d((u_m)_i,a_i)^2\le\varepsilon^2$ for $m\ge N$ and finite $F$.
With $d(a_i,o_i)^2\le2d(a_i,(u_N)_i)^2+2d((u_N)_i,o_i)^2$ this shows $a\in\PLtwo o$ and
$d(u_m,a)\le\varepsilon$ for $m\ge N$. Let every $X_i$ be a Hadamard space and
$m_i=\mathrm{mid}(x_i,y_i)$. CN at $o_i$ gives $d(m_i,o_i)^2\le d(x_i,o_i)^2/2+d(y_i,o_i)^2/2$, so
$m\in\PLtwo o$; summing $d(x_i,m_i)^2=d(m_i,y_i)^2=d(x_i,y_i)^2/4$ and CN at $z_i$ over $i$ shows
that $m$ is a midpoint of $x,y$ satisfying CN.

(b) By \cref{lem:realizable}(a) the weighted product $Y_c$ is a Hadamard space, and
$d_{Y_c}(y,y')^2=c\,d(y,y')^2$ by definition; so every surjective isometry of $Y$ is one of $Y_c$,
and $e\mapsto e$ respects products and the identity.

(c) The set $H$ of $g\in G$ for which $(d(o_i,\rho_i(g)o_i)^2)_i$ is summable is a subgroup, since
$d(o_i,\rho_i(gh)o_i)^2\le2d(o_i,\rho_i(g)o_i)^2+2d(o_i,\rho_i(h)o_i)^2$ and
$d(o_i,\rho_i(g^{-1})o_i)=d(\rho_i(g)o_i,o_i)$; so $S\subseteq H$ implies $H=G$. If $H=G$, the bound
$d(\rho_i(g)x_i,o_i)^2\le2d(x_i,o_i)^2+2d(\rho_i(g)o_i,o_i)^2$ shows $\rho(g)x\in\PLtwo o$; each
$\rho(g)$ preserves $d$, and coordinatewise $\rho(1)=\mathrm{id}$ and $\rho(gh)=\rho(g)\rho(h)$, so
$\rho$ is a homomorphism into the surjective isometries.

(d) A point fixed by every element of $S$ is fixed by every element of $\gen S=\Gamma$, since the
set of elements fixing it is a subgroup. Suppose that the assertion fails. Then it fails for
$A=2^j$ for every $j\in\N$, and we choose for each $j$ a Hadamard space $Y_j$, an isometric action
$\rho_j$ of $\Gamma$ on $Y_j$ and $z_j\in Y_j$ such that, with
\[
\sigma_j=\sum_{s\in S}d(z_j,\rho_j(s)z_j)^2,
\]
every point $p\in Y_j$ fixed by $\rho_j(\Gamma)$ satisfies $4^j\sigma_j<\card S\,d(z_j,p)^2$. Each
$\sigma_j$ is positive: if $\sigma_j=0$, every $s\in S$ fixes $z_j$, so $z_j$ is fixed by $\Gamma$,
and $p=z_j$ gives $0<0$. In particular $S\ne\emptyset$. Put
$c_j=\card S/(4^j\sigma_j)>0$, let $Z_j=(Y_j)_{c_j}$ be the rescaled space with the action
$\rho'_j$ of $\Gamma$ given by (b), and let $o_j=z_j\in Z_j$. For $s\in S$,
\[
d_{Z_j}(o_j,\rho'_j(s)o_j)^2=c_j\,d(z_j,\rho_j(s)z_j)^2\le c_j\sigma_j=\card S\,4^{-j},
\]
which is summable in $j$. By (c) the diagonal action $D$ of $\Gamma$ on $\PLtwo o$, formed from the
family $(Z_j)_{j\in\N}$, is an isometric action; by (a) $\PLtwo o$ is a Hadamard space, and it is
nonempty because it contains $o$. By $\FHad$ there is $p\in\PLtwo o$ with $D(g)p=p$ for every $g$.
For every $j$ the coordinate $p_j$ is fixed by every $\rho'_j(g)$, hence, as a point of $Y_j$, by
every $\rho_j(g)$. Therefore $4^j\sigma_j<\card S\,d(z_j,p_j)^2$, and multiplying by $c_j$ gives
$\card S<\card S\,c_jd(z_j,p_j)^2=\card S\,d_{Z_j}(p_j,o_j)^2$, that is
$d_{Z_j}(p_j,o_j)^2>1$ for every $j$. This contradicts the summability of
$(d_{Z_j}(p_j,o_j)^2)_j$, whose terms tend to $0$.
\end{proof}

\subsection{Square-integrable maps and induced actions}\label{sec:induction-induced}

In this subsection and the next, the conditions of \cref{def:cocycle}(a) and (b) are used with the
same wording for an arbitrary measure $\mu$ on $\Omega$; where a statement needs $\mu$ to be finite
or a probability measure, it says so. A metric space carries its Borel $\sigma$-algebra.

\begin{definition}\label{def:l2-maps}
Let $\Omega$ be a measurable space with a measure $\mu$, $Y$ a separable metric space and $o\in Y$.
\begin{enumerate}[label=(\alph*)]
\item A \emph{square-integrable map based at $o$} is a measurable map $f\colon\Omega\to Y$ for
which $x\mapsto d(f(x),o)^2$ is $\mu$-integrable. For two such maps put
\[
d(f,f')=\Bigl(\int_\Omega d(f(x),f'(x))^2\,d\mu(x)\Bigr)^{1/2}.
\]
The space $\Ltwo\mu Yo$ is the quotient of the set of square-integrable maps based at $o$ by the
relation $d(f,f')=0$, with the induced distance; $[f]$ denotes the class of $f$, and for finite
$\mu$ and $y\in Y$, $c_y$ is the constant map with value $y$.
\item Let moreover $\Gamma$ be a group acting on $\Omega$ such that $x\mapsto gx$ is measurable and
the action preserves $\mu$, let $\Lambda$ be a countable group in which every subset is
measurable, $\rho\colon\Lambda\to\Isom(Y)$ an isometric action and $\alpha\colon\Gamma\to(\Omega\to\Lambda)$
a map such that every $\alpha_g$ is measurable and $x\mapsto d(o,\rho(\alpha_g(x))o)^2$ is
$\mu$-integrable for every $g\in\Gamma$. For $g\in\Gamma$ and a square-integrable map $f$ based at
$o$ put
\[
(T_gf)(x)=\rho\bigl(\alpha_g(g^{-1}x)\bigr)f(g^{-1}x)\qquad(x\in\Omega).
\]
If $\alpha$ is a cocycle, the \emph{induced action} of $\Gamma$ on $\Ltwo\mu Yo$ is
$g\cdot[f]=[T_gf]$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:induction}
\begin{enumerate}[label=(\alph*)]
\item Let $\Gamma$ be a group acting on a measurable space $\Omega$ such that $x\mapsto gx$ is
measurable for every $g$, let $\mu$ be a finite measure preserved by the action, let $\Lambda$ be
a group in which every subset is measurable and let $\alpha\colon\Gamma\to(\Omega\to\Lambda)$ be a
map such that every $\alpha_g$ is measurable and, for all $g_1,g_2\in\Gamma$,
$\alpha_{g_1g_2}(x)=\alpha_{g_1}(g_2x)\alpha_{g_2}(x)$ for $\mu$-almost every $x$. Let $\ell\colon\Lambda\to\R$ satisfy $\ell(u)\ge0$, $\ell(u^{-1})=\ell(u)$ and
$\ell(uv)\le2\ell(u)+2\ell(v)$ for all $u,v\in\Lambda$, and let $S\subseteq\Gamma$ generate
$\Gamma$. If $x\mapsto\ell(\alpha_s(x))$ is $\mu$-integrable for every $s\in S$, then
$x\mapsto\ell(\alpha_g(x))$ is $\mu$-integrable for every $g\in\Gamma$.
\item In the situation of \cref{def:l2-maps}(a), $d$ is a pseudometric on the set of
square-integrable maps based at $o$, and $d(f,f')=0$ holds if and only if $f(x)=f'(x)$ for
$\mu$-almost every $x$. If $\mu$ is finite and $Y$ is complete, this pseudometric is complete. If
$\mu$ is finite and $Y$ is a Hadamard space, $\Ltwo\mu Yo$ is a Hadamard space.
\item In the situation of \cref{def:l2-maps}(b), every $T_gf$ is a square-integrable map based at
$o$ and $d(T_gf,T_gf')=d(f,f')$. If $\alpha$ is a cocycle, the induced action is a well defined
isometric action $\Gamma\to\Isom(\Ltwo\mu Yo)$. If $\mu$ is finite, then for every $g\in\Gamma$
\[
d(c_o,T_gc_o)^2=\int_\Omega d\bigl(o,\rho(\alpha_g(x))o\bigr)^2\,d\mu(x).
\]
\item In the situation of \cref{def:l2-maps}(b) with $\alpha$ a cocycle, let $f$ be a
square-integrable map based at $o$ with $g\cdot[f]=[f]$ for every $g\in\Gamma$. Then for every
$g\in\Gamma$ and $\mu$-almost every $x\in\Omega$, $f(gx)=\rho(\alpha_g(x))f(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first record two consequences of the cocycle law, valid for every measure $\mu$. The law at
$(1,1)$ reads $\alpha_1(x)=\alpha_1(x)\alpha_1(x)$, so $\alpha_1(x)=1$ for $\mu$-almost every
$x$. For $g\in\Gamma$ the law at $(g^{-1},g)$ gives $\alpha_1(x)=\alpha_{g^{-1}}(gx)\alpha_g(x)$,
hence
\[
\alpha_{g^{-1}}(gx)=\alpha_g(x)^{-1}\qquad\text{for $\mu$-almost every }x.
\tag{$\ast$}
\]
If the action preserves $\mu$, then for every $g$ the map $x\mapsto gx$ sends $\mu$ to $\mu$, so a
property that holds for $\mu$-almost every $x$ also holds at $gx$ for $\mu$-almost every $x$, and
$\int\varphi(gx)\,d\mu(x)=\int\varphi\,d\mu$ for every integrable $\varphi$.

(a) Every map $x\mapsto\ell(\alpha_g(x))$ is measurable, because every subset of $\Lambda$ is
measurable. The set of $g$ for which it is integrable contains $S$, and we show that it is a
subgroup; then it contains $\gen S=\Gamma$. It contains $1$, since $\ell(\alpha_1(x))=\ell(1)$
almost everywhere and constants are integrable for finite $\mu$. If $g$ and $h$ belong to it, then
$x\mapsto\ell(\alpha_g(hx))$ is integrable by invariance of $\mu$, and the cocycle law gives
$\ell(\alpha_{gh}(x))=\ell(\alpha_g(hx)\alpha_h(x))\le2\ell(\alpha_g(hx))+2\ell(\alpha_h(x))$ almost
everywhere, so $gh$ belongs to it. If $g$ belongs to it, ($\ast$) applied at the
point $g^{-1}x$ gives $\ell(\alpha_{g^{-1}}(x))=\ell(\alpha_g(g^{-1}x)^{-1})=\ell(\alpha_g(g^{-1}x))$
almost everywhere, and the right side is integrable by invariance of $\mu$.

(b) For square-integrable $f,f'$ the function $d(f(x),f'(x))^2$ is measurable and bounded by
$2d(f(x),o)^2+2d(o,f'(x))^2$, hence integrable. The triangle inequality follows from the pointwise
one and the Minkowski inequality in $L^2(\mu)$, and $d(f,f')=0$ holds exactly when
$d(f(x),f'(x))=0$ almost everywhere. Let $\mu$ be finite and $Y$ complete. By extracting a rapidly
Cauchy subsequence it suffices to treat sequences satisfying the following bound:
$d(u_n,u_m)<8^{-N}$ for all $n,m\ge N$. Then the Markov inequality gives
$\mu(\{x:d(u_n(x),u_{n+1}(x))^2\ge4^{-n}\})\le16^{-n}$, and by the Borel--Cantelli lemma
$(u_n(x))_n$ is a Cauchy sequence for $\mu$-almost every $x$. The set where the sequence is Cauchy
is measurable by the countable Cauchy criterion. Define $G$ there by the pointwise limit and
elsewhere by $o$. This defines a measurable representative. The Fatou lemma gives
$\int d(u_n(x),G(x))^2\,d\mu\le64^{-n}$, so $G$ is square-integrable based at $o$ and $u_n\to G$.
Let $\mu$ be finite and $Y$ a Hadamard space. For square-integrable $f,f'$ the map
$m(x)=\mathrm{mid}(f(x),f'(x))$ is measurable, since $\mathrm{mid}$ is continuous, and the midpoint
argument of \cref{lem:uniform-fixed}(a), with integrals in place of sums, shows that $m$ is
square-integrable, that $d(f,m)=d(m,f')=d(f,f')/2$, and that CN holds for $z,f,f',m$ for every
square-integrable $z$. These relations pass to the quotient $\Ltwo\mu Yo$, which is complete as the
metric quotient of a complete pseudometric space; so $\Ltwo\mu Yo$ is a Hadamard space.

(c) The map $(y,u)\mapsto\rho(u)y$ on $Y\times\Lambda$ is measurable, because $\Lambda$ is countable
with all subsets measurable and every $\rho(u)$ is continuous; hence $T_gf$ is measurable. Since
$d(\rho(u)y,o)\le d(\rho(u)y,\rho(u)o)+d(\rho(u)o,o)=d(y,o)+d(o,\rho(u)o)$,
\[
d((T_gf)(x),o)^2\le2d(f(g^{-1}x),o)^2+2d\bigl(o,\rho(\alpha_g(g^{-1}x))o\bigr)^2,
\]
and both terms are integrable by invariance of $\mu$ under $x\mapsto g^{-1}x$. As every $\rho(u)$ is
an isometry, $d((T_gf)(x),(T_gf')(x))=d(f(g^{-1}x),f'(g^{-1}x))$, and the change of variables
$x\mapsto g^{-1}x$ gives $d(T_gf,T_gf')=d(f,f')$. Hence $[f]\mapsto[T_gf]$ is a well defined
isometry of $\Ltwo\mu Yo$. Let $\alpha$ be a cocycle. Since $\alpha_1=1$ almost everywhere,
$T_1f=f$ almost everywhere. For $g,h\in\Gamma$, the cocycle law at the pair $(g,h)$ and the point
$(gh)^{-1}x$, which holds for almost every $x$ by invariance of $\mu$, reads
$\alpha_{gh}((gh)^{-1}x)=\alpha_g(g^{-1}x)\,\alpha_h(h^{-1}g^{-1}x)$, and therefore
\[
(T_{gh}f)(x)=\rho\bigl(\alpha_g(g^{-1}x)\bigr)\rho\bigl(\alpha_h(h^{-1}g^{-1}x)\bigr)f(h^{-1}g^{-1}x)
=(T_g(T_hf))(x)
\]
for almost every $x$. Thus $1\cdot[f]=[f]$ and $(gh)\cdot[f]=g\cdot(h\cdot[f])$; in particular
$g^{-1}$ acts by the inverse of $g$, every $g$ acts by a surjective isometry, and the induced action
is a homomorphism $\Gamma\to\Isom(\Ltwo\mu Yo)$. Finally, for finite $\mu$,
$(T_gc_o)(x)=\rho(\alpha_g(g^{-1}x))o$, so
$d(c_o,T_gc_o)^2=\int d(o,\rho(\alpha_g(g^{-1}x))o)^2\,d\mu(x)$, and the change of variables
$x\mapsto gx$ gives the displayed formula.

(d) From $g^{-1}\cdot[f]=[f]$ and (b), $(T_{g^{-1}}f)(x)=f(x)$ for almost every $x$, that is,
$\rho(\alpha_{g^{-1}}(gx))f(gx)=f(x)$. By ($\ast$), $\rho(\alpha_{g^{-1}}(gx))$ is
the inverse of $\rho(\alpha_g(x))$ for almost every $x$, and applying $\rho(\alpha_g(x))$ gives
$f(gx)=\rho(\alpha_g(x))f(x)$ for almost every $x$.
\end{proof}

\subsection{Reduction to one orbit}\label{sec:induction-orbit}

For an isometric action $\rho$ of a group $\Lambda$ on a metric space $Y$ and $y\in Y$ we write
$\Stab(y)=\{u\in\Lambda:\rho(u)y=y\}$, a subgroup of $\Lambda$.

\begin{lemma}\label{lem:one-orbit}
\begin{enumerate}[label=(\alph*)]
\item Let $\rho$ be a metrically proper isometric action of a group $\Lambda$ on a metric space $Y$.
For every $y\in Y$ the stabiliser $\Stab(y)$ is finite and the orbit $\{\rho(u)y:u\in\Lambda\}$ is
closed in $Y$.
\item Let $\Gamma$ act on a measurable space $\Omega$ and let $\mu$ be a measure on $\Omega$ for
which the action is ergodic. Let $X$ be a nonempty measurable space with a countable family of
measurable sets that separates its points, and let $\varphi\colon\Omega\to X$ be measurable with
$\varphi(gx)=\varphi(x)$ for every $g\in\Gamma$ and $\mu$-almost every $x$. Then there is $c\in X$
with $\varphi(x)=c$ for $\mu$-almost every $x$.
\item Let $\Gamma$ act on a measurable space $\Omega$ such that $x\mapsto gx$ is measurable for
every $g$, and let $\mu$ be a measure on $\Omega$ for which the action is ergodic. Let $\Lambda$ be
a countable group with a $\sigma$-algebra, $Y$ a nonempty separable metric space,
$\rho\colon\Lambda\to\Isom(Y)$ a metrically proper isometric action and
$\alpha\colon\Gamma\to(\Omega\to\Lambda)$ a map. Let $f\colon\Omega\to Y$ be measurable with
$f(gx)=\rho(\alpha_g(x))f(x)$ for every $g\in\Gamma$ and $\mu$-almost every $x$. Then there is a
measurable set $E\subseteq\Omega$ containing $\mu$-almost every point such that for every $x_0\in E$
there is a measurable $h\colon\Omega\to\Lambda$ with $\rho(h(x))f(x_0)=f(x)$ for every $x\in E$
and, for every $g\in\Gamma$ and $\mu$-almost every $x$,
\[
h(gx)^{-1}\alpha_g(x)h(x)\in\Stab(f(x_0)).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Every $u\in\Stab(y)$ satisfies $d(y,\rho(u)y)\le0$, and the set of such $u$ is finite by
properness. Let $z$ lie in the closure of the orbit and choose $u_0$ with
$d(\rho(u_0)y,z)<1/2$. The set $T=\{\rho(u_0v)y:d(y,\rho(v)y)\le1\}$ is finite by properness. We
claim that $z$ lies in the closure of $T$. Given $\varepsilon>0$ choose $u$ with
$d(\rho(u)y,z)<\min(\varepsilon,1/2)$ and put $v=u_0^{-1}u$. Then
$d(y,\rho(v)y)=d(\rho(u_0)y,\rho(u)y)\le d(\rho(u_0)y,z)+d(z,\rho(u)y)<1$, so
$\rho(u)y=\rho(u_0v)y\in T$, and it lies within $\varepsilon$ of $z$. A finite set is closed, so
$z\in T$, and $z$ lies in the orbit.

(b) For every measurable $U\subseteq X$ the set $\varphi^{-1}(U)$ is measurable and, for every $g$,
agrees with $\{x:gx\in\varphi^{-1}(U)\}$ up to a $\mu$-null set. By ergodicity $\varphi^{-1}(U)$ is
null or conull. Let $(U_k)_{k\in\N}$ be a separating family of measurable sets and choose
$V_k\in\{U_k,X\setminus U_k\}$ with $\varphi^{-1}(V_k)$ conull. The set
$N=\bigcap_k\varphi^{-1}(V_k)$ is conull, and $\varphi(N)\subseteq\bigcap_kV_k$, which has at most
one point because the family separates points. Hence $\varphi$ is constant on $N$ if $N$ is
nonempty, and every $c\in X$ will do if $N$ is empty, since then $\mu=0$.

(c) As a separable metric space, $Y$ has a dense sequence $(y_j)_{j\in\N}$. For $j\in\N$ put
$\varphi_j(x)=\inf_{u\in\Lambda}d(y_j,\rho(u)f(x))$, a countable infimum of measurable functions,
hence measurable. Let $g\in\Gamma$. For almost every $x$,
$\rho(u)f(gx)=\rho(u\alpha_g(x))f(x)$ for every $u$, and since $u\mapsto u\alpha_g(x)$ is a
bijection of $\Lambda$, $\varphi_j(gx)=\varphi_j(x)$. By (b) applied to $X=\R$ there are $c_j$ with
$\varphi_j=c_j$ almost everywhere. Put $E=\bigcap_j\{x:\varphi_j(x)=c_j\}$; it is measurable and,
as a countable intersection of conull sets, conull.

For $x,x'\in E$ the point $f(x)$ lies in the orbit of $f(x')$. Indeed, let $\varepsilon>0$ and choose
$j$ with $d(y_j,f(x))<\varepsilon/2$. Then $\varphi_j(x)<\varepsilon/2$ (take $u=1$), and
$\varphi_j(x')=c_j=\varphi_j(x)$, so there is $v$ with $d(y_j,\rho(v)f(x'))<\varepsilon/2$ and
hence $d(f(x),\rho(v)f(x'))<\varepsilon$. So $f(x)$ lies in the closure of the orbit of $f(x')$,
which is closed by (a).

Fix $x_0\in E$ and a surjection $e\colon\N\to\Lambda$. The set
$E'=\{x:\rho(e_m)f(x_0)=f(x)\text{ for some }m\}=\bigcup_mf^{-1}(\{\rho(e_m)f(x_0)\})$ is
measurable, since points of $Y$ are closed, and $E\subseteq E'$ by the previous paragraph. For $x\in\Omega$ let $k(x)$ be the least $k\in\N$ with
$\rho(e_k)f(x_0)=f(x)$ or $x\notin E'$, and put $h(x)=e_{k(x)}$. For every $k$ the set of $x$
satisfying the condition for this $k$ is measurable, so $x\mapsto k(x)$ is measurable and so is
$h$, for every $\sigma$-algebra on $\Lambda$. For $x\in E$ we have $x\in E'$, hence
$\rho(h(x))f(x_0)=f(x)$. Let $g\in\Gamma$. For almost every $x$ we have $x\in E$, $gx\in E$ (the
action preserves $\mu$) and $f(gx)=\rho(\alpha_g(x))f(x)$, and then
\[
\rho\bigl(h(gx)^{-1}\alpha_g(x)h(x)\bigr)f(x_0)=\rho(h(gx))^{-1}\rho(\alpha_g(x))f(x)
=\rho(h(gx))^{-1}f(gx)=f(x_0). \qedhere
\]
\end{proof}

\subsection{The scaled cone}\label{sec:cone}
The proof of \cref{thm:cocycle-reduction} needs a Hadamard space in which every isometry of $Y$
moves a fixed base point by a bounded amount, so that the induced action of \cref{lem:induction}
exists without any moment assumption on the cocycle. For a nonempty Hadamard space $Y$ and $t>0$
the Euclidean cone over $Y$ with angles $\min(\pi,t\,d)$ is such a space (\cref{prop:cone}): the
isometries of $Y$ act on it preserving the radius, and at radius one the squared displacement is
at most $\min(4,t^2d(y,y')^2)$. Berestovskii's theorem \cite[Theorem~II.3.14, p.~188]{BH99}
states that the Euclidean cone over a metric space $Y$ is CAT(0) exactly when $Y$ is CAT(1).

\begin{definition}\label{def:cone}
Let $Y$ be a metric space and $t>0$.
\begin{enumerate}[label=(\alph*)]
\item For $y,y'\in Y$ the \emph{truncated angle} is $\theta_t(y,y')=\min(\pi,t\,d(y,y'))\in[0,\pi]$.
For real $r,r',\psi$ put
\[
\delta(r,r',\psi)=\bigl(r^2+r'^2-2rr'\cos\psi\bigr)^{1/2};
\]
the radicand equals $\frac12(1+\cos\psi)(r-r')^2+\frac12(1-\cos\psi)(r+r')^2\ge0$, and $\delta$ is
the distance of the points $(r\cos\psi_1,r\sin\psi_1)$ and $(r'\cos\psi_2,r'\sin\psi_2)$ of the
plane whenever $\psi_1-\psi_2=\psi$.
\item The \emph{scaled cone} $\Cone Yt$ is the disjoint union of a point $\tip$, the \emph{tip}, and
the set $(0,\infty)\times Y$. The \emph{radius} of $p\in\Cone Yt$ is $\abs p$, with $\abs\tip=0$ and
$\abs{(r,y)}=r$. For $r\in\R$ and $y\in Y$ we write $[r,y]=(r,y)$ if $r>0$ and $[r,y]=\tip$ if
$r\le0$. For $y_0\in Y$ the \emph{direction} with default $y_0$ is
$\mathrm{dir}_{y_0}(\tip)=y_0$, $\mathrm{dir}_{y_0}((r,y))=y$.
\item The \emph{angle} of $p,q\in\Cone Yt$ is $\theta_t(y,y')$ if $p=(r,y)$ and $q=(r',y')$, and $0$
if $p=\tip$ or $q=\tip$; the \emph{cone distance} is $\dC(p,q)=\delta(\abs p,\abs q,\angle(p,q))$,
where $\angle(p,q)$ denotes the angle.
\item A surjective isometry $e$ of $Y$ acts on $\Cone Yt$ by $e_{\mathrm C}(\tip)=\tip$ and
$e_{\mathrm C}((r,y))=(r,e(y))$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:cone}
Let $Y$ be a metric space and $t>0$.
\begin{enumerate}[label=(\alph*)]
\item $\dC$ is a metric on $\Cone Yt$. For $r,r'\ge0$ and $y,y'\in Y$,
\[
\dC([r,y],[r',y'])=\delta\bigl(r,r',\theta_t(y,y')\bigr),\qquad
\dC([r,y],[r',y'])^2\le(r-r')^2+rr'\bigl(t\,d(y,y')\bigr)^2,
\]
and for $p,q\in\Cone Yt$, $\dC(p,\tip)=\abs p$ and $\abs{\abs p-\abs q}\le\dC(p,q)\le\abs p+\abs q$.
\item Let $y_0\in Y$. The map $\mathrm{dir}_{y_0}$ is measurable from every $\sigma$-algebra on $\Cone Yt$ that contains the open
sets to the Borel $\sigma$-algebra of $Y$.
\item If $Y$ is complete, so is $\Cone Yt$. If $Y$ is nonempty and separable, so is $\Cone Yt$. If
$Y$ is a nonempty Hadamard space, $\Cone Yt$ is a Hadamard space.
\item For $e\in\Isom(Y)$, $e_{\mathrm C}$ is a surjective isometry of $\Cone Yt$, and
$e\mapsto e_{\mathrm C}$ is a homomorphism $\Isom(Y)\to\Isom(\Cone Yt)$. Moreover
$\abs{e_{\mathrm C}(p)}=\abs p$, $e_{\mathrm C}([r,y])=[r,e(y)]$, and
$\mathrm{dir}_{y_0}(e_{\mathrm C}(p))=e(\mathrm{dir}_{y_0}(p))$ whenever $\abs p>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use four facts on $\delta$, for $r,r',r_1,r_2,r_3\ge0$. First,
$\abs{r-r'}\le\delta(r,r',\psi)\le r+r'$, since $-1\le\cos\psi\le1$ and $rr'\ge0$; in particular
$\delta(0,r',\psi)=r'$. Second, $\delta(r,r',\psi)^2\le(r-r')^2+rr'\psi^2$, since
$\cos\psi\ge1-\psi^2/2$; and for $0\le\psi\le\pi$ we have
$\delta(r,r',\psi)^2=(r-r')^2+4rr'\sin^2(\psi/2)$ and $\sin(\psi/2)\ge\psi/\pi$, so
$4rr'\psi^2\le\pi^2\delta(r,r',\psi)^2$. Third, $\delta(r,r',\psi)$ is nondecreasing in
$\psi\in[0,\pi]$, as $\cos$ is nonincreasing there. Fourth, for $a,b,c\in[0,\pi]$ with $c\le a+b$,
\[
\delta(r_1,r_3,c)\le\delta(r_1,r_2,a)+\delta(r_2,r_3,b).
\]
Indeed, with $P(r,\psi)=(r\cos\psi,r\sin\psi)\in\R^2$ we have
$\abs{P(r,\psi_1)-P(r',\psi_2)}=\delta(r,r',\psi_1-\psi_2)$. If $a+b\le\pi$, the third fact and the
triangle inequality of the plane at $P(r_1,a+b)$, $P(r_2,b)$, $P(r_3,0)$ give the claim. If
$a+b>\pi$, then $\pi-a<b$, and the same argument with $\pi$ in place of $c$ and $\pi-a$ in place of
$b$ gives $\delta(r_1,r_3,c)\le\delta(r_1,r_3,\pi)\le\delta(r_1,r_2,a)+\delta(r_2,r_3,\pi-a)$, which is
at most the right side by the third fact.

(a) If $r=0$ or $r'=0$, one point is the tip and $\delta(0,r',\psi)=r'$ for $r'\ge0$. If both radii
are positive the identity is the definition. This gives the displayed formula and $\dC(p,\tip)=\abs p$;
the displayed bound follows from the second fact and $0\le\theta_t(y,y')\le t\,d(y,y')$, and the bounds
by $\abs p\pm\abs q$ from the first. The truncated angle satisfies
$\theta_t(y,y'')\le\theta_t(y,y')+\theta_t(y',y'')$, since the right side is at least $\pi$ as soon as
one of its terms is truncated. For the triangle inequality of $\dC$ at $p,q,s$: if $q=\tip$ it is
$\dC(p,s)\le\abs p+\abs s$; otherwise write $q=(r_2,y)$, $p=[r_1,y_1]$, $s=[r_3,y_3]$ with
$r_1,r_3\ge0$ (taking $y_1=y$ if $p=\tip$, and likewise for $s$) and apply the fourth fact to the
three truncated angles. Symmetry and $\dC(p,p)=0$ are clear. If $\dC(p,q)=0$ with $p=(r,y)$ and
$q=(r',y')$, then $r=r'$ by the first fact and $\theta_t(y,y')=0$ by the second, so $y=y'$ as
$t>0$; if exactly one of $p,q$ is the tip, $\dC(p,q)$ is the positive radius of the other.

(b) Let $\varrho>0$ and $p,q$ with $\varrho\le\abs p$, $\varrho\le\abs q$ and $\dC(p,q)<2\varrho$;
we first show $t\,d(\mathrm{dir}_{y_0}(p),\mathrm{dir}_{y_0}(q))\le\pi\,\dC(p,q)/(2\varrho)$. Write $p=[\abs p,\mathrm{dir}_{y_0}(p)]$, $q=[\abs q,\mathrm{dir}_{y_0}(q)]$, let $\theta$ be the
truncated angle of the two directions and $D=\dC(p,q)$. By the second fact and
$\varrho^2\le\abs p\abs q$, $(2\varrho\theta)^2\le4\abs p\abs q\theta^2\le(\pi D)^2$, so
$\theta\le\pi D/(2\varrho)<\pi$; hence $\theta$ is not truncated and equals
$t\,d(\mathrm{dir}_{y_0}(p),\mathrm{dir}_{y_0}(q))$. With $\varrho=r/2$ this shows that
$\mathrm{dir}_{y_0}$ is continuous at every $p$ with $r=\abs p>0$, because $\dC(q,p)<r/2$ forces
$\abs q>r/2$ by (a). The set $\{p:\abs p>0\}$ is open, as the radius is $1$-Lipschitz by (a), and
its complement is $\{\tip\}$, on which the direction is the constant $y_0$; a map that is continuous
on an open set and constant on its complement is measurable for the stated $\sigma$-algebras.

(c) By (a) and $[r,y]=[\max(r,0),y]$, the map $(r,y)\mapsto[r,y]$ is continuous on $\R\times Y$. If
$Y\ne\emptyset$, choose $y_0\in Y$. Every cone point is then $[\abs p,\mathrm{dir}_{y_0}(p)]$, proving
surjectivity and, for separable $Y$, the separability assertion. Let $Y$ be complete and $(u_n)$ a
Cauchy sequence. By (a) the radii converge to some $r\ge0$. If $r=0$, then
$\dC(u_n,\tip)=\abs{u_n}\to0$. If $r>0$, then $\abs{u_n}>r/2$ for large $n$, so $Y\ne\emptyset$; with
$y_0\in Y$ and $v_n=\mathrm{dir}_{y_0}(u_n)$, the estimate in the proof of (b) with $\varrho=r/2$ gives
$t\,d(v_m,v_n)\le\pi\dC(u_m,u_n)/r$ for large $m,n$, so $(v_n)$ converges to some $y$, and
$u_n=[\abs{u_n},v_n]\to[r,y]$ by continuity.

Let $Y$ be a nonempty Hadamard space and $y_1,y_2\in Y$. For $0\le l\le1$, \cref{lem:smoothing}(b)
with weights $1-l,l$ at $y_1,y_2$ and the identity $(1-l)p^2+lq^2-l(1-l)(p+q)^2=((1-l)p-lq)^2$ give
$z\in Y$ with
\[
d(w,z)^2\le(1-l)\,d(w,y_1)^2+l\,d(w,y_2)^2-l(1-l)\,d(y_1,y_2)^2\qquad(w\in Y),
\tag{G}
\]
and the cases $w=y_1,y_2$ with the triangle inequality give $d(y_1,z)=l\,d(y_1,y_2)$ and
$d(z,y_2)=(1-l)\,d(y_1,y_2)$. Put $\mathrm c(x)=\cos\min(\pi,x)$, nonincreasing and continuously
differentiable on $[0,\infty)$. For $0<a<\pi$, $0\le\varphi\le a$ and $B,C\ge0$ with
$\abs{B-C}\le a\le B+C$,
\[
\sin(a-\varphi)\,\mathrm c(B)+\sin\varphi\,\mathrm c(C)\le\sin a\,\mathrm c(\sqrt M),\qquad
M=B^2+\varphi^2-\varphi(a^2+B^2-C^2)/a.
\tag{S}
\]
Indeed, with $\varphi_0=(a^2+B^2-C^2)/(2a)$ and $Q=B^2-\varphi_0^2\ge0$ the three arguments are the
values at $0$, $a$, $\varphi$ of $r(x)=((x-\varphi_0)^2+Q)^{1/2}$. By continuity in $Q$ we may take
$Q>0$. Then $U=\mathrm c\circ r$ satisfies $U''+U\le0$ off the at most two points where $r=\pi$,
because $x\cos x\le\sin x$ on $[0,\pi]$. So $F(x)=\sin a\,U(x)-\sin(a-x)U(0)-\sin x\,U(a)$ vanishes
at $0$ and $a$. With $s(x)=\sin(x+(\pi-a)/2)>0$ on $[0,a]$, the function $W=sF'-s'F$ has
$W'=s(F''+F)\le0$ on $(0,a)$ off these points, so it is nonincreasing on $[0,a]$. Hence $F/s$, whose
derivative is $W/s^2$ and which vanishes at $0$ and $a$, is nonnegative at $\varphi$.

Now let $p_i=[r_i,y_i]$ with $r_i\ge0$, by symmetry $r_2\le r_1$, $a=\theta_t(y_1,y_2)$, and for
$z=[r_3,y_3]$ write $\kappa_i=\cos\theta_t(y_3,y_i)$. If $a=\pi$, then $m=[(r_1-r_2)/2,y_1]$ is a
midpoint, and by (a) CN at $z$ reduces to $r_3r_2(\kappa_1+\kappa_2)\le0$, which holds since
$\mathrm c(B)+\mathrm c(C)\le0$ for $B+C\ge\pi$ and $t\,d(y_3,y_1)+t\,d(y_3,y_2)\ge\pi$. If $a<\pi$,
let $w=r_1+r_2e^{ia}$, $R=\abs w$ and $\varphi=\arg w\in[0,a]$. Take $y_m$ from (G) with $l=\varphi/a$
($l=0$ if $a=0$) and $m=[R/2,y_m]$. By (a) and $R\cos\varphi=r_1+r_2\cos a$,
$R\cos(a-\varphi)=r_1\cos a+r_2$, $m$ is a midpoint, and CN at $z$ reduces to
$r_1\kappa_1+r_2\kappa_2\le R\cos\theta_t(y_3,y_m)$. For $a=0$ this is an equality. For $a>0$ it is
(S) with $B=t\,d(y_3,y_1)$ and $C=t\,d(y_3,y_2)$, multiplied by $R/\sin a$, because
$R\sin(a-\varphi)=r_1\sin a$, $R\sin\varphi=r_2\sin a$ and $(t\,d(y_3,y_m))^2\le M$ by (G). With
completeness, $\Cone Yt$ is a Hadamard space.

(d) The map $e_{\mathrm C}$ preserves radii and truncated angles, hence $\dC$; it satisfies
$e_{\mathrm C}f_{\mathrm C}=(ef)_{\mathrm C}$ and $1_{\mathrm C}=\mathrm{id}$, so it is a surjective
isometry with inverse $(e^{-1})_{\mathrm C}$, and $e\mapsto e_{\mathrm C}$ is a homomorphism. The
remaining identities are immediate from \cref{def:cone}.
\end{proof}

\subsection{Reduction to a finite stabiliser}\label{sec:cocycles-reduction}

In the proofs of \cref{thm:cocycle-reduction,thm:cocycle-entropy} a fixed point of an induced action
(\cref{lem:induction}) at controlled distance (\cref{lem:uniform-fixed}) gives an equivariant
measurable map. For ergodic actions, \cref{lem:one-orbit} converts this map into a transfer to a
single finite stabiliser. For \cref{thm:cocycle-reduction} the induced action is taken on the scaled
cone of \cref{prop:cone}, where every squared displacement at the base point is at most $4$.

\begin{proof}[Proof of \cref{thm:cocycle-reduction}]
Let $\Gamma$, $\Lambda$, $S$, $Y$, $\rho$, $\Omega$, $\mu$ and $\alpha$ be as in
\cref{thm:cocycle-reduction}, and let $A\ge0$ be given by \cref{lem:uniform-fixed}(d) for
$\Gamma$ and $S$.

If $S=\emptyset$, then $\Gamma=\gen\emptyset=\{1\}$, and $\alpha_1=1$ almost everywhere by the
cocycle law at $(1,1)$. Choose $o\in Y$ and let $h\equiv1$, $y=o$ and $L=\Stab(o)$, which is finite
by \cref{lem:one-orbit}(a). For $g=1$ and almost every $x$,
$h(gx)^{-1}\alpha_g(x)h(x)=1\in L$.

Let $S\ne\emptyset$, fix $o\in Y$ and give $Y$ its Borel $\sigma$-algebra. Put
$\ell(u)=d(o,\rho(u)o)^2$ for $u\in\Lambda$ and
\[
R_n=\sum_{s\in S}\int_\Omega\min\Bigl(4,\frac{\ell(\alpha_s(x))}{(n+1)^2}\Bigr)\,d\mu(x)
\qquad(n\in\N).
\]
For each $s$ the integrands are measurable, bounded by $4$, and tend to $0$ pointwise as
$n\to\infty$; by dominated convergence $R_n\to0$. Choose $n$ with $A^2R_n<\card S$ and put
$t=1/(n+1)>0$. Let $C=\Cone Yt$ with its Borel $\sigma$-algebra; by \cref{prop:cone}(c) it is a
nonempty separable Hadamard space. Let $o'=[1,o]\in C$ and let $\rho'(u)=\rho(u)_{\mathrm C}$, an
isometric action of $\Lambda$ on $C$ by \cref{prop:cone}(d). For $u\in\Lambda$,
$\rho'(u)o'=[1,\rho(u)o]$, so by \cref{prop:cone}(a) $\dC(o',\rho'(u)o')\le1+1$ and
$\dC(o',\rho'(u)o')^2\le(1-1)^2+t^2\ell(u)$, that is
\[
\dC(o',\rho'(u)o')^2\le\min\bigl(4,t^2\ell(u)\bigr).
\]
Hence for every $g\in\Gamma$ the function $x\mapsto\dC(o',\rho'(\alpha_g(x))o')^2$ is measurable
and bounded by $4$, and so integrable. By \cref{lem:induction}(b),(c) the induced action $\Phi$ of
$\Gamma$ on the Hadamard space $\Ltwo\mu C{o'}$ is defined. By \cref{lem:uniform-fixed}(d) applied
to $\Phi$ and the point $[c_{o'}]$ there is a square-integrable $f\colon\Omega\to C$ based at $o'$
with $\Phi(g)[f]=[f]$ for every $g$ and, by \cref{lem:induction}(c),
\[
\card S\,d(c_{o'},f)^2\le A^2\sum_{s\in S}\int_\Omega\dC\bigl(o',\rho'(\alpha_s(x))o'\bigr)^2d\mu(x)
\le A^2R_n<\card S ,
\]
so that $d(c_{o'},f)^2<1$. By \cref{lem:induction}(d), for every $g\in\Gamma$ and almost every $x$,
$f(gx)=\rho'(\alpha_g(x))f(x)$.

The function $x\mapsto\abs{f(x)}$ is measurable, the radius being continuous, and since
$\abs{\rho'(u)p}=\abs p$ it satisfies $\abs{f(gx)}=\abs{f(x)}$ for every $g$ and almost every $x$.
By \cref{lem:one-orbit}(b) there is $r_0\in\R$ with $\abs{f(x)}=r_0$ almost everywhere. If
$r_0\le0$, then $f(x)=\tip$ almost everywhere, and $d(c_{o'},f)^2=\int\dC(o',\tip)^2\,d\mu
=\abs{o'}^2=1$, since $\mu$ is a probability measure; this contradicts $d(c_{o'},f)^2<1$. Hence
$r_0>0$. Put $F(x)=\mathrm{dir}_o(f(x))$, a measurable map $\Omega\to Y$ by
\cref{prop:cone}(b). For every $g$ and almost every $x$ we have $f(gx)=\rho'(\alpha_g(x))f(x)$ and
$\abs{f(x)}=r_0>0$, and then \cref{prop:cone}(d) gives $F(gx)=\rho(\alpha_g(x))F(x)$.

By \cref{lem:one-orbit}(c), applied to $\rho$, which is metrically proper, and to $F$, there is a
measurable conull set $E$ with the property stated there. As $\mu(\Omega)=1$, $E$ is nonempty; for
$x_0\in E$ we obtain a measurable $h\colon\Omega\to\Lambda$ such that for every $g$ and almost every
$x$, $h(gx)^{-1}\alpha_g(x)h(x)\in\Stab(F(x_0))$. With $y=F(x_0)$ and $L=\Stab(y)$, which is finite
by \cref{lem:one-orbit}(a) and satisfies $u\in L$ if and only if $\rho(u)y=y$, this is the
assertion.
\end{proof}

\section{Entropy of cocycles and open questions}\label{sec:cocycles}

This section proves \cref{thm:cocycle-entropy}. The induced action is now taken on the space of
\cref{thm:sofic-gaussian}, whose Gaussian orbit bound converts integrated squared displacements
into entropy (\cref{lem:kraft-entropy}).

\subsection{Entropy bounds}\label{sec:cocycles-entropy}

For a measurable space $\Omega$ with a measure $\mu$ and a measurable $F\colon\Omega\to[0,\infty]$
we write $\int F\,d\mu\in[0,\infty]$ for the integral in $[0,\infty]$.

\begin{lemma}\label{lem:kraft-entropy}
\begin{enumerate}[label=(\alph*)]
\item Let $\Omega$ be a measurable space with a probability measure $\mu$, let $\Lambda$ be a
countable set in which every subset is measurable, let $U\colon\Omega\to\Lambda$ be measurable, and
let $L\colon\Lambda\to\R$ satisfy $L(u)\ge0$ for every $u$, with $(2^{-L(u)})_{u\in\Lambda}$ summable
and $\sum_u2^{-L(u)}\le1$. Then $\lawent\mu U\le\int_\Omega\ofr{L(U(x))}\,d\mu(x)$.
\end{enumerate}
It has the following consequence, and the same Kraft sums bound finite subgroups.
\begin{enumerate}[label=(\alph*),resume]
\item In the situation of \textup{(a)} let $\ell\colon\Lambda\to\R$ satisfy $\ell(u)\ge0$ for every
$u$, and let $K\ge0$ with $(2^{-K\ell(u)})_u$ summable and $\sum_u2^{-K\ell(u)}\le2^K$. Then
\[
\lawent\mu U\le\ofr K+\ofr K\int_\Omega\ofr{\ell(U(x))}\,d\mu(x).
\]
\item Let $\Lambda$ be any group, $\ell\colon\Lambda\to\R$, $K\ge0$ and $c\in\R$ with
$(2^{-K\ell(u)})_{u\in\Lambda}$ summable and $\sum_u2^{-K\ell(u)}\le2^K$, and let $L\le\Lambda$ be
a finite subgroup with $\ell(u)\le c$ for every $u\in L$. Then $\lb\card L\le K+Kc$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $p_u=\mu(U^{-1}(u))\in[0,1]$. Since $\Lambda$ is countable with all subsets measurable,
$\int_\Omega G(U(x))\,d\mu(x)=\sum_uG(u)\,p_u$ for every $G\colon\Lambda\to[0,\infty]$; in particular
$\sum_up_u=1$, and the right side equals $\sum_u\ofr{p_uL(u)}$. If it is finite, the inequality
$\negml(p)\le-p\log q+q-p$ for $p\ge0$, $q>0$, with $q=2^{-L(u)}$, gives
$0\le\negml(p_u)/\log2\le p_uL(u)+(2^{-L(u)}-p_u)/\log2$, and summation gives
$\sum_u\negml(p_u)/\log2\le\sum_up_uL(u)+(\sum_u2^{-L(u)}-1)/\log2\le\sum_up_uL(u)$.

(b) Apply (a) with $L=K\ell+K\ge0$: the family $2^{-K\ell(u)}2^{-K}$ is summable with sum at most
$1$, and $\int\ofr{K\ell(U)+K}\,d\mu=\ofr K\int\ofr{\ell(U)}\,d\mu+\ofr K$.

(c) For $u\in L$, $2^{-Kc}\le2^{-K\ell(u)}$, so $\card L\,2^{-Kc}\le\sum_u2^{-K\ell(u)}\le2^K$; and
$\card L\ge1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:cocycle-entropy}]
Assume \hypH{} and let $K\ge1$ be given by \cref{thm:sofic-gaussian}. Let $\Gamma$ be a group with
$\FHad$ and $S\subseteq\Gamma$ a finite generating set, and let $A\ge0$ be given by
\cref{lem:uniform-fixed}(d). Let $\Lambda$, $\Omega$, $\mu$, the action and $\alpha$ be as in
\cref{thm:cocycle-entropy}, with $\Lambda$ sofic and $\alpha$ a cocycle, and let $H_S\ge0$ satisfy
$\sum_{s\in S}\lawent\mu{\alpha_s}\le\ofr{H_S\card S}$. Put
\[
\Theta=3+\lb\card S+H_S,\qquad B=K(1+4A^2\Theta).
\]

If $S=\emptyset$, then $\Gamma=\{1\}$ and, by the cocycle law at $(1,1)$, every $\alpha_g$ equals
$1$ almost everywhere. A measurable map that is almost everywhere equal to a constant $u_0$ has
entropy $0$, since $\mu(U^{-1}(u_0))=1$, $\mu(U^{-1}(u))=0$ for $u\ne u_0$ and $\negml(0)=\negml(1)=0$.
Hence $\lawent\mu{\alpha_g}=0\le\ofr B$. In the ergodic case take $h\equiv1$ and $L=\{1\}$: then
$h(gx)^{-1}\alpha_g(x)h(x)=1$ almost everywhere, $\lawent\mu h=0\le\ofr B$, and
$\lb\card L=0\le B$, because $\lb0=0$ gives $B=K(1+4A^2(3+H_S))\ge0$.

Let $S\ne\emptyset$ and $m=\card S\ge1$, so that $\lb m\ge0$ and $\Theta\ge0$. Fix an injection
$e\colon\Lambda\to\N$. For $s\in S$ and $u\in\Lambda$ put $p_s(u)=\mu(\alpha_s^{-1}(u))\in[0,1]$, so
that $\sum_up_s(u)=1$, and
\[
q(u)=\frac1m\sum_{s\in S}p_s(u),\qquad q_0(u)=2^{-1-e(u)},\qquad\lambda(u)=\frac{q(u)+q_0(u)}2,
\qquad c(u)=2-\lb\lambda(u).
\]
Then $0\le q\le1$ with $\sum_uq(u)=1$, $0<q_0\le1$ with $\sum_uq_0(u)\le\sum_{k\in\N}2^{-1-k}=1$ by
injectivity of $e$, and $0<\lambda\le1$. Hence $c(u)\ge1$, $2^{1-c(u)}=\lambda(u)/2$, and the family
$(2^{1-c(u)})_u$ is summable with $\sum_u2^{1-c(u)}=\frac14\bigl(\sum_uq(u)+\sum_uq_0(u)\bigr)\le\frac12$.
We apply \cref{thm:sofic-gaussian} to the countable sofic group $\Lambda$, the index set $\Lambda$,
the family $u\mapsto u$, which generates $\Lambda$, and the costs $c$. It gives a separable Hadamard
space $X$, an isometric action $\rho$ of $\Lambda$ on $X$ and $o\in X$ such that
$\ell(u)=d(o,\rho(u)o)^2$ satisfies $\ell(u)\le c(u)$ for every $u$, the family
$(2^{-K\ell(u)})_u$ is summable and $\sum_u2^{-K\ell(u)}\le2^K$.

We first bound the moments of the generators. Let $s\in S$. For every $u$,
$p_s(u)\le\sum_{s'\in S}p_{s'}(u)=m\,q(u)\le2m\lambda(u)$, so $p_s(u)>0$ implies
$-p_s(u)\lb\lambda(u)\le p_s(u)\lb(2m)-p_s(u)\lb p_s(u)=p_s(u)\lb(2m)+\negml(p_s(u))/\log2$, where
all terms are nonnegative because $0<\lambda\le1$, $m\ge1$ and $0\le p_s(u)\le1$. Since $\Lambda$ is
countable with all subsets measurable, the integral of a function of $\alpha_s$ is its sum against
$p_s$, and summation over $u$ gives
$\int\ofr{-\lb\lambda(\alpha_s)}\,d\mu\le\ofr{\lb(2m)}+\lawent\mu{\alpha_s}$.
Since $\ell\le c=2+(-\lb\lambda)$,
\[
\int_\Omega\ofr{\ell(\alpha_s(x))}\,d\mu(x)\le\ofr2+\ofr{\lb(2m)}+\lawent\mu{\alpha_s}
=\ofr{3+\lb m}+\lawent\mu{\alpha_s}.
\]
Summing over $S$ and using the budget,
$\sum_{s\in S}\int\ofr{\ell(\alpha_s)}\,d\mu\le\ofr{m(3+\lb m)}+\ofr{H_Sm}=\ofr{m\Theta}$. Hence
every $\ell\circ\alpha_s$ is integrable and $\sum_{s\in S}\int\ell(\alpha_s)\,d\mu\le m\Theta$. The
function $\ell$ satisfies $\ell(u^{-1})=\ell(u)$, because $d(o,\rho(u^{-1})o)=d(\rho(u)o,o)$, and
$\ell(uv)\le2\ell(u)+2\ell(v)$, because $d(\rho(u)o,\rho(uv)o)=d(o,\rho(v)o)$. By
\cref{lem:induction}(a), $\ell\circ\alpha_g$ is integrable for every $g\in\Gamma$.

Next we find the fixed point. Give $X$ its Borel $\sigma$-algebra. By \cref{lem:induction}(b),(c) the
induced action $\Phi$ of $\Gamma$ on the Hadamard space $\Ltwo\mu Xo$ is defined. By
\cref{lem:uniform-fixed}(d) applied to $\Phi$ and $[c_o]$ there is a square-integrable $f$ based at
$o$ with $\Phi(g)[f]=[f]$ for every $g$ and, with $F(x)=d(o,f(x))^2$, an integrable function,
\[
m\int_\Omega F\,d\mu=m\,d(c_o,f)^2\le A^2\sum_{s\in S}\int_\Omega\ell(\alpha_s(x))\,d\mu(x)\le A^2m\Theta ,
\]
so $\int F\,d\mu\le A^2\Theta$. By \cref{lem:induction}(d), for every $g$ and almost every $x$,
$f(gx)=\rho(\alpha_g(x))f(x)$. As the action preserves $\mu$, $\int F(gx)\,d\mu(x)=\int F\,d\mu$.
For $u\in\Lambda$ and $y,y'\in X$ with $\rho(u)y=y'$ we have $d(y',\rho(u)o)=d(y,o)$, hence
\begin{equation*}\tag{D}
\ell(u)\le2d(o,y')^2+2d(o,y)^2 .
\end{equation*}

We use the following entropy criterion. If $U\colon\Omega\to\Lambda$ is measurable with $\ell\circ U$
integrable and $\int\ell(U)\,d\mu\le4A^2\Theta$, then by \cref{lem:kraft-entropy}(b)
\[
\lawent\mu U\le\ofr K+\ofr K\ofr{\textstyle\int\ell(U)\,d\mu}=\ofr{K+K\int\ell(U)\,d\mu}\le\ofr B .
\]

Now let $g\in\Gamma$. For almost every $x$, (D) with $u=\alpha_g(x)$, $y=f(x)$ and $y'=f(gx)$
gives $\ell(\alpha_g(x))\le2F(gx)+2F(x)$. Integrating,
$\int\ell(\alpha_g)\,d\mu\le4\int F\,d\mu\le4A^2\Theta$, and the criterion gives
$\lawent\mu{\alpha_g}\le\ofr B$.

Finally let the action be ergodic. The space $X$ is nonempty, and $\rho$ is
metrically proper by the orbit-sum argument of \cref{sec:sofic-proper}. Let $E$ be the measurable conull set of
\cref{lem:one-orbit}(c) for $f$. There is $x_0\in E$ with $F(x_0)\le\int F\,d\mu$: otherwise
$F>\int F\,d\mu$ almost everywhere, and integration over the probability space $(\Omega,\mu)$ would
give $\int F\,d\mu>\int F\,d\mu$. Then $F(x_0)\le A^2\Theta$, and \cref{lem:one-orbit}(c) gives a
measurable $h$ with $\rho(h(x))f(x_0)=f(x)$ for $x\in E$ and, for every $g$ and almost every $x$,
$h(gx)^{-1}\alpha_g(x)h(x)\in L=\Stab(f(x_0))$, a finite subgroup by \cref{lem:one-orbit}(a). For
$x\in E$, (D) with $u=h(x)$, $y=f(x_0)$ and $y'=f(x)$ gives $\ell(h(x))\le2F(x)+2F(x_0)$; hence $\ell\circ h$ is integrable with
$\int\ell(h)\,d\mu\le2\int F\,d\mu+2F(x_0)\le4A^2\Theta$, and the criterion gives
$\lawent\mu h\le\ofr B$. Finally, for $u\in L$, (D) with $y=y'=f(x_0)$ gives $\ell(u)\le4F(x_0)\le4A^2\Theta$, and
\cref{lem:kraft-entropy}(c) with $c=4A^2\Theta$ gives $\lb\card L\le K+4KA^2\Theta=B$.
\end{proof}

Two variants of \cref{thm:cocycle-reduction,thm:cocycle-entropy} are characterised as follows. The assertion
obtained from \cref{thm:cocycle-reduction} by admitting an empty separable Hadamard space $Y$ and asking only for a measurable
$t\colon\Omega\to\Lambda$ and a finite subgroup $L\le\Lambda$ with $t(gx)^{-1}\alpha_g(x)t(x)\in L$
for every $g\in\Gamma$ and $\mu$-almost every $x$ holds if and only if every group that has $\FHad$
and is generated by a finite set is finite; the forward implication uses the empty space, a point
with the Dirac measure and the cocycle $\alpha_g=g$ into $\Lambda=\Gamma$. The assertion obtained
from \cref{thm:cocycle-entropy} by requiring that $s^{-1}\in S$ for every $s\in S$ and replacing
the hypothesis on $H_S$ by $\sum_{s\in S}\lawent\mu{\alpha_s}=\ofr{H_S\card S}$ for an arbitrary real
number $H_S$ holds if and only if \hypH{} fails; under \hypH{} its constant $K$ is refuted with $\Gamma=\Z/2^N$, $N=\ceil K+1$, and
$S=\{\sigma,\sigma^{-1}\}$ for a generator $\sigma$, by an injective cocycle into $(\Z/3)^\Gamma$ over
the uniform measure on $\Gamma$ if $A=0$, and by the trivial cocycle over a point with
$H_S=-(4+\lb\card S+1/(4A^2))$ if $A>0$.

\subsection{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Tomar asks whether the Cayley graphs of $\SL_3(\F_p)$ with the generators $e_{ij}(\pm1)$,
$i\ne j$, form an expander family with respect to all vector buildings over fields of positive
characteristic \cite[Section~8, problem~(3), p.~56]{Tomar26}.
\item Is there a family of connected $d$-regular graphs, with shortest-path metrics, that is an
expander family in the classical sense and admits no coarse embedding into any Hadamard space with
control functions independent of the member? This is the second part of
\cite[Question~19, Section~2.6, p.~13]{EMN19}.
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{clareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0039 at commit 52e8d2d0, batch B0116 at commit 8c54c875 and batch B0108 at commit fd1536db},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@online{EMN19,
  author       = {Eskenazis, Alexandros and Mendel, Manor and Naor, Assaf},
  title        = {Nonpositive curvature is not coarsely universal},
  date         = {2019-03-21},
  eprint       = {1808.02179v2},
  eprinttype   = {arxiv},
  eprintclass  = {math.MG},
  note         = {Journal version: Inventiones Mathematicae, doi:10.1007/s00222-019-00878-1; page numbers refer to arXiv version~2},
}

@online{EMN25,
  author       = {Eskenazis, Alexandros and Mendel, Manor and Naor, Assaf},
  title        = {An optimal algorithm for average distance in typical regular graphs},
  date         = {2025-10-21},
  eprint       = {2510.18722v1},
  eprinttype   = {arxiv},
}

@online{WW26,
  author       = {Wang, Haoyu and Wu, Pei},
  title        = {The Nonexistence of Hadamard Expanders},
  date         = {2026-12-16},
  eprint       = {2612.02768v1},
  eprinttype   = {hexagon},
}

@online{Tomar26,
  author       = {Tomar, Tejasvi Singh},
  title        = {A residually finite {Kazhdan} group with fixed points on finite-dimensional {CAT(0)} spaces, and vector buildings as {Hadamard} targets},
  date         = {2026-12-13},
  eprint       = {2612.00227v5},
  eprinttype   = {hexagon},
}

@online{Lupini26,
  author       = {Lupini, Martino},
  title        = {Robust fixed points and finite classifying spaces: {CAT(0)} actions, {Banach} targets and group fillings},
  date         = {2026-10-16},
  organization = {Zenodo},
  version      = {2},
  doi          = {10.5281/zenodo.23424960},
}

@online{CSV12,
  author       = {Cornulier, Yves and Stalder, Yves and Valette, Alain},
  title        = {Proper actions of wreath products and generalizations},
  date         = {2012-02-27},
  eprint       = {0905.3960v2},
  eprinttype   = {arxiv},
}

@article{Jol00,
  author       = {Jolissaint, Paul},
  title        = {Borel cocycles, approximation properties and relative property {T}},
  journaltitle = {Ergodic Theory and Dynamical Systems},
  volume       = {20},
  number       = {2},
  pages        = {483--499},
  date         = {2000},
  doi          = {10.1017/S0143385700000237},
}

@online{OAI26tensors,
  author       = {{OpenAI (with community contributions)}},
  title        = {Euclidean geometry in the asymptotic spectrum of tensors},
  date         = {2026-12-10},
  url          = {https://mathcommunity.github.io/oai-math-revised/papers/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf},
}

@online{MN13,
  author       = {Mendel, Manor and Naor, Assaf},
  title        = {Spectral calculus and {Lipschitz} extension for barycentric metric spaces},
  date         = {2013-05-20},
  eprint       = {1301.3963v2},
  eprinttype   = {arxiv},
}

@online{MN14,
  author       = {Mendel, Manor and Naor, Assaf},
  title        = {Expanders with respect to {Hadamard} spaces and random graphs},
  date         = {2014-07-18},
  eprint       = {1306.5434v2},
  eprinttype   = {arxiv},
}

@online{KSS15,
  author       = {Kova\v{c}evi\'{c}, Mladen and Stanojevi\'{c}, Ivan and \v{S}enk, Vojin},
  title        = {On the Entropy of Couplings},
  date         = {2015-03-22},
  eprint       = {1303.3235v2},
  eprinttype   = {arxiv},
}

@article{VEB10,
  author       = {Vinh, Nguyen Xuan and Epps, Julien and Bailey, James},
  title        = {Information Theoretic Measures for Clusterings Comparison: Variants, Properties, Normalization and Correction for Chance},
  journaltitle = {Journal of Machine Learning Research},
  volume       = {11},
  pages        = {2837--2854},
  date         = {2010},
  url          = {https://jmlr.org/papers/v11/vinh10a.html},
}

@online{DFZ14,
  author       = {Dougherty, Randall and Freiling, Eric and Zeger, Kenneth},
  title        = {Characteristic-Dependent Linear Rank Inequalities with Applications to Network Coding},
  date         = {2014-01-11},
  eprint       = {1401.2507v1},
  eprinttype   = {arxiv},
}

@online{Kas03,
  author       = {Kassabov, Martin},
  title        = {Kazhdan Constants for {SL}$_n(\mathbb Z)$},
  date         = {2003-11-26},
  eprint       = {math/0311487v1},
  eprinttype   = {arxiv},
}

@online{KN17,
  author       = {Kaluba, Marek and Nowak, Piotr W.},
  title        = {Certifying numerical estimates of spectral gaps},
  date         = {2017-10-09},
  eprint       = {1703.09680v3},
  eprinttype   = {arxiv},
}

@book{BH99,
  author       = {Bridson, Martin R. and Haefliger, Andr\'e},
  title        = {Metric Spaces of Non-Positive Curvature},
  series       = {Grundlehren der mathematischen Wissenschaften},
  volume       = {319},
  publisher    = {Springer},
  location     = {Berlin},
  date         = {1999},
  doi          = {10.1007/978-3-662-12494-9},
}

@article{Nao14,
  author       = {Naor, Assaf},
  title        = {Comparison of metric spectral gaps},
  journaltitle = {Analysis and Geometry in Metric Spaces},
  volume       = {2},
  number       = {1},
  pages        = {1--52},
  date         = {2014},
  doi          = {10.2478/agms-2014-0001},
  eprint       = {1308.2851},
  eprinttype   = {arxiv},
}

@online{AF18,
  author       = {Alekseev, Vadim and Finn-Sell, Martin},
  title        = {Sofic boundaries of groups and coarse geometry of sofic approximations},
  date         = {2018-03-02},
  eprint       = {1608.02242v3},
  eprinttype   = {arxiv},
}

\clearpage
\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:sofic-gaussian,cor:sofic-actions} they are
declarations of batch \texttt{B0039} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}} and of the Lake project \texttt{papers/P0028/lean} of
\cite{li2026math}; for \cref{thm:partitions,thm:height,thm:no-coarse} they are declarations of
batch \texttt{B0116} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}} and of the
Lake project \texttt{papers/P0028/lean-entropy} of \cite{li2026math}; for
\cref{thm:cocycle-reduction,thm:cocycle-entropy} they are declarations of batch
\texttt{B0108} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\revC}{8}} and of the Lake
project \texttt{papers/P0028/lean-cocycle} of \cite{li2026math}. For the other numbered statements
of \cref{sec:smoothing,sec:comparison,sec:realization,sec:sofic} they are declarations of batch
\texttt{B0039}, for those of \cref{sec:partitions,sec:height} declarations of batch
\texttt{B0116}, and for those of \cref{sec:induction,sec:cocycles} declarations of batch
\texttt{B0108}, except where a row names a file of another batch or of one of the three Lake
projects; for the numbered statements of \cref{sec:defs} each row names its batch.

A path such as \texttt{B0039/Statements/Main.lean} denotes the file
\path{batches/B0039/B0039/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the
tag \texttt{B0039}, and the names in it are relative to the namespace \texttt{B0039}. A path such
as \texttt{B0116/Statements/Main.lean} denotes the file
\path{batches/B0116/B0116/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the
tag \texttt{B0116}, and the names in it are relative to the namespace \texttt{B0116}. A path such
as \texttt{B0108/Statements/Main.lean} denotes the file
\path{batches/B0108/B0108/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}, the commit of the
tag \texttt{B0108}, and the names in it are relative to the namespace \texttt{B0108}.
The Lake projects \texttt{papers/P0028/lean-entropy} and \texttt{papers/P0028/lean-cocycle} build on
the versions of the \texttt{B0039} library shipped in \path{batches/B0116/B0039} at commit
\texttt{\StrLeft{\revB}{8}} and in \path{batches/B0108/B0039} at commit \texttt{\StrLeft{\revC}{8}}.
These differ from the release of batch \texttt{B0039} in organisation and in the names of
declarations; in them the comparison property of \cref{def:comparison-property} is the definition
\texttt{EntropyEnergyComparison}, with the same statement as \texttt{PairLawComparison}, and it is
this definition that occurs in \texttt{cor\_conditions}. A path such as \texttt{P0028/Theorems.lean} denotes the file
\path{papers/P0028/lean/P0028/Theorems.lean} of \cite{li2026math}, and the names in it are
relative to the namespace \texttt{P0028}; similarly \texttt{P0028Entropy/Theorems.lean} denotes
\path{papers/P0028/lean-entropy/P0028Entropy/Theorems.lean}, with names relative to
\texttt{P0028Entropy}, and \texttt{P0028Cocycle/Theorems.lean} denotes
\path{papers/P0028/lean-cocycle/P0028Cocycle/Theorems.lean}, with names relative to
\texttt{P0028Cocycle}.

\input{leanmap}

\end{document}